\documentclass[11pt,reqno]{amsart}

\usepackage[text={160mm,240mm},centering]{geometry}            
\usepackage{amssymb,amsmath,setspace,geometry,indentfirst,changepage,inputenc,amsthm}
\usepackage{mathrsfs,amsfonts,savesym,graphicx,bm,color}

\usepackage{graphicx}
\usepackage{amssymb}
\usepackage{dsfont}

\usepackage{lscape}

\usepackage{tikz}
\usetikzlibrary{positioning}

\usepackage{float}

\usepackage[all,2cell]{xy}    
\UseAllTwocells               

\usepackage{amsmath,amsthm}

\usepackage[mathscr]{eucal}
\usepackage[all]{xy}
\usepackage{mathrsfs}
\usepackage{hyperref}
\usepackage{color}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{thmletter}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{definition-lemma}[theorem]{Definition-Lemma}
\newtheorem{definition-theorem}[theorem]{Definition-Theorem}

\theoremstyle{definition}

\newtheorem{definition}[theorem]{Definition}

\usepackage{fancyhdr}
\allowdisplaybreaks

\title{Intersection Pairings and the Strong Monodromy Conjecture\\
for Hyperplane Arrangements and Newton Nondegenerate Polynomials}
\author{Yifan Chen}
\address{Department of Mathematical Sciences, Tsinghua University, Beijing, 100084, P. R. China.}
\email{c-yf20@tsinghua.org.cn}
\author{Quan Shi}
\address{
	Department of Mathematical Sciences,
	Tsinghua University,
	Beijing, 100084, P. R. China.}
\email{shiq24@mails.tsinghua.edu.cn / thusq20@gmail.com}
\author{Huaiqing Zuo}
\address{Department of Mathematical Sciences, Tsinghua University, Beijing, 100084, P. R. China.}
\email{hqzuo@mail.tsinghua.edu.cn}
\date{}
\hypersetup{pdftitle={Intersection Pairings and the Strong Monodromy Conjecture},pdfauthor={Yifan Chen and Huaiqing Zuo}}
\begin{document}

\begin{abstract}
We develop a method that connects local zeta functions with Bernstein equations through logarithmic cohomology intersection pairings. The method consists of a rational pairing, an explicit operation extracting its relevant boundary contributions, and an integral realization of the pairing after Bernstein transposition. We construct the comparison cochains over parameter rings, including a lifting formula at an integral residue. We apply the method to two classes. For arbitrary complex hyperplane arrangements, the local Bernstein--Sato polynomial clears the full denominator of the local topological zeta function. For polynomials nondegenerate on every compact Newton face, every pole of the local topological zeta function is a root of the local Bernstein--Sato polynomial. The arrangement application uses an incidence-algebra identity and pairings between logarithmic forms associated with bases. The Newton application uses coefficient differentiation, an ordered constant-term operation, and a projective Jacobian trace on each compact face. The arrangement monodromy conjecture has been proved previously; the contribution here is the common pairing method and its independent implementation in these two settings.


\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}
For a nonzero polynomial $f\in\mathbb Z[x_1,\ldots,x_n]$, Igusa's local zeta function is initially defined by
\begin{equation}
 Z_{p,f}(s)=\int_{\mathbb Z_p^n}|f(x)|_p^s\,dx,\qquad \operatorname{Re}s>0.
\end{equation}
The monodromy conjecture predicts that, for almost all primes $p$, a pole $s_0$ determines an eigenvalue $\exp(2\pi\sqrt{-1}\operatorname{Re}s_0)$ of the monodromy of a complex Milnor fibre. The strong conjecture predicts the more precise conclusion $b_f(\operatorname{Re}s_0)=0$. Denef and Loeser introduced topological and motivic zeta functions \cite{DL92,DL98}. In the local topological setting the strong conjecture is
\begin{equation}\label{eq:strong-conjecture}
 s_0\in\operatorname{Poles}Z^{\mathrm{top}}_{f,p}(s)
 \quad\Longrightarrow\quad b_{f,p}(s_0)=0.
\end{equation}
The passage from a Bernstein root to a monodromy eigenvalue is the classical theorem of Kashiwara and Malgrange \cite{Kas83,Mal83}. Equality of the corresponding exponentials specifies a root only modulo $\mathbb Z$; assertion \eqref{eq:strong-conjecture} specifies the root itself.

Hyperplane arrangements have been a central testing ground for this conjecture. Budur, Musta\c t\u a and Teitler established the weak monodromy conjecture and reduced the strong conjecture to the $n/d$ assertion for essential central indecomposable arrangements \cite{BMT11}. Budur, Saito and Yuzvinsky proved the strong conjecture for several classes, including reduced arrangements in dimension three \cite{BSY11}. Walther proved the required Bernstein-root statement for tame arrangements \cite{Wal17}. Shi and Zuo obtained the $n/d$ assertion for generic multiplicities by archimedean zeta methods \cite{SZ24}. Budur formulated a multivariate version \cite{Bud15}, and Wu proved that version for complete factorizations \cite{Wu22}. The general strong monodromy conjecture for arrangements has now been proved by Wu \cite{Wu26} and by Davis and Yang \cite{DY26}. These results use relative $\mathcal D$-modules and multivariate $V$-filtrations.

Newton polyhedra give a different geometric description of zeta functions. Kouchnirenko's work on Milnor numbers \cite{Kou76} and Varchenko's monodromy formula \cite{Var76} explain the significance of nondegeneracy. Denef and Loeser expressed the local topological zeta function as a compact-face sum \cite[Theorem 5.3]{DL92}. Loeser proved Bernstein-root assertions under additional hypotheses on Newton data \cite{Loe90}. In dimension three, Lemahieu and Van Proeyen proved the topological monodromy conjecture \cite{LVP11}, and Bories and Veys proved corresponding $p$-adic and naive motivic statements \cite{BV16}. Esterov, Lemahieu and Takeuchi established higher-dimensional results, including the four-variable case \cite{ELT22,ELT26}. Larson, Payne and Stapledon proved the eigenvalue form of the local motivic monodromy conjecture for simplicial nondegenerate singularities \cite{LPS26}.
An unsigned manuscript posted on N.~Budur's website \cite[Theorem~1.1]{MNH26}
proposes a proof of the strong motivic monodromy conjecture at the origin for
polynomials nondegenerate on every compact Newton face.

We state the two applications with the normalizations of Section~\ref{sec:prelim}.
\begin{thmletter}[Hyperplane arrangements]\label{thm:arr-main}
Let
\begin{equation}
 f=\prod_{i=1}^d\ell_i^{m_i}\in\mathbb C[x_1,\ldots,x_n],\qquad m_i\in\mathbb Z_{>0},
\end{equation}
where the zero sets of the affine linear forms $\ell_i$ are distinct hyperplanes. For every $p\in f^{-1}(0)$,
\begin{equation}\label{eq:arr-main}
 b_{f,p}(s)Z^{\mathrm{top}}_{f,p}(s)\in\mathbb C[s],\qquad
 b_f(s)Z^{\mathrm{top}}_f(s)\in\mathbb C[s].
\end{equation}
Equivalently, for every $s_0\in\mathbb C$,
\begin{equation}\begin{aligned}
 \operatorname{pord}_{s_0}Z^{\mathrm{top}}_{f,p}&\leq\operatorname{ord}_{s_0}b_{f,p},\\
 \operatorname{pord}_{s_0}Z^{\mathrm{top}}_f&\leq\operatorname{ord}_{s_0}b_f.
\end{aligned}\end{equation}
\end{thmletter}

For the second statement write
\begin{equation}\label{eq:support}
 f=\sum_{a\in A}c_ax^a,\quad
 \varnothing\neq A\subset\mathbb Z_{\geq0}^n\setminus\{0\}\text{ finite},\quad c_a\neq0,\quad
 \Gamma=\operatorname{conv}(A)+\mathbb R_{\geq0}^n.
\end{equation}
For a face $G$ put $f_G=\sum_{a\in A\cap G}c_ax^a$ and $D_i=x_i\partial_{x_i}$.
\begin{thmletter}[Newton nondegenerate polynomials]\label{thm:newton-main}
Let $n\geq1$ and let
\begin{equation}\begin{gathered}
 \varnothing\neq A\subset\mathbb Z_{\geq0}^n\setminus\{0\},\quad |A|<\infty,\quad
 (c_a)_{a\in A}\in(\mathbb C^*)^A,\qquad f=\sum_{a\in A}c_ax^a,\\
 \Gamma=\operatorname{conv}(A)+\mathbb R_{\geq0}^n,\qquad
 f_G=\sum_{a\in A\cap G}c_ax^a,\qquad D_i=x_i\partial_{x_i}.
\end{gathered}\end{equation}
Assume that
\begin{equation}\label{eq:ND}
 \forall G\preceq\Gamma\text{ compact},\qquad
 V(f_G,D_1f_G,\ldots,D_nf_G)\cap(\mathbb C^*)^n=\varnothing.
\end{equation}
Then
\begin{equation}\label{eq:newton-main}
 s_0\in\operatorname{Poles}Z^{\mathrm{top}}_{f,0}
 \quad\Longrightarrow\quad b_{f,0}(s_0)=0.
\end{equation}
No convenience, isolated-singularity, or simpliciality assumption is imposed. The proof also gives
\begin{equation}\label{eq:newton-extra}
 b_{f,0}(s)(1+s)Z^{\mathrm{top}}_{f,0}(s)\in\mathbb C[s].
\end{equation}
More precisely, for every $s_0\in\mathbb C$,
\begin{equation}
 \operatorname{pord}_{s_0}Z^{\mathrm{top}}_{f,0}
 \leq\operatorname{ord}_{s_0}b_{f,0}+\mathbf1_{\{s_0=-1\}}.
\end{equation}
\end{thmletter}

To compare Theorem~\ref{thm:newton-main} with the motivic bound in \cite{MNH26}, fix $q>0$.
Let $\Sigma_q$ denote the set of nonzero cones $\sigma$ of the Newton fan for which
$\sum_{i=1}^n w_i=q\min_{a\in A}w\cdot a$ for every $w\in\sigma$.
Let $\mathcal N_\sigma$ be the simplicial complex of admissible linear blocks
defined in \cite[Section~3.3]{MNH26}. With the convention $\widetilde H_{-1}(\varnothing;\mathbb C)=\mathbb C$, set
\[
 D(q)=\max\bigl(\{0\}\cup
 \{\dim\sigma-1-j:\sigma\in\Sigma_q,\ {-1}\leq j\leq\dim\sigma-2,\
 \widetilde H_j(\mathcal N_\sigma;\mathbb C)\neq0\}\bigr).
\]
The proposed presentation of the local motivic zeta function in
\cite[Theorems~1.3 and~1.4]{MNH26} has a single denominator
$\prod_{i\in I}(1-\mathbb L^{-u_i}T^{v_i})$, with $\mathbb L=[\mathbb A^1]$ and
$u_i,v_i\in\mathbb Z_{>0}$, satisfying
\[
 \#\{i\in I:u_i/v_i=q\}\leq D(q)+\mathbf1_{\{q=1\}}
 \leq\operatorname{ord}_{-q}b_{f,0}\qquad(q>0).
\]
The topological specialization in
\cite[Corollary~1.2]{MNH26} gives $b_{f,0}(s)Z^{\mathrm{top}}_{f,0}(s)\in\mathbb C[s]$,
which strengthens \eqref{eq:newton-extra} at $s=-1$.

Our proof of Theorem~\ref{thm:newton-main} uses a different method. Ordered constant terms of a
twisted de Rham intersection pairing yield $(1+s)Z^{\mathrm{top}}_{f,0}(s)$
(Theorem~\ref{thm:newton-identity} and Proposition~\ref{prop:ordered-specialization}).
The same method proves Theorem~\ref{thm:arr-main} independently of the known arrangement
theorem, the $n/d$ theorem and any classification of Bernstein roots at dense edges.
Twisted de Rham nonvanishing already occurs in Loeser's Newton argument \cite{Loe90}.
Our regularity criterion (Theorem~\ref{thm:criterion}) relates extraction and Bernstein transposition through the identities
\begin{equation}\label{eq:method-intro}
 B=\langle[\omega]_+,[\eta]_-\rangle,\qquad
 \mathcal P(B)=a(s)Z(s),\qquad
 b_f(s)B=\langle[fM\omega]_+,[\eta]_-\rangle.
\end{equation}
For $s_0\in\mathbb C$ and auxiliary variables $\boldsymbol u$, put
$R_{s_0}=\mathbb C(\boldsymbol u)[s]_{(s-s_0)}$. The last pairing has representatives
\begin{equation}
 x_+\in\mathbb H^n(Y,K^\bullet_+(\boldsymbol a^+)),\qquad
 x_-\in\mathbb H^n(Y,K^\bullet_-(\boldsymbol a^-)),\qquad
 \boldsymbol a^++\boldsymbol a^-\geq\boldsymbol1
\end{equation}
over $R_{s_0}$. The comparison maps invert only the displayed residue factors.
For every eliminated variable $X$, each $X$-dependent denominator has the form
$aX+b$ with $a\in\mathbb C^*$; Lemma \ref{lem:ct} gives
\begin{equation}
 \langle x_+,x_-\rangle=b_f(s)B\in R_{s_0}
 \ \Longrightarrow\
 b_f(s)\mathcal P(B)=b_f(s)a(s)Z(s)
       \in\mathbb C[s]_{(s-s_0)}.
\end{equation}
In the arrangement application, an incidence identity expresses $Z$ as a finite sum of projections of basis pairings, and $a(s)=1$. In the Newton application, coefficient differentiation gives the opposite form, the projected trace is a compact-face sum, and $a(s)=1+s$. A separate integral-residue lifting formula handles the strict transform in the Newton case.

The basic definitions are in Section \ref{sec:prelim}. Section \ref{sec:method} proves the common pairing, comparison, transposition and extraction results. Section \ref{sec:arr} verifies these inputs for arrangements and proves Theorem \ref{thm:arr-main}. Sections \ref{sec:newton-geometry} and \ref{sec:newton-trace} construct the Newton data and compute the projected trace. Section \ref{sec:newton-integrality} proves the required specialization and integrality statements, completing Theorem \ref{thm:newton-main}. Section \ref{sec:extensions} gives extensions for arrangements. Section \ref{sec:examples} supplies explicit computations and records the precise relation between the two applications.

\section{Preliminaries}\label{sec:prelim}
\subsection{Bernstein equations and local operations}
All varieties are over $\mathbb C$. For $X=\mathbb A^n$, $p\in X$ and
$0\neq f\in\mathbb C[x]$, put
\begin{equation}\begin{gathered}
 A_p=\mathbb C[x]_{(x_1-p_1,\ldots,x_n-p_n)},\quad
 \mathcal D_{X,p}=A_p\langle\partial_1,\ldots,\partial_n\rangle,\quad
 \mathcal M_{f,p}=A_p[f^{-1},s]f^s,\\
 [\partial_i,a]=\partial_i(a),\qquad[\partial_i,\partial_j]=0 .
\end{gathered}\end{equation}
The formal basis $f^s$ has action
\begin{equation}\label{eq:formal-action}
 \partial_i(af^s)=\left(\partial_i a+sa\frac{\partial_i f}{f}\right)f^s.
\end{equation}
\begin{definition}
The local and global Bernstein ideals and their monic generators are
\begin{align}
 B_{f,p}&=\{b\in\mathbb C[s]:\exists P\in\mathcal D_{X,p}[s],\
                    P(ff^s)=bf^s\}=(b_{f,p}),\\
 B_f&=\{b\in\mathbb C[s]:\exists P\in
       \mathbb C[x]\langle\partial_x\rangle[s],\
                    P(ff^s)=bf^s\}=(b_f).
\end{align}
Bernstein's theorem gives $B_{f,p},B_f\neq(0)$ \cite{Ber72,Kas76}.
Replacing $A_p$ by $\mathcal O^{\rm an}_{X,p}$ defines $B^{\rm an}_{f,p}$ and $b^{\rm an}_{f,p}$.
\end{definition}
\begin{lemma}\label{lem:algebraic}
For $p\in\mathbb A^n$ and $0\neq f\in\mathbb C[x]$,
$B^{\rm an}_{f,p}=B_{f,p}$ and $b^{\rm an}_{f,p}=b_{f,p}$.
There exist $d\in\mathbb C[x]$, $q\geq0$ and
$p_\beta\in\mathbb C[x,d^{-1},s]$ such that
\begin{equation}\label{eq:bern-equation}
 d(p)\neq0,\quad P(s)=\sum_{|\beta|\leq q}p_\beta(x,s)\partial_x^\beta,\quad
 P(s)f^{s+1}=b_{f,p}(s)f^s.
\end{equation}
Moreover $f(p)=0\Rightarrow b_{f,p}(-1)=0$.
\end{lemma}
\begin{proof}
The inclusion $A_p\subset\mathcal O^{\rm an}_{X,p}$ gives
$B_{f,p}\subset B^{\rm an}_{f,p}$. For $b\in B^{\rm an}_{f,p}$ choose
\begin{equation}
 P^{\rm an}=\sum_{|\beta|\leq q}\sum_{j=0}^t a_{\beta j}(x)s^j\partial^\beta,\quad
 a_{\beta j}\in\mathcal O^{\rm an}_{X,p},\quad P^{\rm an}f^{s+1}=bf^s .
\end{equation}
Define the explicit coefficient recurrence
\begin{equation}\begin{gathered}
 T_0=f,\quad T_{\beta+e_i}=\partial_iT_\beta+
        s\frac{\partial_i f}{f}T_\beta,\quad
 \partial^\beta f^{s+1}=T_\beta f^s,\\
 f^qT_\beta\in\mathbb C[x,s]\quad(|\beta|\leq q),\quad
 H=\max\left(\deg_s b,\max_{|\beta|\leq q,\ 0\leq j\leq t}\deg_s(s^jf^qT_\beta)\right).
\end{gathered}\end{equation}
Set
\begin{equation}
 M_{h,(\beta,j)}=[s^h](s^jf^qT_\beta),\quad
 c_h=[s^h](f^qb),\quad 0\leq h\leq H,\quad
 B=(t+1)\#\{\beta\geq0:|\beta|\leq q\}.
\end{equation}
Then $M\in\operatorname{Mat}_{(H+1)\times B}(A_p)$, $c\in A_p^{H+1}$,
$M(a_{\beta j})=c$, and in $\widehat A_p=\mathbb C[[x-p]]$,
\begin{equation}
 [c]\otimes1=0\text{ in }\operatorname{coker}(M)\otimes_{A_p}\widehat A_p
 \Longrightarrow[c]=0
 \Longrightarrow\exists v\in A_p^B,\ Mv=c .
\end{equation}
The first implication is faithful flatness \cite[Tag 00MC]{Stacks}.
The last equation gives
\begin{equation}
 \left(\sum_{\beta,j}v_{\beta j}s^j\partial^\beta\right)f^{s+1}=bf^s,
 \qquad b\in B_{f,p},\qquad B^{\rm an}_{f,p}\subset B_{f,p}.
\end{equation}
Write $v_{\beta j}=a'_{\beta j}/d_{\beta j}$ with $d_{\beta j}(p)\neq0$;
$d=\prod_{\beta,j}d_{\beta j}$ gives \eqref{eq:bern-equation}.
For $f(p)=0$,
\begin{equation}
 b_{f,p}(-1)f^{-1}=P(-1)(1),\quad
 b_{f,p}(-1)=fP(-1)(1),\quad
 b_{f,p}(-1)=f(p)P(-1)(1)(p)=0 .
\end{equation}
\end{proof}
\begin{lemma}\label{lem:units}
Let $f\in A_p\setminus\{0\}$, $v\in A_p^\times$, $r\geq0$, $q\in\mathbb A^r$
and $\widetilde f(x,y)=f(x)$ at $(p,q)$. Then
\begin{equation}
 B_{vf,p}=B_{f,p},\qquad B_{\widetilde f,(p,q)}=B_{f,p}.
\end{equation}
If $Pf^{s+1}=bf^s$ has coefficients in $\mathbb C[x,d^{-1},s]$, then
\begin{equation}
 U_d=\{x:d(x)\neq0\},\qquad b\in B_{f,q'}\quad(\forall q'\in U_d).
\end{equation}
\end{lemma}
\begin{proof}
Define
\begin{equation}\begin{gathered}
 \Phi_v:\mathcal D_{X,p}[s]\to\mathcal D_{X,p}[s],\quad
 a\mapsto a,\quad\partial_i\mapsto\partial_i-sv^{-1}\partial_i v,\\
 T_v:\mathcal M_{f,p}\to\mathcal M_{vf,p},\qquad af^s\mapsto a(vf)^s .
\end{gathered}\end{equation}
These maps satisfy
\begin{align}
 [\Phi_v(\partial_i),a]&=\partial_i a,\quad
 [\Phi_v(\partial_i),\Phi_v(\partial_j)]
 =-s\bigl(\partial_i(v^{-1}\partial_jv)-\partial_j(v^{-1}\partial_iv)\bigr)=0,\notag\\
 \Phi_{v^{-1}}\Phi_v&=1,\quad T_v(Pu)=\Phi_v(P)T_v(u),\quad
 T_v(f^{s+1})=v^{-1}(vf)^{s+1}.
\end{align}
Hence
\begin{equation}
 Pf^{s+1}=bf^s
 \Longrightarrow(\Phi_v(P)\circ v^{-1})(vf)^{s+1}=b(vf)^s,\quad
 B_{f,p}\subset B_{vf,p}\subset B_{v^{-1}(vf),p}=B_{f,p}.
\end{equation}
For the additional variables,
\begin{equation}
 \sum_{\beta,\gamma}a_{\beta\gamma}(x,y,s)
 \partial_x^\beta\partial_y^\gamma f^{s+1}
 =\sum_\beta a_{\beta0}(x,y,s)\partial_x^\beta f^{s+1}.
\end{equation}
Restriction $a(x,y)\mapsto a(x,q)$ gives
$B_{\widetilde f,(p,q)}\subset B_{f,p}$; extension of $x$-operators gives the reverse inclusion.
Finally $\mathbb C[x,d^{-1}]\subset\mathcal O_{X,q'}$ for $q'\in U_d$, so the equation remains valid there.
\end{proof}

\subsection{Zeta functions, pole orders and monodromy}
\begin{definition}\label{def:zeta}
Let $\pi:Y\to\mathbb A^n$ be proper birational, $Y$ smooth,
$\pi:Y\setminus\pi^{-1}(V(f))\xrightarrow{\sim}\mathbb A^n\setminus V(f)$, and
$D=(\pi^{-1}V(f))_{\rm red}=\bigcup_{i\in T}E_i$ simple normal crossing.
Include strict transforms among the $E_i$, and set
\begin{equation}\begin{gathered}
 N_i=\operatorname{ord}_{E_i}(f\circ\pi),\quad
 \nu_i=1+\operatorname{ord}_{E_i}\pi^*(dx_1\wedge\cdots\wedge dx_n),\\
 E_I^\circ=(\bigcap_{i\in I}E_i)\setminus\bigcup_{i\notin I}E_i,\quad
 \bigcap_{i\in\varnothing}E_i=Y,\quad
 \chi_c(V)=\sum_{j\geq0}(-1)^j\dim H_c^j(V,\mathbb C).
\end{gathered}\end{equation}
On a chart $E_i=V(y_i)$,
\begin{equation}\begin{gathered}
 f\circ\pi=u\prod_{i=1}^ey_i^{N_i},\qquad
 \pi^*(dx_1\wedge\cdots\wedge dx_n)
 =v\prod_{i=1}^ey_i^{\nu_i-1}\,dy_1\wedge\cdots\wedge dy_n,\quad u,v\in\mathcal O_Y^\times .
\end{gathered}\end{equation}
Define
\begin{align}
 Z^{\mathrm{top}}_{f,p}(s)
 &=\sum_{I\subset T}\chi_c(E_I^\circ\cap\pi^{-1}(p))
                  \prod_{i\in I}(\nu_i+sN_i)^{-1},\label{eq:ztop-local}\\
 Z^{\mathrm{top}}_f(s)
 &=\sum_{I\subset T}\chi_c(E_I^\circ)
                  \prod_{i\in I}(\nu_i+sN_i)^{-1}.\label{eq:ztop-global}
\end{align}
For $R=(s-s_0)^vA/C\neq0$ with $A(s_0)C(s_0)\neq0$, put
$\operatorname{ord}_{s_0}R=v$ and $\operatorname{pord}_{s_0}R=\max(0,-v)$.
For $R=0$ these values are $+\infty$ and $0$.
\end{definition}
\begin{proposition}\label{prop:poles}
For any two resolutions $\pi,\pi'$ in Definition \ref{def:zeta},
\begin{equation}
 Z^{\mathrm{top},\pi}_{f,p}=Z^{\mathrm{top},\pi'}_{f,p},\quad
 Z^{\mathrm{top},\pi}_f=Z^{\mathrm{top},\pi'}_f,\quad
 \operatorname{Poles}Z^{\mathrm{top}}_{f,p}
 \subset\{-\nu_i/N_i:i\in T\}\subset\mathbb Q_{<0}.
\end{equation}
For $0\neq b\in\mathbb C[s]$ and $Z\in\mathbb C(s)$,
\begin{equation}\label{eq:pole-order}
 bZ\in\mathbb C[s]\Longleftrightarrow
 \operatorname{pord}_{s_0}Z\leq\operatorname{ord}_{s_0}b\quad(\forall s_0\in\mathbb C).
\end{equation}
\end{proposition}
\begin{proof}
The first identities are resolution independence \cite{DL92}.
Since $N_i,\nu_i\geq1$,
\begin{equation}
 \left(\prod_{i\in T}(\nu_i+sN_i)\right)Z^{\mathrm{top}}_{f,p}\in\mathbb C[s],
 \qquad \nu_i+sN_i=0\Longleftrightarrow s=-\nu_i/N_i<0 .
\end{equation}
For a reduced fraction $Z=A/C\neq0$,
\begin{equation}
 bZ\in\mathbb C[s]\Longleftrightarrow C\mid bA
 \Longleftrightarrow C\mid b
 \Longleftrightarrow\operatorname{ord}_{s_0}C\leq\operatorname{ord}_{s_0}b
 \quad(\forall s_0).
\end{equation}
At zeros of $C$, $\operatorname{pord}_{s_0}Z=\operatorname{ord}_{s_0}C$;
at all other points its pole order is zero. For $Z=0$ the assertion is immediate.
\end{proof}
\begin{theorem}[Root--monodromy theorem, \cite{Kas83,Mal83}]\label{thm:monodromy}
Let $p\in V(f)$ and $\rho\in\mathbb C$ with $b_{f,p}(\rho)=0$.
For $q\in V(f)$ and Milnor data $0<|\delta|\ll\varepsilon\ll1$, write
\begin{equation}\begin{gathered}
 F_{f,q}=B_\varepsilon(q)\cap f^{-1}(\delta),\quad
 \gamma(t)=\delta e^{2\pi\sqrt{-1}t}\ (0\leq t\leq1),\\
 T_{f,q}^j:H^j(F_{f,q},\mathbb C)\xrightarrow{\sim}H^j(F_{f,q},\mathbb C)
\end{gathered}\end{equation}
for continuation along $\gamma$. There is an open $V_0\ni p$ such that
\begin{equation}\begin{gathered}
 \forall V\text{ open},\ p\in V\subset V_0
 \Longrightarrow\exists q\in V\cap V(f),\ \exists j\geq0,\\
 \ker(T_{f,q}^j-e^{2\pi\sqrt{-1}\rho}\operatorname{id})\neq0 .
\end{gathered}\end{equation}
\end{theorem}

\subsection{Logarithmic complexes and the trace}
For $Y$ smooth projective of dimension $n$ and $D=\bigcup_{E\in\mathcal E}E$ simple normal crossing, use
\begin{equation}\begin{gathered}
 D|_U=V(y_1\cdots y_e),\quad
 \Omega_Y^1(\log D)|_U=\bigoplus_{i\leq e}\mathcal O_Ud\log y_i
                   \oplus\bigoplus_{j>e}\mathcal O_Udy_j,\\
 \Omega_Y^p(\log D)=\bigwedge^p\Omega_Y^1(\log D),\qquad K_Y=\Omega_Y^n .
\end{gathered}\end{equation}
For a complex $(C^\bullet,d_C)$ with quasi-coherent terms, choose a finite ordered affine cover $\mathfrak U=(U_a)$ with affine intersections $U_{\boldsymbol a}=\bigcap_iU_{a_i}$.
Set
\begin{equation}\begin{gathered}
 \check C^c(\mathfrak U,C^p)=\prod_{a_0<\cdots<a_c}\Gamma(U_{\boldsymbol a},C^p),\\
 (\delta_{\check C}v)_{a_0\ldots a_{c+1}}
 =\sum_{i=0}^{c+1}(-1)^i
 v_{a_0\ldots\widehat a_i\ldots a_{c+1}}|_{U_{a_0\ldots a_{c+1}}}.
\end{gathered}\end{equation}
The totalization convention is
\begin{equation}\label{eq:cech-convention}\begin{gathered}
 \operatorname{Tot}^j\check C(C^\bullet)=
 \bigoplus_{c+p=j}\check C^c(\mathfrak U,C^p),\qquad
 \mathsf D|_{\check C^c(C^p)}=\delta_{\check C}+(-1)^cd_C,\\
 \mathbb H^j(Y,C^\bullet)=H^j(\operatorname{Tot}\check C(C^\bullet))
                       =H^j(R\Gamma(Y,C^\bullet)).
\end{gathered}\end{equation}
The last equality follows from $H^{>0}(U_{\boldsymbol a},C^p)=0$ and also applies to $\mathbb C$-linear differentials \cite{Stacks}.
\begin{proposition}\label{prop:trace-input}
For a smooth connected proper $d$-fold $X$, define
$\operatorname{Tr}_X:H^d(X,K_X)\to\mathbb C$ by
$\operatorname{Tr}_X(c)=\langle c,1_X\rangle_{\rm SD}$.
For a smooth Cartier divisor $j:Z\hookrightarrow X$ let
\begin{equation}\label{eq:adjunction-trace}\begin{gathered}
 0\to K_X\to K_X(Z)\xrightarrow{\operatorname{Res}}j_*K_Z\to0,\qquad
 \partial_j:H^{d-1}(Z,K_Z)\to H^d(X,K_X),\\
 \operatorname{Tr}_X\partial_j=\operatorname{Tr}_Z,\qquad
 \operatorname{Tr}_Z=\sum_{Z_\lambda\in\pi_0(Z)}\operatorname{Tr}_{Z_\lambda}.
\end{gathered}\end{equation}
If $X$ is toric with character lattice $M_X$ and $H_\Delta$ is globally generated with full-dimensional lattice polytope $\Delta$, then
\begin{equation}\label{eq:toric-degree}
 \operatorname{Tr}_X(c_1(H_\Delta)^d)=d!\operatorname{vol}_{M_X}(\Delta).
\end{equation}
Here $\operatorname{covol}(M_X)=1$ and, for local frames $e_a=g_{ab}e_b$,
$c_1(H_\Delta)=[(d\log g_{ab})_{ab}]\in H^1(X,\Omega_X^1)$.
\end{proposition}
\begin{proof}
Serre duality and naturality \cite{Stacks} give
\begin{equation}
 \operatorname{Tr}_X(\partial_jc)=\langle\partial_jc,1_X\rangle_{\rm SD}
 =\langle c,j^*1_X\rangle_{\rm SD}
 =\sum_{Z_\lambda}\langle c|_{Z_\lambda},1_{Z_\lambda}\rangle_{\rm SD}
 =\operatorname{Tr}_Z(c).
\end{equation}
The toric degree theorem \cite[Section 13.4]{CLS11} gives
$\operatorname{Tr}_X(c_1(H_\Delta)^d)=(H_\Delta^d)
=d!\operatorname{vol}_{M_X}(\Delta)$.
\end{proof}

\section{The pairing and regularity method}\label{sec:method}
\subsection{Lattices over a parameter ring}
Fix a commutative $\mathbb C$-algebra $R$ and the data
\begin{equation}\begin{gathered}
 Y/\mathbb C\text{ smooth projective},\quad\dim Y=n,\quad
 D=\bigcup_{E\in\mathcal E}E\text{ simple normal crossing},\\
 \alpha\in H^0(Y,\Omega_Y^1(\log D))\otimes R,\quad
 d\alpha=0,\quad \operatorname{Res}_E\alpha=\rho_E\in R .
\end{gathered}\end{equation}
The finite set $\mathcal E$ is ordered. For $\varepsilon\in\{1,-1\}$ and
$a\in\mathbb Z^{\mathcal E}$ define
\begin{equation}\label{eq:lattice}
 L(a)=\mathcal O_Y(-\sum_Ea_EE),\quad
 K_\varepsilon(a)^p=\Omega_Y^p(\log D)\otimes L(a)\otimes R,\quad
 \nabla_\varepsilon=d+\varepsilon\alpha\wedge .
\end{equation}
Write $K_+=K_1$, $K_-=K_{-1}$,
$a\leq b\Longleftrightarrow a_E\leq b_E\ (\forall E)$ and
$(e_E)_H=1_{H=E}$. On a chart $D=V(y_1\cdots y_e)$ use
$\epsilon_i=d\log y_i$ for $i\leq e$ and $\epsilon_i=dy_i$ otherwise. Set
\begin{equation}
 \operatorname{ord}^{\log}_E(\sum_Ih_I\epsilon_I)=
 \min_{h_I\neq0}\operatorname{ord}_Eh_I .
\end{equation}
For the frame $y^a=\prod_{i\leq e}y_i^{a_{E_i}}$,
\begin{equation}\label{eq:lattice-residue}
 y^{-a}\nabla_\varepsilon(y^a\eta)=d\eta+\lambda\wedge\eta,\quad
 \lambda=\varepsilon\alpha+\sum_{i\leq e}a_{E_i}d\log y_i,\quad
 \operatorname{Res}_{E_i}\lambda=\varepsilon\rho_{E_i}+a_{E_i}.
\end{equation}
\begin{lemma}[Normal contraction]\label{lem:normal-homotopy}
Fix $\varepsilon,a$, $E=V(y_1)$ and $d\geq1$. Put
\begin{equation}\begin{gathered}
 Q_{E,d}=K_\varepsilon(a)/K_\varepsilon(a+de_E),\quad
 v=y_1\partial_{y_1},\quad\lambda_j=\varepsilon\rho_E+a_E+j\quad(0\leq j<d),\\
 \iota_v(\epsilon_{i_1}\wedge\cdots\wedge\epsilon_{i_p})
 =\sum_{h=1}^p(-1)^{h-1}\epsilon_{i_h}(v)
 \epsilon_{i_1}\wedge\cdots\widehat{\epsilon_{i_h}}\cdots\wedge\epsilon_{i_p}.
\end{gathered}\end{equation}
On $Q_{E,1}$ the local maps $\iota_v:Q_{E,1}^p\to Q_{E,1}^{p-1}$ agree on overlaps and satisfy
\begin{equation}\label{eq:reduced-cart}
 \nabla_\varepsilon\iota_v+\iota_v\nabla_\varepsilon=\lambda_0\operatorname{id}.
\end{equation}
If $\lambda_j\in R^\times$ for $0\leq j<d$, define
\begin{equation}\begin{gathered}
 P_d(X)=\prod_{j=0}^{d-1}(X-\lambda_j),\quad
 Q_d(X)=\frac{1-\prod_{j=0}^{d-1}(1-X/\lambda_j)}X\in R[X],\\
 M_v=\nabla_\varepsilon\iota_v+\iota_v\nabla_\varepsilon,\qquad H=\iota_vQ_d(M_v).
\end{gathered}\end{equation}
Locally on $Q_{E,d}$,
\begin{equation}\label{eq:thick-homotopy}
 P_d(M_v)=0,\qquad \nabla_\varepsilon H+H\nabla_\varepsilon=1.
\end{equation}
For $E'=V(y_i)\neq E$ and $h\geq1$, all these operators preserve
$y_i^hQ_{E,d}$; on the reduced quotient the restriction map $\rho$ satisfies
$\rho\iota_v=\iota_v\rho$.
\end{lemma}
\begin{proof}
In the frame \eqref{eq:lattice-residue}, $\lambda(v)=\lambda_0+y_1b$ and Cartan's identity gives
\begin{align}
 M_v(c\epsilon_I)&=(y_1\partial_{y_1}c+(\lambda_0+y_1b)c)\epsilon_I,\notag\\
 (M_v-\lambda_j)(y_1^jc\epsilon_I)
 &=y_1^{j+1}(\partial_{y_1}c+bc)\epsilon_I .
\end{align}
Thus $(M_v-\lambda_j)y_1^jQ_{E,d}\subset y_1^{j+1}Q_{E,d}$, and
\begin{equation}
 P_d(M_v)Q_{E,d}\subset y_1^dQ_{E,d}=0,\quad
 [M_v,\nabla_\varepsilon]=[M_v,\iota_v]=0,\quad
 \nabla_\varepsilon H+H\nabla_\varepsilon
 =1-\prod_j(1-M_v/\lambda_j)=1 .
\end{equation}
For another adapted coordinate system $\widetilde y_i=c_iy_i$ and $\widetilde z_j$,
\begin{equation}\begin{gathered}
 v(\widetilde y_1)/\widetilde y_1=1+y_1\partial_{y_1}\log c_1,\quad
 v(\widetilde y_i)/\widetilde y_i=y_1\partial_{y_1}\log c_i\ (i\neq1),\\
 v(\widetilde z_j)=y_1\partial_{y_1}\widetilde z_j,\quad
 v-\widetilde v\in y_1T_Y(-\log D),\quad
 (\iota_v-\iota_{\widetilde v})Q_{E,1}=0 .
\end{gathered}\end{equation}
Finally
\begin{equation}
 \iota_v(y_i^h\eta)=y_i^h\iota_v\eta,\qquad
 \nabla_\varepsilon(y_i^h\eta)=
 y_i^h(\nabla_\varepsilon\eta+h\,d\log y_i\wedge\eta).
\end{equation}
The same invariance holds for every polynomial in $M_v$, hence for $H$.
\end{proof}
\begin{corollary}\label{cor:lattice-compare}
Let $a\leq b$ and assume
$\varepsilon\rho_E+j\in R^\times$ for every $E$ and $a_E\leq j<b_E$.
Then, for all $i\in\mathbb Z$,
\begin{equation}
 \mathcal H^i(K_\varepsilon(b))\xrightarrow{\sim}\mathcal H^i(K_\varepsilon(a)),
 \qquad\mathbb H^i(Y,K_\varepsilon(b))\xrightarrow{\sim}\mathbb H^i(Y,K_\varepsilon(a)).
\end{equation}
If $R$ is a field and $\varepsilon\rho_E+j\neq0$ for all $(E,j)\in\mathcal E\times\mathbb Z$, then
\begin{equation}
 \mathbb H^i(Y,K_\varepsilon(a))\xrightarrow{\sim}
 \mathbb H^i(Y,(\Omega_Y^\bullet(*D)\otimes R,\nabla_\varepsilon)).
\end{equation}
\end{corollary}
\begin{proof}
Choose $a=a^{(0)}\leq\cdots\leq a^{(N)}=b$ with
$a^{(h+1)}-a^{(h)}=e_{E_h}$. On
$Q_h=K_\varepsilon(a^{(h)})/K_\varepsilon(a^{(h+1)})$,
\begin{equation}
 h_h=(\varepsilon\rho_{E_h}+a^{(h)}_{E_h})^{-1}\iota_{v_{E_h}},
 \quad\nabla_\varepsilon h_h+h_h\nabla_\varepsilon=1,\quad
 \mathcal H^i(Q_h)=0 .
\end{equation}
The exact sequence
$0=\mathcal H^{i-1}(Q_h)\to\mathcal H^i(K_\varepsilon(a^{(h+1)}))
\to\mathcal H^i(K_\varepsilon(a^{(h)}))\to\mathcal H^i(Q_h)=0$
gives the asserted isomorphisms.
For the meromorphic comparison,
\begin{equation}
 \Omega_Y^p(*D)=\varinjlim_m\Omega_Y^p(\log D)(mD),\quad
 \mathcal H^i(\varinjlim_mK_\varepsilon(-m\boldsymbol1))
 =\varinjlim_m\mathcal H^i(K_\varepsilon(-m\boldsymbol1)).
\end{equation}
Every transition and every map from a fixed lattice induces an isomorphism by the first assertion.
\end{proof}

\subsection{Explicit comparisons and denominator labels}
\begin{proposition}\label{prop:comparison-cochain}
Let $C=K_\varepsilon(a)$, $C'=K_\varepsilon(a+e_E)$,
$Q=C/C'$, $\pi:C\to Q$ and $\lambda=\varepsilon\rho_E+a_E\in R^\times$.
On the affine cover of \eqref{eq:cech-convention}, define
\begin{equation}
 h=\lambda^{-1}\iota_v,\quad
 d_v|_{\check C^c(Q^p)}=(-1)^cd_Q,\quad
 h_v|_{\check C^c(Q^p)}=(-1)^ch,\quad
 \mathsf D=\delta_{\check C}+d_v .
\end{equation}
Choose coefficientwise $\mathbb C$-linear sections
$\sigma_{\boldsymbol\beta}^p:\Gamma(U_{\boldsymbol\beta},Q^p)
\to\Gamma(U_{\boldsymbol\beta},C^p)$, $\pi\sigma_{\boldsymbol\beta}^p=1$,
and tensor them with $R$. Let $\sigma$ be their direct sum and put
\begin{equation}
 \mathsf H=h_v(1+\delta_{\check C}h_v)^{-1}
 =\sum_{j=0}^{n}(-1)^jh_v(\delta_{\check C}h_v)^j .
\end{equation}
For $\mathsf Dc=0$ in $\operatorname{Tot}^N\check C(C)$,
\begin{equation}\label{eq:cochain-replacement}
 v=\sigma\mathsf H\pi(c),\quad
 c'=c-\mathsf Dv\in\operatorname{Tot}^N\check C(C'),\quad
 \mathsf Dc'=0,\quad[c']\mapsto[c].
\end{equation}
If $\alpha$ and $c$ are defined over a parameter algebra $A\subset R$, all additional parameter denominators in $c'$ are powers of $\lambda$.
\end{proposition}
\begin{proof}
The bidegrees and relations are
\begin{equation}\begin{gathered}
 \deg\delta_{\check C}=(1,0),\quad\deg h_v=(0,-1),\quad
 (\delta_{\check C}h_v)^{n+1}=0,\quad h_v^2=0,\\
 d_vh_v+h_vd_v=1,\qquad d_v\delta_{\check C}=-\delta_{\check C}d_v .
\end{gathered}\end{equation}
For $A_0=1+\delta_{\check C}h_v$,
\begin{align}
 \mathsf DA_0&=d_v+\delta_{\check C}-\delta_{\check C}d_vh_v
 =d_v+\delta_{\check C}h_vd_v=A_0d_v,\notag\\
 A_0h_v&=h_v,\quad\mathsf H=A_0h_vA_0^{-1},\quad
 \mathsf D\mathsf H+\mathsf H\mathsf D
 =A_0(d_vh_v+h_vd_v)A_0^{-1}=1 .
\end{align}
The sections exist because
$H^1(U_{\boldsymbol\beta},C'^p)=0$ makes
$\Gamma(U_{\boldsymbol\beta},C^p)\to\Gamma(U_{\boldsymbol\beta},Q^p)$ surjective.
For a quotient basis $(q_\gamma)$ and lifts $\widetilde q_\gamma$, take
$\sigma(\sum_\gamma r_\gamma q_\gamma)=\sum_\gamma r_\gamma\widetilde q_\gamma$.
Then
\begin{equation}\begin{gathered}
 \pi(c')=\pi(c)-\mathsf D\mathsf H\pi(c)=\mathsf H\mathsf D\pi(c)=0,\quad
 \mathsf Dc'=\mathsf Dc-\mathsf D^2v=0,\\
 c-c'=\mathsf Dv,\qquad
 \mathsf H=\sum_{j=0}^n\lambda^{-j-1}H_j
 \quad(H_j\text{ defined over }A).
\end{gathered}\end{equation}
These identities prove the representative and denominator assertions.
\end{proof}
\begin{proposition}[Restriction resolution]\label{prop:restriction-resolution}
Let $a\leq b$, $\eta\in H^0(Y,K_-(a)^n)$, and put
\begin{equation}
 d_E=b_E-a_E,\quad\mathcal E_d=\{E:d_E>0\},\quad
 I_{Z_F}=\sum_{E\in F}\mathcal O_Y(-d_EE),\quad Z_\varnothing=Y.
\end{equation}
On the ordered affine cover define
\begin{equation}\label{eq:triple-complex}
 A^{r,c,p}=\bigoplus_{\substack{F\subset\mathcal E_d,\ |F|=r\\
 \beta_0<\cdots<\beta_c}}
 \Gamma(U_{\boldsymbol\beta}\cap Z_F,K_-(a)^p|_{Z_F}),\qquad
 \operatorname{Tot}^N A=\bigoplus_{r+c+p=N}A^{r,c,p}.
\end{equation}
For $F=(E_1<\cdots<E_{r+1})$ and
$\boldsymbol\beta=(\beta_0<\cdots<\beta_{c+1})$, set
\begin{align}
 (\delta_Bu)_{F,\boldsymbol\beta}
 &=\sum_{h=1}^{r+1}(-1)^{h-1}
 u_{F\setminus\{E_h\},\boldsymbol\beta}|_{Z_F},\notag\\
 (\delta_Cu)_{F,\boldsymbol\beta}
 &=\sum_{h=0}^{c+1}(-1)^h
 u_{F,\boldsymbol\beta\setminus\{\beta_h\}}|_{U_{\boldsymbol\beta}},\quad
 \delta=\delta_B+(-1)^r\delta_C,\quad
 \mathsf D=\delta+(-1)^{r+c}\nabla_- .
\end{align}
Then $H^N(\operatorname{Tot}A)=\mathbb H^N(Y,K_-(b))$.
Assume additionally $R=\operatorname{Frac}(A_0)$,
$\alpha\in H^0(\Omega_Y^1(\log D))\otimes A_0$, and
$-\rho_E+a_E+j\neq0$ for $E\in\mathcal E_d$, $0\leq j<d_E$.
For $F\neq\varnothing$, let $H_{F,\boldsymbol\beta}$ be the operator
\eqref{eq:thick-homotopy} for $E=\min F$, restricted to $U_{\boldsymbol\beta}\cap Z_F$.
Define
\begin{equation}\label{eq:cube-representative}\begin{gathered}
 c_0|_{\varnothing,\beta}=\eta|_{U_\beta},\quad
 c_j\in\bigoplus_{r+c=j}A^{r,c,n-j},\\
 (c_j)_{F,\boldsymbol\beta}
 =(-1)^{j+1}H_{F,\boldsymbol\beta}(\delta c_{j-1})_{F,\boldsymbol\beta}
 \quad(F\neq\varnothing),\qquad
 (c_j)_{\varnothing,\boldsymbol\beta}=0\quad(j>0).
\end{gathered}\end{equation}
Then $c=\sum_{j=0}^nc_j$ is a cocycle mapping to $[\eta]$.
If $\eta$ is polynomial over $A_0$, its coefficients satisfy
\begin{equation}\label{eq:label-control}\begin{split}
 (c_j)_{F,\boldsymbol\beta}\in&
 \Gamma(U_{\boldsymbol\beta}\cap Z_F,
       (\Omega_Y^{n-j}(\log D)\otimes L(a))|_{Z_F})\\
 &\otimes_\mathbb C A_0[(-\rho_E+a_E+h)^{-1}:E\in F,\ 0\leq h<d_E].
\end{split}\end{equation}
A nonzero coefficient requires $U_{\boldsymbol\beta}\cap Z_F\neq\varnothing$.
\end{proposition}
\begin{proof}
For $A=\mathcal O_Y(U)$ and adapted parameters,
\begin{equation}\begin{gathered}
 \mathcal O_{Z_F}(U)=A/(y_E^{d_E}:E\in F),\\
 \operatorname{Tor}_j^A(A/(y_E^{d_E}),A/(y_H^{d_H}:H\in I))=0
 \quad(E\notin I,\ j>0),\\
 H^j\left(\bigotimes_{E\in\mathcal E_d}[A\to A/(y_E^{d_E})]\right)
 =\begin{cases}(\prod_Ey_E^{d_E}),&j=0,\\0,&j\neq0.\end{cases}
\end{gathered}\end{equation}
Tensoring with the locally free geometric term of $K_-(a)^p$ gives
$K_-(b)^p$ in degree zero. The identities
$[\nabla_-,\rho_{F,G}]=0$, $\delta_B^2=\delta_C^2=0$,
$\delta_B\delta_C=\delta_C\delta_B$ imply $\delta^2=\mathsf D^2=0$.
Affine acyclicity identifies the hypercohomology.
The recursive cocycle equations are
\begin{equation}\begin{gathered}
 \nabla_-c_0=0,\quad
 \nabla_-\delta c_{j-1}=\delta\nabla_-c_{j-1}
 =(-1)^j\delta^2c_{j-2}=0,\\
 \nabla_-c_j=(-1)^{j+1}\nabla_-H\delta c_{j-1}
 =(-1)^{j+1}\delta c_{j-1}.
\end{gathered}\end{equation}
For $v=\delta c_n$ of internal degree zero,
$\nabla_-v=0$ and $Hv=0$ imply
$v=(\nabla_-H+H\nabla_-)v=0$.
Thus $\mathsf Dc=0$, and projection to $F=\varnothing$ gives $\eta$.
Each $H_{F,\boldsymbol\beta}$ introduces only factors of
$-\rho_{\min F}+a_{\min F}+h$.
Since every restriction has $F'\subset F$,
\begin{equation}
 A_0[(-\rho_E+a_E+h)^{-1}:E\in F']
 \subset A_0[(-\rho_E+a_E+h)^{-1}:E\in F],
\end{equation}
proving \eqref{eq:label-control} by induction.
\end{proof}

\subsection{Complementary lattices and intersection numbers}
\begin{proposition}\label{prop:pairing}
For $a_\pm\in\mathbb Z^{\mathcal E}$ with $a_{+,E}+a_{-,E}\geq1$, put
\begin{equation}
 C_D^\bullet=(\Omega_Y^\bullet(\log D)(-D),d)\otimes R,\quad
 \mu:K_+(a_+)\otimes K_-(a_-)\to C_D^\bullet,\quad
 \mu(\xi\otimes\eta)=\xi\wedge\eta .
\end{equation}
The induced pairing is
\begin{equation}\label{eq:pairing}
 \langle x,y\rangle_R=
 \operatorname{Tr}_Y^{\mathrm{dR}}\bigl(\mathbb H^{2n}(\mu)(x\smile y)\bigr)\in R,\quad
 x\in\mathbb H^n(K_+(a_+)),\ y\in\mathbb H^n(K_-(a_-)).
\end{equation}
Use the positive-first normalization
$\langle\, ,\,\rangle=(2\pi\sqrt{-1})^{-n}\langle\, ,\,\rangle_{\mathrm{ch}}$
of \cite{MH23}. Over a field with $\rho_E\notin\mathbb Z$, lattice comparison preserves this scalar.
For $\omega\in H^0(Y,K_+(a_+)^n)$, define
\begin{equation}\label{eq:coherent-pairing}\begin{gathered}
 m_\omega:K_-(a_-)\to K_Y[0]\otimes R,\quad
 m_\omega^0(h)=h\omega,\quad m_\omega^{p>0}=0,\\
 \langle[\omega],y\rangle_R=\operatorname{Tr}_Y\mathbb H^n(m_\omega)(y).
\end{gathered}\end{equation}
\end{proposition}
\begin{proof}
For $\xi\in K_+^p$, $\eta\in K_-^q$,
\begin{equation}
 (d\xi+\alpha\wedge\xi)\wedge\eta+
 (-1)^p\xi\wedge(d\eta-\alpha\wedge\eta)=d(\xi\wedge\eta).
\end{equation}
The order condition gives
$L(a_+)L(a_-)=\mathcal O_Y(-\sum_E(a_{+,E}+a_{-,E})E)
\subset\mathcal O_Y(-D)$.
The trace over $R$ is $\operatorname{Tr}_\mathbb C\otimes\operatorname{id}_R$.
For a second pair $b_\pm$, set $c_{\pm,E}=\max(a_{\pm,E},b_{\pm,E})$.
Then the comparison maps are quasi-isomorphisms and
\begin{equation}
 \mu_a|_{K_+(c_+)\otimes K_-(c_-)}
 =\mu_b|_{K_+(c_+)\otimes K_-(c_-)} .
\end{equation}
For a global top form,
$\omega\wedge K_-^{p>0}=0$ and
$\omega K_-^0\subset\Omega_Y^n(\log D)(-D)=K_Y\otimes R$,
which proves \eqref{eq:coherent-pairing}.
\end{proof}
\begin{theorem}[Logarithmic residue formula, {\cite[Theorem 2.2]{MH23}}]\label{thm:residue}
Assume $R=\mathbb C$, $\rho_E\notin\mathbb Z$, and
$\eta_\pm\in H^0(Y,\Omega_Y^n(\log D))$.
For $F=(E_1<\cdots<E_n)$, $p\in D_F=\bigcap_iE_i$, choose $E_i=V(y_i)$ and define
\begin{equation}
 \eta_\pm=h_\pm(y)d\log y_1\wedge\cdots\wedge d\log y_n,\quad
 \operatorname{Res}_{p,F}\eta_\pm=h_\pm(p).
\end{equation}
Then
\begin{equation}\label{eq:residue-formula}
 \langle[\eta_+]_+,[\eta_-]_-\rangle
 =\sum_{\substack{F\subset\mathcal E\\|F|=n}}\sum_{p\in D_F}
 \frac{\operatorname{Res}_{p,F}\eta_+\operatorname{Res}_{p,F}\eta_-}
 {\prod_{E\in F}\rho_E}.
\end{equation}
This also holds in $\mathbb C(\boldsymbol u)$ when
$\rho_E=c_{E,0}+\sum_ic_{E,i}u_i$, $(c_{E,i})_{i\geq1}\neq0$,
and $\alpha,\eta_\pm$ are polynomial in $\boldsymbol u$.
\end{theorem}
\begin{proof}
The cited theorem gives the right-hand side multiplied by $(2\pi\sqrt{-1})^n$
in the normalization $\langle\, ,\,\rangle_{\mathrm{ch}}$.
Our normalization divides by this factor.
For parameters, both sides are rational by the restriction construction.
Write their difference as $P/Q$ with coprime polynomials. On
\begin{equation}
 \mathcal V=\{\boldsymbol u:Q(\boldsymbol u)\neq0,\
             \rho_E(\boldsymbol u)\notin\mathbb Z\ (\forall E)\}
\end{equation}
one has $P=0$ by the complex-valued formula.
The complement is contained in $V(Q)\cup\bigcup_{E,j}V(\rho_E-j)$,
a countable union of proper hypersurfaces; hence
$\overline{\mathcal V}^{\rm Zar}=\mathbb A^{|\boldsymbol u|}$ and $P=0$.
\end{proof}
\begin{corollary}\label{cor:labelled-scalar}
Let $A_0=\mathbb C[u_1,\ldots,u_m]$, $R=\operatorname{Frac}(A_0)$,
$\alpha\in H^0(\Omega_Y^1(\log D))\otimes A_0$, and
$\rho_E=c_{E,0}+\sum_ic_{E,i}u_i$ with $(c_{E,i})_{i\geq1}\neq0$.
Fix $a_+$ and
\begin{equation}
 \omega\in H^0(Y,\Omega_Y^n(\log D)L(a_+))\otimes A_0,\quad
 \eta\in H^0(Y,\Omega_Y^n(*D))\otimes A_0,\quad
 B=\langle[\omega]_+,[\eta]_-\rangle .
\end{equation}
There are a finite set $\Lambda$, $p_\lambda\in A_0$, integers $d_\lambda\geq0$,
and triples $(E_{\lambda h},j_{\lambda h},\varepsilon_{\lambda h})
\in\mathcal E\times\mathbb Z\times\{1,-1\}$ such that
\begin{equation}\label{eq:labelled-scalar}
 B=\sum_{\lambda\in\Lambda}
 \frac{p_\lambda}{\prod_{h=1}^{d_\lambda}
     (\varepsilon_{\lambda h}\rho_{E_{\lambda h}}+j_{\lambda h})},
 \qquad \bigcap_{h=1}^{d_\lambda}E_{\lambda h}\neq\varnothing .
\end{equation}
Repetitions are allowed and the empty intersection is $Y$.
\end{corollary}
\begin{proof}
Set $b=\boldsymbol1-a_+$ and
$a_E=\min(b_E,\operatorname{ord}^{\log}_E\eta)$.
The restriction construction gives a cocycle $c$ with the rings \eqref{eq:label-control}.
Expand $\omega=\sum_\delta\boldsymbol u^\delta\omega_\delta$.
Let $C^\bullet$ be the parameter-independent coherent restriction--cover complex computing $L(b)$, and put
\begin{equation}\begin{gathered}
 Z^n=\ker(d:C^n\to C^{n+1}),\quad B^n=\operatorname{im}(d:C^{n-1}\to C^n),\\
 t_\delta:Z^n\to Z^n/B^n\xrightarrow{\cdot\omega_\delta}H^n(Y,K_Y)
 \xrightarrow{\operatorname{Tr}_Y}\mathbb C .
\end{gathered}\end{equation}
Choose $C^n=Z^n\oplus W^n$ and
$\widetilde t_\delta(z+w)=t_\delta(z)$.
For the internal-degree-zero coefficient write the finite expansion
\begin{equation}
 c^{[0]}=\sum_\lambda r_\lambda e_\lambda,\quad
 r_\lambda=\frac{p_\lambda}{\prod_h(-\rho_{E_{\lambda h}}+j_{\lambda h})},
 \quad e_\lambda\in C^n .
\end{equation}
Its labels lie in $F_\lambda$ and
$Z_{F_\lambda}\cap U_{\boldsymbol\beta_\lambda}\neq\varnothing$.
Thus
\begin{equation}
 B=\sum_{\delta,\lambda}\boldsymbol u^\delta r_\lambda
       \widetilde t_\delta(e_\lambda),\quad
 \bigcap_hE_{\lambda h}\supset
 Z_{F_\lambda}\cap U_{\boldsymbol\beta_\lambda}\neq\varnothing.
\end{equation}
Absorb the complex coefficients and parameter monomials into the numerators.
\end{proof}

\subsection{Transposition and the resonant step}
\begin{proposition}[Bernstein transposition]\label{prop:transpose}
Let $0\neq f,d\in\mathbb C[x]$, $A=\mathbb C[x,d^{-1}]$, and let $\boldsymbol t$ be independent parameters.
Assume
\begin{equation}
 P=\sum_{|\beta|\leq N}p_\beta(x,s)\partial^\beta,\quad
 p_\beta\in A[s],\quad Pf^{s+1}=b(s)f^s,\quad b\in\mathbb C[s].
\end{equation}
On an affine open $U$ where $fd\kappa$ is invertible, suppose
\begin{equation}\begin{gathered}
 \psi=\sum_i\psi_i dx_i,\quad\psi_i\in A[\boldsymbol t],\quad
 \partial_i\psi_j=\partial_j\psi_i,\quad
 \omega_0=dx_1\wedge\cdots\wedge dx_n=\kappa\omega,\\
 \alpha=s\,d\log f+\psi+d\log\kappa,\quad
 D_i^H=\partial_i+\psi_i,\quad (D^H)^\beta=\prod_i(D_i^H)^{\beta_i}.
\end{gathered}\end{equation}
Then
\begin{equation}\label{eq:transpose-M}
 M=\sum_\beta(-1)^{|\beta|}(D^H)^\beta p_\beta\in A[s,\boldsymbol t],
\end{equation}
and
\begin{equation}\label{eq:transpose}
 b[\omega]_+=[fM\omega]_+
 \quad\text{in }H^n(\Gamma(U,\Omega_U^\bullet)[s,\boldsymbol t],d+\alpha\wedge).
\end{equation}
\end{proposition}
\begin{proof}
Multiplication by $\kappa$ is a chain isomorphism because
\begin{equation}
 (d+s\,d\log f+\psi)(\kappa\xi)=\kappa(d+\alpha)\xi .
\end{equation}
Put $D_i^f=\partial_i+s(\partial_i f)/f$.
The closedness identities give
$[D_i^f,D_j^f]=[D_i^H,D_j^H]=0$.
For $a,v\in A[f^{-1},s,\boldsymbol t]$,
\begin{equation}
 (d+s\,d\log f+\psi)(av\,\iota_{\partial_i}\omega_0)
 =(aD_i^fv+(D_i^Ha)v)\omega_0 .
\end{equation}
Therefore
\begin{align}
 [aD_i^fv\,\omega_0]&=-[(D_i^Ha)v\,\omega_0],\notag\\
 [a(D^f)^\beta v\,\omega_0]
 &=(-1)^{|\beta|}[(D^H)^\beta a\,v\omega_0],\notag\\
 b[\omega_0]&=\sum_\beta[p_\beta(D^f)^\beta f\,\omega_0]
 =\left[f\sum_\beta(-1)^{|\beta|}(D^H)^\beta p_\beta\,\omega_0\right].
\end{align}
Apply $\kappa^{-1}$ to obtain \eqref{eq:transpose}.
Finally
$\partial_i(ad^{-h})=(\partial_i a)d^{-h}-ha(\partial_i d)d^{-h-1}\in A$
and $\psi_i\in A[\boldsymbol t]$ imply
$D_i^H(A[s,\boldsymbol t])\subset A[s,\boldsymbol t]$.
\end{proof}
\begin{lemma}[Integral-residue lifting]\label{lem:resonant-lift}
Let $k/\mathbb C$ be a field, $m\in\mathbb Z_{\geq1}$, $\tau=s+m$,
$R=k[s]_{(\tau)}$, and
$S=\coprod_{\alpha\in I}S_\alpha\subset D$ with
$\operatorname{Res}_{S_\alpha}\alpha=s$.
Choose $a\in\mathbb Z^{\mathcal E}$ with $a_{S_\alpha}=-m$, and set
\begin{equation}
 C_0^-=K_-(a),\quad C_1^-=K_-(a+\boldsymbol1_S),\quad
 Q=C_0^-/C_1^-,\quad\pi:C_0^-\to Q.
\end{equation}
Let $A_0\in Z^n(\operatorname{Tot}\check C(C_1^-))$ and
$a_1\in Z^n(\operatorname{Tot}\check C(C_0^-))$.
On the $S_\alpha$-summand of $\check C^c(Q^p)$ define
$H=(-1)^c\iota_{y_\alpha\partial_{y_\alpha}}$, and choose an $R$-linear coefficient section $\sigma$ of $\pi$ on affine cochains.
Then
\begin{equation}\label{eq:resonant-replacement}
 \eta=\sigma H\pi(a_1),\quad
 \widetilde a^-=A_0+\tau a_1+\mathsf D\eta
 \in Z^n(\operatorname{Tot}\check C(C_1^-)),\quad
 [\widetilde a^-]=[A_0]+\tau[a_1].
\end{equation}
All coefficients belong to $R$; no inverse of $\tau$ occurs.
\end{lemma}
\begin{proof}
Disjointness and the residue computation give
\begin{equation}
 Q=\bigoplus_{\alpha\in I}Q_{S_\alpha,1},\quad
 -\rho_{S_\alpha}+a_{S_\alpha}=-s-m=-\tau,\quad
 \mathsf DH+H\mathsf D=-\tau .
\end{equation}
Since $\pi A_0=0$ and $\mathsf Da_1=0$,
\begin{equation}\begin{gathered}
 \pi\widetilde a^-=\tau\pi(a_1)+\mathsf DH\pi(a_1)
 =-H\pi(\mathsf Da_1)=0,\quad
 \mathsf D\widetilde a^-=\mathsf DA_0+\tau\mathsf Da_1+\mathsf D^2\eta=0,\\
 \widetilde a^--(A_0+\tau a_1)=\mathsf D\eta .
\end{gathered}\end{equation}
Both $H$ and $\sigma$ are $R$-linear, proving the integrality assertion.
\end{proof}

\subsection{Extraction and the general criterion}
\begin{definition}\label{def:ct}
For a field $K$, an indeterminate $X$, and $F\in K(X)$, use the embedding and coefficient convention
\begin{equation}\begin{gathered}
 K(X)\hookrightarrow K((X^{-1})),\qquad
 F(X)=\sum_{j\in\mathbb Z}f_jX^j,\quad f_j\in K,\\
 (\exists N\in\mathbb Z)(\forall j>N)f_j=0,\qquad
 \operatorname{CT}_{X=\infty}F=f_0 .
\end{gathered}\end{equation}
For $t\in\mathbb Z_{\geq0}$ and an ordered tuple $\boldsymbol X=(X_1,\ldots,X_t)$ put
\begin{equation}
 \operatorname{CT}^{\rm ord}_{\boldsymbol X=\infty}
 =\operatorname{CT}_{X_t=\infty}\circ\cdots\circ\operatorname{CT}_{X_1=\infty},
 \qquad\operatorname{CT}^{\rm ord}_{\varnothing=\infty}=\operatorname{id}.
\end{equation}
At stage $i$, the coefficient field consists of the rational functions in all variables except $X_i$.
\end{definition}
\begin{lemma}[Constant-term extraction]\label{lem:ct}
Let $r\in\mathbb Z_{\geq1}$, $m,h,N\in\mathbb Z_{\geq0}$, and let
$\boldsymbol s=(s_1,\ldots,s_r)$, $\boldsymbol u=(u_1,\ldots,u_m)$ and $X$
be algebraically independent over $\mathbb C$.
Define
\begin{equation}\begin{gathered}
 A=\mathbb C[\boldsymbol s,\boldsymbol u],\quad K=\mathbb C(\boldsymbol u),\\
 L_\ell=a_\ell X+b_\ell(\boldsymbol s,\boldsymbol u),\quad
 b_\ell=c_{\ell,0}+\sum_{i=1}^rc_{\ell,i}s_i+\sum_{j=1}^md_{\ell,j}u_j,
\end{gathered}\end{equation}
where $a_\ell,c_{\ell,i},d_{\ell,j}\in\mathbb C$, $L_\ell\neq0$,
$e_\ell\in\mathbb Z_{\geq1}$ and $1\leq\ell\leq h$.
For
\begin{equation}
 F=\frac{P}{\prod_{\ell=1}^hL_\ell^{e_\ell}},\qquad
 P=\sum_{j=0}^Np_j(\boldsymbol s,\boldsymbol u)X^j\in A[X],
\end{equation}
put
\begin{equation}\begin{gathered}
 I_0=\{\ell:a_\ell=0\},\quad I_1=\{\ell:a_\ell\neq0\},\quad
 Q_0=\prod_{\ell\in I_0}b_\ell^{e_\ell},\\
 E_1=\sum_{\ell\in I_1}e_\ell,\qquad
 \mathcal H_j=\{\boldsymbol v\in\mathbb Z_{\geq0}^{I_1}:
                      \sum_{\ell\in I_1}v_\ell=j-E_1\}.
\end{gathered}\end{equation}
Then
\begin{equation}\label{eq:ct-finite}
 \operatorname{CT}_{X=\infty}F
 =\frac1{Q_0}\sum_{j=0}^Np_j\sum_{\boldsymbol v\in\mathcal H_j}
 \prod_{\ell\in I_1}(-1)^{v_\ell}
 \binom{e_\ell+v_\ell-1}{v_\ell}
 a_\ell^{-e_\ell-v_\ell}b_\ell^{v_\ell}.
\end{equation}
Empty products equal $1$, and $\mathcal H_j=\varnothing$ if $j<E_1$.
For a reduced fraction $G=P_G/Q_G$ in $\operatorname{Frac}(A)$ define
\begin{equation}
 \operatorname{Den}(G)=\{[\ell]:\ell\text{ irreducible in }A,\ \ell\mid Q_G\},
 \quad \operatorname{Den}(0)=\varnothing .
\end{equation}
Here $[\ell]$ is an associate class; use the analogous definition in $A[X]$.
Then
\begin{equation}\label{eq:ct-denominators}
 \operatorname{Den}(\operatorname{CT}_{X=\infty}F)
 \subset\{[L]\in\operatorname{Den}(F):\partial_XL=0\}.
\end{equation}
For every nonconstant irreducible $\pi(\boldsymbol s)\in\mathbb C[\boldsymbol s]$,
\begin{equation}\label{eq:ct-regularity}
 F\in K(X)[\boldsymbol s]_{(\pi)}
 \Longrightarrow
 \operatorname{CT}_{X=\infty}F\in K[\boldsymbol s]_{(\pi)} .
\end{equation}
In particular, for $r=1$ and $\pi=s-s_0$,
$\operatorname{ord}_{s_0}F\geq0\Rightarrow
\operatorname{ord}_{s_0}\operatorname{CT}_{X=\infty}F\geq0$.
For $t\in\mathbb Z_{\geq1}$, let $X_1,\ldots,X_t$ be algebraically independent over $\mathbb C(\boldsymbol s,\boldsymbol u)$, let $a_{\ell j}\in\mathbb C$, and define
\begin{equation}\begin{gathered}
 L_\ell^{(0)}=b_\ell(\boldsymbol s,\boldsymbol u)+\sum_{j=1}^ta_{\ell j}X_j\neq0,\qquad
 P^{(0)}\in\mathbb C[\boldsymbol s,\boldsymbol u,X_1,\ldots,X_t],\\
 F_0=P^{(0)}\prod_{\ell=1}^h(L_\ell^{(0)})^{-e_\ell},\qquad
 F_i=\operatorname{CT}_{X_i=\infty}F_{i-1}\quad(1\leq i\leq t),\\
 K_i=\mathbb C(\boldsymbol u,X_{i+1},\ldots,X_t)\quad(0\leq i\leq t).
\end{gathered}\end{equation}
Then
\begin{equation}
 F_0\in K_0[\boldsymbol s]_{(\pi)}
 \Longrightarrow F_i\in K_i[\boldsymbol s]_{(\pi)}
 \quad(1\leq i\leq t).
\end{equation}
\end{lemma}
\begin{proof}
For $\ell\in I_1$ the binomial series gives
\begin{equation}\label{eq:ct-expansion}
 (a_\ell X+b_\ell)^{-e_\ell}
 =\sum_{v\geq0}(-1)^v\binom{e_\ell+v-1}{v}
       a_\ell^{-e_\ell-v}b_\ell^vX^{-e_\ell-v}.
\end{equation}
The exponent in $p_jX^j\prod_{\ell\in I_1}X^{-e_\ell-v_\ell}$ is zero exactly when
$j-\sum_\ell(e_\ell+v_\ell)=0$, equivalently $\boldsymbol v\in\mathcal H_j$.
Since $0\leq j\leq N$ and $0\leq v_\ell\leq N$, the contributing set is finite.
Every $a_\ell$ in \eqref{eq:ct-finite} is a nonzero complex number, so
$Q_0\operatorname{CT}_{X=\infty}F\in A$.
Apply this formula to a reduced fraction of $F$ to obtain \eqref{eq:ct-denominators}.
The prime $(\pi)$ stays prime under the purely transcendental coefficient extensions.
Write $F=P_{\rm red}/Q_{\rm red}\neq0$ in reduced form and choose
\begin{equation}
 \operatorname{CT}_{X=\infty}F=P_{\rm CT}/Q_{\rm CT},\quad
 \gcd(P_{\rm CT},Q_{\rm CT})=1,\quad
 Q_{\rm CT}=1\text{ if }P_{\rm CT}=0.
\end{equation}
Then
\begin{equation}
 F\in K(X)[\boldsymbol s]_{(\pi)}
 \Longleftrightarrow v_\pi(Q_{\rm red})=0,\qquad
 0\leq v_\pi(Q_{\rm CT})\leq v_\pi(Q_{\rm red})=0 .
\end{equation}
The second inequality follows from \eqref{eq:ct-denominators}.
It implies $v_\pi(\operatorname{CT}F)\geq0$; for a zero result set $v_\pi(0)=+\infty$.
For the ordered iteration,
\begin{equation}
 \operatorname{Den}(F_i)\subset
 \{[L_\ell^{(0)}]:a_{\ell1}=\cdots=a_{\ell i}=0\},\qquad K_{i-1}=K_i(X_i).
\end{equation}
Formula \eqref{eq:ct-finite} gives a polynomial numerator over the indicated affine denominators at each stage. Thus induction applies \eqref{eq:ct-regularity} as
\begin{equation}
 F_{i-1}\in K_i(X_i)[\boldsymbol s]_{(\pi)}
 \Longrightarrow F_i\in K_i[\boldsymbol s]_{(\pi)}.
\end{equation}
\end{proof}
\begin{theorem}[Pairing regularity criterion]\label{thm:criterion}
Fix $s_0\in\mathbb C$, $0\neq b\in\mathbb C[s]$ and a finite set $\Lambda$.
For each $\lambda\in\Lambda$, define
\begin{equation}\begin{gathered}
 \boldsymbol u_\lambda=(u_{\lambda,1},\ldots,u_{\lambda,m_\lambda}),\quad
 k_\lambda=\mathbb C(\boldsymbol u_\lambda),\quad
 R_\lambda=k_\lambda[s]_{(s-s_0)},\\
 F_\lambda=k_\lambda(s),\qquad
 B_\lambda=\langle[\omega_\lambda]_+,[\eta_\lambda]_-\rangle\in F_\lambda .
\end{gathered}\end{equation}
Assume that the pairing comes from $(Y_\lambda,D_\lambda,\alpha_\lambda)$ as in
\eqref{eq:lattice}, and that the following conditions hold.
\begin{enumerate}
\item There are $P_\lambda\in\mathbb C[s,\boldsymbol u_\lambda]$,
$e_{\lambda h}\geq1$ and constants $c_{\lambda h,*}\in\mathbb C$ such that
\begin{equation}
 B_\lambda=P_\lambda\prod_hL_{\lambda h}^{-e_{\lambda h}},
 \qquad L_{\lambda h}=c_{\lambda h,0}+c_{\lambda h,s}s+
                  \sum_ic_{\lambda h,i}u_{\lambda,i}\neq0.
\end{equation}
\item There are orders $a_{\lambda,\pm}$ with
$a_{\lambda,+,E}+a_{\lambda,-,E}\geq1$, and classes
\begin{equation}
 x_\lambda\in\mathbb H^{n_\lambda}(K_+(a_{\lambda,+}))_{R_\lambda},
 \qquad y_\lambda\in\mathbb H^{n_\lambda}(K_-(a_{\lambda,-}))_{R_\lambda}
\end{equation}
whose generic images satisfy
$(x_\lambda)_{F_\lambda}=b[\omega_\lambda]_+=[f_\lambda M_\lambda\omega_\lambda]_+$
and $(y_\lambda)_{F_\lambda}=[\eta_\lambda]_-$.
The first equality is obtained from Proposition \ref{prop:transpose} or an explicitly specified cohomology identity.
\item For ordered subtuples $\boldsymbol X_\lambda$ of $\boldsymbol u_\lambda$, put
$\mathcal P_\lambda=\operatorname{CT}^{\rm ord}_{\boldsymbol X_\lambda=\infty}$.
There are $0\neq a\in\mathbb C[s]$, $c_\lambda\in\mathbb C[s]$ and
$Z\in\mathbb C(s)$ with
\begin{equation}\label{eq:criterion-extraction}
 a(s)Z(s)=\sum_\lambda c_\lambda(s)\mathcal P_\lambda(B_\lambda).
\end{equation}
\end{enumerate}
Then
\begin{equation}\label{eq:criterion-conclusion}
 b(s)a(s)Z(s)\in\mathbb C[s]_{(s-s_0)},\qquad
 \operatorname{pord}_{s_0}Z\leq\operatorname{ord}_{s_0}(ba).
\end{equation}
\end{theorem}
\begin{proof}
Complementary lattices give
$bB_\lambda=\langle x_\lambda,y_\lambda\rangle_{R_\lambda}\in R_\lambda$.
Lemma \ref{lem:ct} gives
$\mathcal P_\lambda(bB_\lambda)=b\mathcal P_\lambda(B_\lambda)
\in k'_\lambda[s]_{(s-s_0)}$, where $k'_\lambda$ is the field of uneliminated parameters.
Embed all $k'_\lambda$ in one purely transcendental field $k'$.
Then
\begin{equation}
 baZ=\sum_\lambda c_\lambda\mathcal P_\lambda(bB_\lambda)
 \in k'[s]_{(s-s_0)}\cap\mathbb C(s)=\mathbb C[s]_{(s-s_0)}.
\end{equation}
Indeed for $H=(s-s_0)^vA/C$ with $A(s_0)C(s_0)\neq0$,
$\operatorname{ord}^{k'}_{s_0}H=v=\operatorname{ord}^{\mathbb C}_{s_0}H$.
Finally
$\operatorname{ord}_{s_0}(baZ)=\operatorname{ord}_{s_0}(ba)+\operatorname{ord}_{s_0}Z\geq0$.
\end{proof}

\section{First application: hyperplane arrangements}\label{sec:arr}
\subsection{Normal arrangements and the wonderful model}
Let $g=\prod_{i=1}^d\ell_i^{m_i}$ be central on $V=\mathbb C^r$. We assume it is essential, meaning that the $\ell_i$ span $V^*$. Its lattice of spans and the normal arrangement at a flat are
\begin{equation}\label{eq:arr-lattice}
 \mathcal L=\{\operatorname{span}(\ell_i:i\in I):I\subseteq[d]\},\quad
 r_B=\dim B,\quad N_B=\sum_{\ell_i\in B}m_i,\quad
 g_B=\prod_{\ell_i\in B}\ell_i^{m_i}\text{ on }V_B=V/B^\perp.
\end{equation}
Write $i\leq B$ for $\ell_i\in B$, $0$ for the bottom flat and $\widehat1=V^*$. A cover $A\lessdot B$ has $r_B=r_A+1$.
\begin{lemma}\label{lem:arr-reduction}
For an affine arrangement $f=\prod_iL_i^{m_i}$ and $p\in V(f)$ define
\begin{equation}\begin{gathered}
 I(p)=\{i:L_i(p)=0\},\quad W_p=\bigcap_{i\in I(p)}\ker(dL_i),\quad
 \mathbb C^n=V_p\oplus W_p,\\
 g_p(x)=\prod_{i\in I(p)}(dL_i|_{V_p}(x))^{m_i},\qquad
 v_p(x,y)=\prod_{i\notin I(p)}L_i(p+x+y)^{m_i}.
\end{gathered}\end{equation}
Then $g_p$ is essential central and
\begin{equation}
 f(p+x+y)=g_p(x)v_p(x,y),\quad v_p(0,0)\neq0,\quad
 b_{f,p}=b_{g_p,0},\quad Z^{\mathrm{top}}_{f,p}=Z^{\mathrm{top}}_{g_p,0}.
\end{equation}
For a central $g$ and $B\in\mathcal L\setminus\{0\}$,
\begin{equation}\label{eq:normal-divides}b_{g_B,0}\mid b_{g,0}.\end{equation}
\end{lemma}
\begin{proof}
For $i\in I(p)$, $L_i(p+x+y)=dL_i(x)$ and
$\bigcap_{i\in I(p)}\ker(dL_i|_{V_p})=\{0\}$. Also
$v_p(0,0)=\prod_{i\notin I(p)}L_i(p)^{m_i}\neq0$.
Lemma \ref{lem:units} gives $b_{f,p}=b_{g_pv_p,(0,0)}=b_{g_p,0}$.
For a resolution $\pi_p:Y_p\to V_p$, the product resolution, restricted to $\{v_p\neq0\}$, has
\begin{equation}\begin{gathered}
 \widetilde E_i=E_i\times W_p,\quad
 \operatorname{ord}_{\widetilde E_i}v_p=0,\quad
 N(\widetilde E_i)=N(E_i),\quad\nu(\widetilde E_i)=\nu(E_i),\\
 \widetilde E_J^\circ\cap(\pi_p\times1)^{-1}(0,0)
 =(E_J^\circ\cap\pi_p^{-1}(0))\times\{0\}.
\end{gathered}\end{equation}
Substitution in \eqref{eq:ztop-local} gives the zeta identity.

For an equation at $0$ choose its coefficient denominator $d$ with $d(0)\neq0$. The open set
\begin{equation}
 W_B=B^\perp\cap\{d\neq0\}\setminus\bigcup_{i\nleq B}\{\ell_i=0\}
\end{equation}
is nonempty because
\begin{equation}
 d|_{B^\perp}(0)\neq0,\quad i\nleq B\Rightarrow\ell_i|_{B^\perp}\neq0,\quad
 d|_{B^\perp}\prod_{i\nleq B}\ell_i|_{B^\perp}\neq0\text{ in }\mathbb C[B^\perp].
\end{equation}
For $p_B\in W_B$, $I(p_B)=\{i:i\leq B\}$ and $d(p_B)\neq0$, so
\begin{equation}
 (b_{g,0})\subseteq B_{g,p_B}=B_{g_B,0},
\end{equation}
which is \eqref{eq:normal-divides}. For $B=\widehat1$ take $p_B=0$.
\end{proof}
\begin{theorem}[Maximal wonderful model, \cite{DCP95}]\label{thm:wonderful}
Order the flats $B^{(1)},\ldots,B^{(h)}$ with $r_B\geq2$ by increasing
$\dim B^\perp$, and define
\begin{equation}
 Y_0=V,\quad Y_a=\operatorname{Bl}_{\widetilde{(B^{(a)})^\perp}}Y_{a-1},
 \qquad\pi:Y_h\to V .
\end{equation}
For $r_B=1$ put $E_B=\widetilde{\ker\ell_i}$ if $B=\mathbb C\ell_i$;
for $r_B\geq2$, let $E_B$ be the strict transform of the exceptional divisor created by
$\operatorname{Bl}_{\widetilde{B^\perp}}$.
Then $Y_h$ is smooth,
$(\pi^{-1}V(g))_{\rm red}=\bigcup_{B\neq0}E_B$ is simple normal crossing, and
\begin{equation}\label{eq:wonderful-data}\begin{gathered}
 N(E_B)=N_B,\quad\nu(E_B)=r_B,\quad\pi^{-1}(0)=E_{\widehat1},\\
 \bigcap_{B\in\mathcal C}E_B\neq\varnothing
 \Longleftrightarrow\mathcal C\text{ is a chain in }\mathcal L\setminus\{0\}.
\end{gathered}\end{equation}
\end{theorem}
\begin{lemma}\label{lem:arr-strata}
For $A<B$ define
\begin{equation}
 X_{AB}=\mathbb P((B/A)^*)\setminus\bigcup_{i\leq B,\ i\nleq A}
 \{[v]:v(\ell_i\bmod A)=0\}.
\end{equation}
For $\mathcal C\subset\mathcal L\setminus\{0\}$ set
$E_{\mathcal C}^\circ=(\bigcap_{B\in\mathcal C}E_B)\setminus\bigcup_{H\notin\mathcal C}E_H$.
The open stratum for $0=B_0<B_1<\cdots<B_k=\widehat1$ is
\begin{equation}\label{eq:arr-strata}
 E_{\mathcal C}^\circ\cap\pi^{-1}(0)\simeq\prod_{j=1}^kX_{B_{j-1}B_j}.
\end{equation}
If $r_{B_j}=j$, then
$X_{B_{j-1}B_j}=\mathbb P^0$ and
$E_{\mathcal C}^\circ\cap\pi^{-1}(0)=\operatorname{Spec}\mathbb C$.
\end{lemma}
\begin{proof}
Choose $B_j=B_{j-1}\oplus C_j$. With normalized $v_j\in C_j^*$, the successive blowup coordinates are
\begin{equation}
 x|_{C_j}=t_j\cdots t_kv_j.
\end{equation}
For $\ell_i\in B_j\setminus B_{j-1}$, decompose $\ell_i=\sum_{a\leq j}\ell_{i,a}$, $\ell_{i,a}\in C_a$. Then
\begin{equation}\label{eq:arr-chart}
 \ell_i(x)=t_j\cdots t_k\left(v_j(\ell_{i,j})+
 \sum_{a<j}t_a\cdots t_{j-1}v_a(\ell_{i,a})\right).
\end{equation}
\begin{equation}
 (t=0,[v_1],\ldots,[v_k])\in E_{\mathcal C}^\circ
 \Longleftrightarrow
 v_j(\ell_i\bmod B_{j-1})\neq0
 \quad(\forall j,\ i\leq B_j,\ i\nleq B_{j-1}).
\end{equation}
For $H\neq0$, put $j(H)=\min\{j:H\subseteq B_j\}$. The leading restriction is
\begin{equation}
 H\longrightarrow C_{j(H)}\xrightarrow{v_{j(H)}}\mathbb C.
\end{equation}
There exists $i\leq H$ with $i\nleq B_{j(H)-1}$, and hence
$v_{j(H)}(\ell_i\bmod B_{j(H)-1})\neq0$. Define
\begin{equation}
 \Phi:([v_j])_j\longmapsto
 ([v_{j(H)}\circ\operatorname{pr}_{C_{j(H)}}|_H])_{H\neq0},\quad
 \Psi:(t=0,[v_j])\longmapsto([v_j])_j .
\end{equation}
In these charts $\Psi\Phi=1$ and $\Phi\Psi=1$.
On overlaps $v_j\mapsto c_jv_j$ with $c_j\neq0$, so both maps descend to projective factors.
For a saturated flag, $\dim C_j=r_{B_j}-r_{B_{j-1}}=1$, giving the last assertion.
\end{proof}

\subsection{An incidence-algebra identity}
Put $S_B=sN_B$ and $A_B=r_B+S_B$. Define
\begin{equation}\label{eq:arr-K}
 K_0=1,\qquad K_B=\sum_{0=B_0\lessdot\cdots\lessdot B_{r_B}=B}
 \prod_{j=1}^{r_B}\frac{S_{B_j}-S_{B_{j-1}}}{A_{B_j}}.
\end{equation}
\begin{proposition}\label{prop:arr-incidence}
For every essential central arrangement,
\begin{equation}\label{eq:arr-incidence}
 Z^{\mathrm{top}}_{g,0}(s)=\sum_{B\in\mathcal L}(-1)^{r_B}K_B(s).
\end{equation}
\end{proposition}
\begin{proof}
Let $\zeta_{AB}=1_{A\leq B}$ and $\mu=\zeta^{-1}$.
Explicitly,
\begin{equation}
 \mu(A,A)=1,\quad
 \mu(A,B)=-\sum_{A\leq H<B}\mu(A,H)\ (A<B),\quad
 \mu(A,B)=0\ (A\nleq B).
\end{equation} M\"obius inversion on the projective intersection lattice gives
\begin{equation}
 e_{AB}=\chi_c(X_{AB})=\sum_{A\leq H\leq B}\mu(A,H)(r_B-r_H),\quad e_{AA}=0.
\end{equation}
With $D_r=\operatorname{diag}(r_B)$, this says $E=(e_{AB})=D_r-\mu D_r\zeta$, since $\sum_H\mu(A,H)=0$ for $A<B$.
Set
\begin{equation}
 D_S=\operatorname{diag}(S_B),\quad D_\varepsilon=D_r+D_S+\varepsilon I,
 \quad U=\zeta D_S\mu-D_S.
\end{equation}
For $A<B$,
\begin{align}
 U_{AB}&=\sum_{A\leq H\leq B}S_H\mu(H,B)
 =\sum_{i\leq B}sm_i\sum_{A\vee i\leq H\leq B}\mu(H,B)\notag\\
 &=\sum_{i\leq B,\ A\vee i=B}sm_i
 =\begin{cases}S_B-S_A,&A\lessdot B,\\0,&\text{otherwise}.
 \end{cases}\label{eq:arr-U}
\end{align}
The last equality uses $r_{A\vee i}\leq r_A+1$. Matrix multiplication gives
\begin{align}
 \zeta(D_\varepsilon-E)\mu&=D_\varepsilon+U,\notag\\
 (I-ED_\varepsilon^{-1})^{-1}
 &=\sum_{j\geq0}(ED_\varepsilon^{-1})^j
 =D_\varepsilon\mu(D_\varepsilon+U)^{-1}\zeta.\label{eq:arr-conjugation}
\end{align}
For $h=\#\mathcal L$, $(ED_\varepsilon^{-1})^h=0$.
Lemma \ref{lem:arr-strata} gives
\begin{equation}
 \left.((I-ED_\varepsilon^{-1})^{-1})_{0\widehat1}\right|_{\varepsilon=0}
 =\sum_{0=B_0<\cdots<B_k=\widehat1}
   \frac{\prod_je_{B_{j-1}B_j}}{\prod_jA_{B_j}}=Z^{\rm top}_{g,0}.
\end{equation}
Also
$(D_\varepsilon\mu)_{0H}=\varepsilon\mu(0,H)$ and, for $H\neq0$,
$((D_\varepsilon+U)^{-1})_{HB}\in\mathbb C(s)[\varepsilon]_{(\varepsilon)}$.
Thus
$\lim_{\varepsilon\to0}\varepsilon((D_\varepsilon+U)^{-1})_{HB}=0$.
For $H=0$, the finite triangular inverse expansion gives
\begin{equation}
 \lim_{\varepsilon\to0}\varepsilon((D_\varepsilon+U)^{-1})_{0B}
 =\sum_{0=B_0<\cdots<B_j=B}(-1)^j\prod_{a=1}^j\frac{U_{B_{a-1}B_a}}{A_{B_a}}
 =(-1)^{r_B}K_B.
\end{equation}
Multiplication by $\zeta_{B\widehat1}=1$ proves \eqref{eq:arr-incidence}.
\end{proof}

\subsection{Basis pairings and auxiliary divisors}
For an ordered basis $L=(i_1,\ldots,i_r)$ of arrangement forms put
\begin{equation}\label{eq:arr-u}
 \eta_L=\bigwedge_{a=1}^rd\log\ell_{i_a}=u_L\omega_0,\qquad
 u_L=\frac{\det(\partial\ell_{i_a}/\partial x_b)}{\prod_a\ell_{i_a}},\quad
 \omega_0=dx_1\wedge\cdots\wedge dx_r.
\end{equation}
For a saturated flag $\mathcal F$ define
\begin{equation}
 \epsilon_{L,\mathcal F}=\det(1_{i_a\leq B_j})_{a,j}\in\{0,1,-1\},\qquad
 Q_{LM}=\sum_{\mathcal F}\frac{\epsilon_{L,\mathcal F}\epsilon_{M,\mathcal F}}{A_{B_1}\cdots A_{B_r}}.
\end{equation}
\begin{lemma}\label{lem:arr-aux}
Let $d\in\mathbb C[x]$, $d(0)\neq0$, and put
$h_0=d$, $h_i=1+x_i^2$ $(1\leq i\leq r)$,
$V^\circ=V\setminus V(\prod_{i=0}^rh_i)$ and $U=V^\circ\setminus V(g)$.
There exist a smooth projective $Y\supset U$, an SNC divisor
$D=Y\setminus U=\bigcup_{E\in\mathcal E}E$, and a morphism
$\overline\pi:Y\to(\mathbb P^1)^r$ extending $x$, with
$Y|_{V^\circ}\simeq Y_h|_{V^\circ}$ for the wonderful model.
Put
\begin{equation}\begin{gathered}
 \mathcal E_{\rm arr}=\{E_B:B\neq0\},\quad
 v_E=(\operatorname{ord}_Eh_0,\ldots,\operatorname{ord}_Eh_r),\\
 \lambda\in\mathbb C^{r+1}\setminus
       \bigcup_{E\notin\mathcal E_{\rm arr}}v_E^\perp,\quad
 \psi=\sum_{i=0}^r\lambda_i\,d\log h_i,\quad
 \gamma_E=\operatorname{Res}_E\psi=\lambda\cdot v_E .
\end{gathered}\end{equation}
Such a $\lambda$ exists, and
$d\psi=0$, $\gamma_E=0$ for $E\in\mathcal E_{\rm arr}$,
$\gamma_E\neq0$ for $E\notin\mathcal E_{\rm arr}$.
\end{lemma}
\begin{proof}
Compactify, resolve the coordinate map to $(\mathbb P^1)^r$, and resolve the boundary preserving the open normal crossing locus \cite{Hir64,BDMV14}. For an original divisor,
\begin{equation}
 h_i|_{B^\perp}(0)=h_i(0)\neq0
 \Rightarrow h_i|_{B^\perp}\neq0
 \Rightarrow\operatorname{ord}_{E_B}h_i=0
 \Rightarrow v_{E_B}=0 .
\end{equation}
For a new divisor over $V(\prod_i h_i)$,
$\sum_i\operatorname{ord}_Eh_i>0$.
At infinity, $\operatorname{ord}_Ex_i<0$ for some $i$, and
\begin{equation}
 \operatorname{ord}_E(1+x_i^2)=2\operatorname{ord}_Ex_i<0.
\end{equation}
Hence the finite list of vectors
$v_E=(\operatorname{ord}_Ed,\operatorname{ord}_E(1+x_1^2),\ldots)$ is nonzero for new components. Choose
\begin{equation}
 \lambda\notin\bigcup_{v_E\neq0}\{\lambda:\lambda\cdot v_E=0\}.
\end{equation}
This gives the claimed residues.
\end{proof}
\begin{proposition}\label{prop:arr-projection}
Let $Y,D,\psi$ be as in Lemma \ref{lem:arr-aux}; let $s,t$ be independent parameters; let $L,M$ be ordered bases and $\omega_0,u_L,u_M$ be \eqref{eq:arr-u}.
With $\alpha=s\,d\log g+t\psi$, define
\begin{equation}
 \mathscr B_{LM}(s,t)=\langle[\omega_0]_+,[u_Lu_M\omega_0]_-\rangle.
\end{equation}
Then
\begin{equation}\label{eq:arr-projection}
 \operatorname{CT}_{t=\infty}\mathscr B_{LM}=Q_{LM},\qquad
 K_{\widehat1}=\sum_{L\text{ unordered basis}}\left(\prod_{i\in L}sm_i\right)Q_{LL}.
\end{equation}
\end{proposition}
\begin{proof}
For $\alpha'=\alpha-d\log u_L$,
\begin{equation}
 (d+\alpha')u_L=u_L(d+\alpha),\quad
 (d-\alpha')u_L^{-1}=u_L^{-1}(d-\alpha),\quad
 u_L\omega_0=\eta_L,\quad u_L^{-1}(u_Lu_M\omega_0)=\eta_M .
\end{equation}
The residue formula gives
\begin{equation}
 \mathscr B_{LM}=\sum_{p\in D^{(r)}}
 \frac{\operatorname{Res}_p\eta_L\operatorname{Res}_p\eta_M}
 {\prod_{E\ni p}(sN_E+t\gamma_E-\operatorname{ord}_Eu_L)}.
\end{equation}
For a corner $p$ set $h_p=\#\{E\ni p:\gamma_E\neq0\}$.
Its summand lies in $t^{-h_p}\mathbb C(s)[[t^{-1}]]$; if $h_p>0$, its constant term is zero.
If $h_p=0$, the corner has labels
$0\lessdot B_1\lessdot\cdots\lessdot B_r=\widehat1$. Formula \eqref{eq:arr-chart} gives
\begin{equation}
 \operatorname{ord}_{E_{B_j}}\ell_i=1_{i\leq B_j},\quad
 \operatorname{Res}_{\mathcal F}\eta_L=\epsilon_{L,\mathcal F},\quad
 \epsilon_{L,\mathcal F}\neq0\Longrightarrow-\operatorname{ord}_{E_{B_j}}u_L=r_{B_j}.
\end{equation}
This proves the first equality. For a fixed flag,
\begin{equation}
 \sum_{L\text{ compatible}}\prod_{i\in L}sm_i
 =\prod_{j=1}^r\sum_{i\leq B_j,\ i\nleq B_{j-1}}sm_i
 =\prod_{j=1}^r(S_{B_j}-S_{B_{j-1}}).
\end{equation}
Summing over flags proves the second equality.
\end{proof}
\begin{proposition}\label{prop:arr-regularity}
For every $b\in B_{g,0}$ and every pair $L,M$,
\begin{equation}\label{eq:arr-bQ}
 bQ_{LM}\in\mathbb C[s],\qquad bK_{\widehat1}\in\mathbb C[s].
\end{equation}
\end{proposition}
\begin{proof}
Fix $s_0$ and work over $R=\mathbb C(t)[s]_{(s-s_0)}$. At an auxiliary component,
\begin{equation}
 j\pm(sN_E+t\gamma_E)\in R^*\quad(j\in\mathbb Z),
\end{equation}
since its value at $s_0$ is a nonzero rational function of $t$. Apply Proposition \ref{prop:transpose}. Its $M$ has only auxiliary denominators. At an original arrangement divisor put $k_{L,E}=-\operatorname{ord}_Eu_L$. Then
\begin{align}
 \operatorname{ord}^{\log}_E\omega_0&=\nu_E,\qquad
 \nu_E-k_{L,E}\geq0,\quad\nu_E-k_{M,E}\geq0,\notag\\
 \operatorname{ord}^{\log}_E(gM\omega_0)&\geq N_E+\nu_E,\qquad
 \operatorname{ord}^{\log}_E(u_Lu_M\omega_0)=\nu_E-k_{L,E}-k_{M,E}.\label{eq:arr-order-bounds}
\end{align}
The sum is $N_E+(\nu_E-k_{L,E})+(\nu_E-k_{M,E})\geq1$. Choose
\begin{equation}
 a_{+,E}=N_E+\nu_E,\qquad a_{-,E}=1-N_E-\nu_E.
\end{equation}
The actual order differences satisfy
\begin{equation}
 \operatorname{ord}^{\log}_E(gM\omega_0)-a_{+,E}\geq0,\quad
 \operatorname{ord}^{\log}_E(u_Lu_M\omega_0)-a_{-,E}
 =N_E+2\nu_E-k_{L,E}-k_{M,E}-1\geq0.
\end{equation}
For each auxiliary $E$, choose
$a_{+,E}\leq\operatorname{ord}^{\log}_E(gM\omega_0)$ and set
$a_{-,E}=1-a_{+,E}$.
Every intervening quotient has residue
$j-(sN_E+t\gamma_E)\in R^\times$. Theorem \ref{thm:criterion} and \eqref{eq:arr-projection} give
\begin{equation}
 bQ_{LM}\in\mathbb C[s]_{(s-s_0)}.
\end{equation}
\begin{equation}
 bQ_{LM}\in\bigcap_{s_0\in\mathbb C}\mathbb C[s]_{(s-s_0)}=\mathbb C[s],\quad
 bK_{\widehat1}=\sum_L(\prod_{i\in L}sm_i)bQ_{LL}\in\mathbb C[s].
\end{equation}
\end{proof}
\begin{proof}[Proof of Theorem \ref{thm:arr-main}]
\begin{equation}\begin{gathered}
 b_{g_B,0}\mid b_{g,0}\Rightarrow b_{g,0}\in B_{g_B,0}
 \Rightarrow b_{g,0}K_B\in\mathbb C[s],\quad b_{g,0}K_0=b_{g,0},\\
 b_{g,0}Z^{\rm top}_{g,0}=\sum_B(-1)^{r_B}b_{g,0}K_B\in\mathbb C[s],\quad
 b_{f,p}Z^{\rm top}_{f,p}=b_{g_p,0}Z^{\rm top}_{g_p,0}\in\mathbb C[s].
\end{gathered}\end{equation}

Put
$S_I=(\bigcap_{i\in I}V(L_i))\setminus\bigcup_{i\notin I}V(L_i)$ and choose
$p_I\in S_I$ for each nonempty stratum.
For $p\in S_I$, $I(p)=I$ implies
$Z^{\rm top}_{f,p}=Z^{\rm top}_{f,p_I}$. Euler integration of the proper resolution yields
\begin{align}
 \chi_c(E_J^\circ)&=\int_X\chi_c(E_J^\circ\cap\pi^{-1}(p))\,d\chi_c(p),\notag\\
 Z_f^{\mathrm{top}}&=\sum_I\chi_c(S_I)Z_{f,p_I}^{\mathrm{top}}.\label{eq:arr-global-euler}
\end{align}
\begin{equation}
 B_f\subset B_{f,p_I}\Rightarrow b_{f,p_I}\mid b_f,\qquad
 b_fZ_f^{\rm top}=
 \sum_I\chi_c(S_I)\frac{b_f}{b_{f,p_I}}
       (b_{f,p_I}Z_{f,p_I}^{\rm top})\in\mathbb C[s].
\end{equation}
For $I=\varnothing$, $b_{f,p_I}=Z_{f,p_I}^{\rm top}=1$.
Equation \eqref{eq:pole-order} gives the stated local and global pole-order inequalities.
\end{proof}

\section{Newton data and coefficient differentiation}\label{sec:newton-geometry}
Throughout Sections \ref{sec:newton-geometry}--\ref{sec:newton-integrality}, $f$ satisfies \eqref{eq:support} and \eqref{eq:ND}.
\subsection{Cone functions and the toric fibre}
For $T_x=(\mathbb C^*)^n$, let
$M=\operatorname{Hom}(T_x,\mathbb C^*)\simeq\mathbb Z^n$ and
$N=\operatorname{Hom}(M,\mathbb Z)$, with pairing
$\langle\ ,\ \rangle:N\times M\to\mathbb Z$. Put
\begin{equation}
 N_f(u)=\min_{a\in A}\langle u,a\rangle,\quad
 \eta_u(s,z)=\langle u,z\rangle+sN_f(u),\quad
 \sigma_G=\{u\in\mathbb R_{\geq0}^n:G\subseteq G(u)\},
\end{equation}
where
$G(u)=\{a\in\Gamma:\langle u,a\rangle=N_f(u)\}$. For a compact $k$-face define
\begin{equation}
 M_G=M\cap\operatorname{span}_{\mathbb R}(G-G),\qquad
 \operatorname{Vol}_{\mathbb Z}(G)=k!\operatorname{vol}_{M_G}(G),\quad
 \operatorname{Vol}_{\mathbb Z}(\{a\})=1.
\end{equation}
\begin{lemma}\label{lem:cone-functions}
Let $G\subset\Gamma$ be a compact face,
$k=\dim G$, $M_G=M\cap\operatorname{span}_{\mathbb R}(G-G)$, and
$\sigma_G=\{u\geq0:\langle u,a\rangle=N_f(u)\ (\forall a\in G)\}$.
Then
\begin{equation}
 \dim\sigma_G=n-k,\quad\operatorname{span}\sigma_G=(M_G\otimes\mathbb R)^\perp,
 \quad\operatorname{relint}\sigma_G=\{u:G(u)=G\}\subset\mathbb R_{>0}^n.
\end{equation}
For
$\sigma=\sum_{i=1}^r\mathbb R_{\geq0}u_i$ with independent primitive $u_i\in N$,
let $\mu$ be Lebesgue measure on its span with
$\operatorname{covol}(N\cap\operatorname{span}_{\mathbb R}\sigma)=1$.
Then
\begin{equation}\label{eq:cone-integral}
 \int_\sigma e^{-\langle u,z\rangle-sN_f(u)}d\mu(u)
 =\operatorname{mult}(\sigma)\prod_{i=1}^r\eta_{u_i}(s,z)^{-1},\quad
 \operatorname{mult}(\sigma)=[N\cap\operatorname{span}\sigma:\sum_i\mathbb Zu_i],
\end{equation}
whenever $N_f$ is linear on $\sigma$ and the integral converges. The rational continuation defines an additive cone function. In particular
\begin{equation}\label{eq:JG}
 J_G(s,z)=\sum_{\substack{\sigma\text{ in a simplicial subdivision of }\sigma_G\\\dim\sigma=\dim\sigma_G}}
 \operatorname{mult}(\sigma)\prod_{u\in\sigma(1)}\eta_u(s,z)^{-1}
\end{equation}
is independent of the subdivision.
\end{lemma}
\begin{proof}
For $a_0\in G$,
\begin{equation}
 \sigma_G=\{u\geq0:\langle u,a-a_0\rangle=0\ (a\in G),\
                    \langle u,b-a_0\rangle\geq0\ (b\in A)\}.
\end{equation}
Choose an exposing vector $u_0$ with $G(u_0)=G$. If $(u_0)_j=0$, then
$a\in G\Rightarrow a+te_j\in G(u_0)$ for every $t\geq0$, contrary to compactness. Hence
\begin{equation}
 (u_0)_j>0\ (\forall j),\qquad
 \langle u_0,b-a_0\rangle>0\quad(b\in A\setminus G).
\end{equation}
Let $W=\operatorname{span}(G-G)^\perp$. The finite strict inequalities persist on a relative open ball in $W$ about $u_0$. Thus
\begin{equation}\begin{gathered}
 \operatorname{span}\sigma_G=W,\qquad\dim\sigma_G=n-k,\\
 \operatorname{relint}\sigma_G=
 \{u\in W:u_j>0\ (\forall j),\ \langle u,b-a_0\rangle>0\ (b\in A\setminus G)\}
 =\{u:G(u)=G\}.
\end{gathered}\end{equation}
Under the map $(t_i)\mapsto\sum_it_iu_i$,
\begin{equation}
 d\mu=\operatorname{mult}(\sigma)dt_1\cdots dt_r,\qquad
 \int_0^\infty e^{-t_i\eta_{u_i}}dt_i=\eta_{u_i}^{-1}.
\end{equation}
For the top-dimensional cones $\sigma$ of a subdivision $\mathscr S_G$,
\begin{equation}
 \mu(\sigma\cap\sigma')=0\ (\sigma\neq\sigma'),\qquad
 \int_{\sigma_G}e^{-\eta_u}\,d\mu
 =\sum_{\sigma\in\mathscr S_G,\ \dim\sigma=n-k}
       \int_\sigma e^{-\eta_u}\,d\mu=J_G(s,z).
\end{equation}
The expressions agree on the nonempty convergence domain
$\operatorname{Re}\eta_u>0$ for the finitely many generators; therefore their rational continuations coincide.
\end{proof}
Choose a regular projective complete fan $\Sigma$ refining the normal fan of $\operatorname{conv}(A)$ and the coordinate-orthant fan. It can be obtained by a projective toric resolution of the normal fan of $\operatorname{conv}(A)+[-1,1]^n$ \cite[Chapter 11]{CLS11}. Write
\begin{equation}
 Y_\Sigma=X_\Sigma,\quad\pi_\Sigma:Y_\Sigma\to(\mathbb P^1)^n,\quad
 K=\pi_\Sigma^{-1}(0),\quad B_\Sigma=\sum_{\rho\in\Sigma(1)}E_\rho.
\end{equation}
\begin{lemma}\label{lem:toric-chart}
Let $\sigma=\sum_{i=1}^r\mathbb R_{\geq0}u_i\in\Sigma$ be regular,
let $(u_1,\ldots,u_n)$ be a basis of $N$, and let
$(b_1,\ldots,b_r,m_1,\ldots,m_{n-r})$ be its dual basis.
Set $y_i=x^{b_i}$, $t_j=x^{m_j}$,
$O(\sigma)=V(y_1,\ldots,y_r)\subset U_\sigma$, and
$V(\sigma)=\overline{O(\sigma)}$. Then
\begin{equation}\label{eq:toric-chart}
 U_\sigma=\operatorname{Spec}\mathbb C[y_1,\ldots,y_r,t_1^{\pm1},\ldots,t_{n-r}^{\pm1}],\quad
 x^a=\prod_i y_i^{\langle u_i,a\rangle}\prod_jt_j^{\langle u_{r+j},a\rangle},
 \quad\operatorname{ord}_{E_u}f=N_f(u).
\end{equation}
Moreover,
\begin{equation}\label{eq:central-cone}
 V(\sigma)\subset K\quad\Longleftrightarrow\quad
 \sigma\subset\mathbb R_{\geq0}^n\text{ and }(\forall j)(\exists i)(u_i)_j>0
 \quad\Longleftrightarrow\quad\operatorname{relint}\sigma\subset\mathbb R_{>0}^n.
\end{equation}
\end{lemma}
\begin{proof}
The identities
\begin{equation}
 \sigma^\vee\cap M=\bigoplus_{i\leq r}\mathbb Z_{\geq0}b_i\oplus\bigoplus_j\mathbb Zm_j,
 \quad a=\sum_{i\leq r}\langle u_i,a\rangle b_i+
             \sum_j\langle u_{r+j},a\rangle m_j
\end{equation}
give the chart and character formula. The leading coefficient at a ray is
\begin{equation}
 [y_i^{N_f(u_i)}]f=
 \sum_{\langle u_i,a\rangle=N_f(u_i)}
 c_a\prod_{h\neq i}y_h^{\langle u_h,a\rangle}
      \prod_jt_j^{\langle u_{r+j},a\rangle}\neq0.
\end{equation}
Indeed, equality of two monomials implies
$\langle u_h,a-a'\rangle=0$ for every basis vector, hence $a=a'$.
Thus $\operatorname{ord}_{E_{u_i}}f=N_f(u_i)$.
For nonnegative $\sigma$,
\begin{equation}
 x_j|_{O(\sigma)}=0\ \Longleftrightarrow\ (\exists i)(u_i)_j>0.
\end{equation}
If $(u_i)_j<0$, orthant refinement implies $(u_h)_j\leq0$ for all $h$.
Thus $x_j^{-1}|_{O(\sigma)}=0$ and
$\pi_\Sigma(O(\sigma))\subset\{x_j=\infty\}$.
For $u=\sum_it_iu_i$ with $t_i>0$ and $u_i\geq0$,
$u_j>0\Longleftrightarrow\exists i:(u_i)_j>0$, proving \eqref{eq:central-cone}.
\end{proof}
\begin{theorem}[Denef--Loeser Newton formula]\label{thm:DL-newton}
Let $f=\sum_{a\in A}c_ax^a$, $f(0)=0$, and assume
$\{x\in T_x:f_G(x)=D_1f_G(x)=\cdots=D_nf_G(x)=0\}=\varnothing$
for every compact $G\preceq\Gamma$, where
$f_G=\sum_{a\in A\cap G}c_ax^a$ and $D_i=x_i\partial_{x_i}$.
For the cone functions \eqref{eq:JG},
\begin{equation}\label{eq:DL-newton}
 (1+s)Z^{\mathrm{top}}_{f,0}(s)=\sum_{v\text{ compact vertex}}J_v(s,\boldsymbol1)
 +s\sum_{G\text{ compact}}(-1)^{\dim G}\operatorname{Vol}_{\mathbb Z}(G)J_G(s,\boldsymbol1).
\end{equation}
The second sum includes vertices.
\end{theorem}
\begin{proof}
The external formula is \cite[Theorem 5.3(ii)]{DL92}:
\begin{equation}
 Z^{\mathrm{top}}_{f,0}=\sum_vJ_v+\frac{s}{1+s}\sum_{\substack{G\text{ compact}\\\dim G>0}}
 (-1)^{\dim G}(\dim G)!\operatorname{vol}_{M_G}(G)J_G.
\end{equation}
Its derivative nondegeneracy agrees with \eqref{eq:ND}, because for $u\in\operatorname{relint}\sigma_G$,
\begin{equation}
 N_f(u)>0,\qquad \sum_i u_iD_if_G=N_f(u)f_G.
\end{equation}
Consequently
$\{D_if_G=0\ (\forall i)\}=\{f_G=D_if_G=0\ (\forall i)\}=\varnothing$.
The cone functions are \eqref{eq:JG}, and
\begin{equation}
 (1+s)\sum_vJ_v+s\sum_{\dim G>0}(-1)^{\dim G}\operatorname{Vol}_{\mathbb Z}(G)J_G
 =\sum_vJ_v+s\sum_G(-1)^{\dim G}\operatorname{Vol}_{\mathbb Z}(G)J_G.
\end{equation}
\end{proof}

\subsection{The opposite form and its coordinate jets}
Define
$\mathcal I(A)=\{\varnothing\}\cup
\{I\subset A:I\neq\varnothing,\ \dim\operatorname{span}(I-I)=|I|-1\}$. Put
\begin{equation}
 v_I=\operatorname{Vol}_{\mathbb Z}(\operatorname{conv}I),\quad v_\varnothing=1,
 \quad q=-s,\quad(q)_d=\prod_{j=0}^{d-1}(q-j),
\end{equation}
and define
\begin{equation}\label{eq:coefficient-operator}
 \mathcal A=\sum_{I\in\mathcal I(A)}(-1)^{|I|}v_I^2\prod_{a\in I}c_a\partial_{c_a},\qquad
 R=f^{-q}\mathcal A(f^q),\qquad
 M_I=f^{-|I|}\prod_{a\in I}c_ax^a.
\end{equation}
Coefficient differentiation treats the $c_a$ as independent and is followed by evaluation at the prescribed coefficients. Auxiliary polynomials below are not differentiated.
\begin{proposition}\label{prop:coefficient-jets}
Let $q=-s$, $\mathcal A$ and $M_I$ be \eqref{eq:coefficient-operator},
and $R=f^{-q}\mathcal A(f^q)$. For $I\in\mathcal I(A)$ and a primitive toric valuation $u\in N$,
\begin{equation}\label{eq:R-expansion}
 R=\sum_I(-1)^{|I|}v_I^2(q)_{|I|}M_I,\qquad
 \operatorname{ord}_{E_u}M_I=\sum_{a\in I}(\langle u,a\rangle-N_f(u))\geq0.
\end{equation}
If $f_0=f|_{x_j=0}\neq0$, put
$K_j=\mathbb C(c_a:a\in A)(x_i:i\neq j)$ and write
\begin{equation}
 f=f_0(1+v),\quad v\in x_jK_j[[x_j]],\quad
 f^q=f_0^q\sum_{h\geq0}\binom qh v^h .
\end{equation}
Then $[x_j]\mathcal A(f^q)=0$, where $[x_j]$ extracts the coefficient of $x_j^1$.
\end{proposition}
\begin{proof}
For distinct exponents,
\begin{equation}
 \partial_{c_{a_d}}\cdots\partial_{c_{a_1}}f^q=(q)_df^{q-d}x^{a_1+\cdots+a_d}.
\end{equation}
The induction step and valuation calculation are
\begin{equation}\begin{gathered}
 \partial_{c_{a_{d+1}}}((q)_df^{q-d}x^{a_1+\cdots+a_d})
 =(q)_{d+1}f^{q-d-1}x^{a_1+\cdots+a_{d+1}},\\
 \operatorname{ord}_{E_u}M_I=\sum_{a\in I}\langle u,a\rangle-|I|N_f(u)\geq0 .
\end{gathered}\end{equation}

Set $A_h=\{a:a_j=h\}$ and $f=f_0+x_jf_1+O(x_j^2)$. Then
\begin{equation}
 [x_j]f^q=\sum_{a\in A_1}L_a,\qquad L_a=qf_0^{q-1}c_ax^{a-e_j},\qquad
 (c_b\partial_{c_b})L_a=\begin{cases}L_a,&b=a,\\0,&b\notin A_0\cup\{a\}.
 \end{cases}
\end{equation}
For nonempty independent $I_0\subset A_0$ choose $a_0\in I_0$ and put
$\Lambda_0=\sum_{b\in I_0}\mathbb Z(b-a_0)$, $d=a-a_0$. Since $d_j=1$,
\begin{equation}
 \Lambda_{I_0\cup\{a\}}=\Lambda_0\oplus\mathbb Zd,\qquad
 \Lambda_{I_0\cup\{a\}}^{\mathrm{sat}}=\Lambda_0^{\mathrm{sat}}\oplus\mathbb Zd.
\end{equation}
For integral $v$ in the larger real span, $v_j\in\mathbb Z$ and
$v-v_jd\in\Lambda_0^{\rm sat}$. Hence
\begin{equation}
 v_{I_0\cup\{a\}}
 =[\Lambda_0^{\rm sat}\oplus\mathbb Zd:\Lambda_0\oplus\mathbb Zd]
 =[\Lambda_0^{\rm sat}:\Lambda_0]=v_{I_0}.
\end{equation}
For $I_0=\varnothing$, this is $v_{\{a\}}=v_\varnothing=1$.
The paired operator summands give
\begin{equation}
 (-1)^{|I_0|}v_{I_0}^2\left(\prod_{b\in I_0}c_b\partial_{c_b}\right)(1-c_a\partial_{c_a})L_a=0.
\end{equation}
A nonzero summand has $I\subset A_0\cup\{a\}$.
The fixed-point-free involution $I\mapsto I\triangle\{a\}$ pairs all such summands, so
\begin{equation}
 \mathcal A(L_a)=0,\qquad
 [x_j]\mathcal A(f^q)=\mathcal A([x_j]f^q)=\sum_{a\in A_1}\mathcal A(L_a)=0 .\qedhere
\end{equation}
\end{proof}

\subsection{A compactification preserving the local fibre}
\begin{proposition}\label{prop:newton-compact}
Let $\pi_\Sigma:Y_\Sigma\to(\mathbb P^1)^n$ and
$K=\pi_\Sigma^{-1}(0)$ be the toric model and its fibre.
There are polynomials $g,h_1,\ldots,h_n$, an integer $L\geq2$, and a projective modification $\mu:Y\to Y_\Sigma$ with $Y$ smooth, such that
\begin{equation}
 g(0)=1,\quad g\text{ is even in every }x_i,\quad h_i=1+\gamma_i x_i^L\ (\gamma_i\neq0).
\end{equation}
There is an open $V_K\supset K$ with
$\mu^{-1}(V_K)\xrightarrow{\sim}V_K$; identify $\mu^{-1}(K)$ with $K$. For $U=T_x\setminus V(fg\prod_i h_i)$ the boundary is an SNC divisor $D=B+S+C$, where $B$ consists of original toric transforms, $S=\coprod_\alpha S_\alpha$ has
\begin{equation}\label{eq:newton-strict}
 \operatorname{ord}_{S_\alpha}f=1,\qquad
 \operatorname{ord}_{S_\alpha}x_i=\operatorname{ord}_{S_\alpha}g=\operatorname{ord}_{S_\alpha}h_i=0,
\end{equation}
and
\begin{equation}\label{eq:newton-aux}
 C\cap K=\varnothing,\qquad E\subset C\Longrightarrow
 (\operatorname{ord}_Eg,\operatorname{ord}_Eh_1,\ldots,\operatorname{ord}_Eh_n)\neq0.
\end{equation}
A local equation for $b_{f,0}$ has all coefficients in $\mathbb C[x,g^{-1},s]$.
\end{proposition}
\begin{proof}
First check the pair near $K$. In a chart with $p\in K\cap O(\sigma)$ choose $u_*\in\operatorname{relint}\sigma\subset\mathbb R_{>0}^n$ and a common minimizing $a_*$. Then
\begin{equation}
 f=x^{a_*}F_\sigma(y,t),\qquad F_\sigma(0,t)=P_\sigma(t),\qquad G=G(u_*)\text{ compact}.
\end{equation}
On the torus point with $y_i=1$ and the prescribed $t$, the normal Euler derivatives of $f_G=x^{a_*}P_\sigma$ are $N_f(u_i)f_G$; the others are
\begin{equation}
 D_{u_{r+j}}f_G=x^{a_*}\bigl(\langle u_{r+j},a_*\rangle P_\sigma+t_j\partial_{t_j}P_\sigma\bigr).
\end{equation}
\begin{equation}
 P_\sigma(t)=0\Longrightarrow
 (t_1\partial_{t_1}P_\sigma,\ldots,t_{n-r}\partial_{t_{n-r}}P_\sigma)(t)\neq0
\end{equation}
by \eqref{eq:ND}. Therefore
\begin{equation}
 dy_1\wedge\cdots\wedge dy_r\wedge dF_\sigma(p)\neq0
 \quad\text{on }V(F_\sigma).
\end{equation}
Thus $(y_1,\ldots,y_r,F_\sigma)$ is part of a regular parameter system:
the local boundary equation is $y_1\cdots y_rF_\sigma=0$ and
$\operatorname{ord}_{V(F_\sigma)}f=1$.

Put $Y_{\rm fin}=\pi_\Sigma^{-1}(\mathbb A^n)$ and write the strict transform of $\operatorname{div}(f)$ there as
$\overline S=\sum_\alpha n_\alpha\overline S_\alpha$. Define
\begin{equation}\begin{gathered}
 Z_{\rm bad}=\bigl(Y_{\rm fin}\setminus
 \operatorname{SNC}(Y_{\rm fin},B_\Sigma+\overline S_{\rm red})\bigr)
 \cup\bigcup_{\alpha\neq\beta}(\overline S_\alpha\cap\overline S_\beta)
 \cup\bigcup_{n_\alpha>1}\overline S_\alpha,\\
 F_{\rm bad}=\pi_\Sigma(Z_{\rm bad})\subset\mathbb A^n .
\end{gathered}\end{equation}
Here $\operatorname{SNC}(Y,D)$ is the locus of points admitting regular parameters with $D=V(y_1\cdots y_e)$.
The local calculation above gives $Z_{\rm bad}\cap K=\varnothing$.
Properness gives $F_{\rm bad}=\overline{F_{\rm bad}}$ and $0\notin F_{\rm bad}$.
Choose $p_0\in I(F_{\rm bad})$ with $p_0(0)\neq0$, and let $d$ be the denominator from Lemma \ref{lem:algebraic}. Define
\begin{equation}
 g_0=\frac{dp_0}{d(0)p_0(0)},\qquad
 g(x)=\prod_{\epsilon\in\{\pm1\}^n}g_0(\epsilon_1x_1,\ldots,\epsilon_nx_n).
\end{equation}
\begin{equation}\begin{gathered}
 d\mid g,\quad g(0)=1,\quad
 g(x_1,\ldots,-x_i,\ldots,x_n)=g(x),\quad F_{\rm bad}\subset V(g),\\
 (g\circ\pi_\Sigma)|_K=(h_i\circ\pi_\Sigma)|_K=1 .
\end{gathered}\end{equation} Resolve the boundary of $U$ while preserving its SNC locus \cite[Theorem 1.4]{BDMV14}. This is an isomorphism near $K$ because $g=h_i=1$ there. In the finite region,
$\operatorname{center}(E)\subset V(g\prod_i h_i)$ implies
$\operatorname{ord}_Eg+\sum_i\operatorname{ord}_Eh_i>0$. At infinity,
\begin{equation}\label{eq:infinity-aux}
 h_i/x_i^L=\gamma_i+x_i^{-L}\text{ is a unit near }x_i=\infty,
 \qquad\operatorname{ord}_Eh_i=L\operatorname{ord}_Ex_i<0.
\end{equation}
If two remaining strict components meet, blow up their SNC intersection. In the charts $(y_1,y_2)=(vy_2,y_2)$ and $(y_1,uy_1)$,
\begin{equation}
 \widetilde S_1\cap\mathbb P^1=\{[0:1]\},\qquad
 \widetilde S_2\cap\mathbb P^1=\{[1:0]\},\qquad
 \widetilde S_1\cap\widetilde S_2=\varnothing .
\end{equation} Subsequent inverse images preserve disjointness. These centers are outside $K$, over the bad locus or infinity, so their exceptional divisors satisfy \eqref{eq:newton-aux}. Put the unprotected reduced strict components in $S$, the original toric transforms in $B$, and all other components in $C$.
\end{proof}

Introduce independent parameters $w_i,T_i,W$ and write
\begin{align}\label{eq:newton-connection}
 \Omega&=\bigwedge_i d\log x_i,\qquad
 \mathcal F=x^wf^sg^W\prod_i h_i^{T_i},\notag\\
 \alpha&=d\log\mathcal F=\sum_iw_i d\log x_i+s\,d\log f+W\,d\log g+\sum_iT_i d\log h_i.
\end{align}
The symbols $\mathcal F^{\pm1}$ specify formal connection frames, not chosen branches. All residues
\begin{equation}\label{eq:newton-residue}
 \ell_E=\sum_iw_i\operatorname{ord}_Ex_i+s\operatorname{ord}_Ef
 +W\operatorname{ord}_Eg+\sum_iT_i\operatorname{ord}_Eh_i
\end{equation}
are affine functions of the parameters. Put
\begin{equation}\label{eq:newton-pairing}
 \mathscr B(s,w,T,W)=\langle[\Omega]_+,[R\Omega]_-\rangle,
 \qquad a_+=1\text{ on }S,\ a_+=0\text{ on }B+C,\ a_-=1-a_+.
\end{equation}
\begin{proposition}\label{prop:newton-pairing-definition}
Let $\mathbb F=\mathbb C(s,w,T,W)$, $\nabla_\pm=d\pm\alpha\wedge$, and let
$a_\pm$ be the complementary orders of \eqref{eq:newton-pairing}.
For $a_0\leq a_-$ with $R\Omega\in H^0(Y,K_-(a_0)^n)$, the inclusion gives
\begin{equation}
 \iota_{a_-,a_0}:\mathbb H^n(Y,K_-(a_-))_\mathbb F
 \xrightarrow{\sim}\mathbb H^n(Y,K_-(a_0))_\mathbb F .
\end{equation}
Define
\begin{equation}
 x=[\Omega]\in\mathbb H^n(K_+(a_+))_\mathbb F,\quad
 y=\iota_{a_-,a_0}^{-1}[R\Omega],\quad
 \mathscr B=\langle x,y\rangle\in\mathbb F.
\end{equation}
The class $y$ is independent of $a_0$. The expression denotes a hypercohomology class and does not require $R\Omega\in K_-(a_-)^n$.
\end{proposition}
\begin{proof}
Each divisor of $x_i$ is supported on $B+C$. Pullback of a logarithmic differential therefore gives
\begin{equation}
 d\log x_i\in H^0(Y,\Omega_Y^1(\log D)),\qquad
 \operatorname{ord}^{\log}_{E}\Omega\geq0,\qquad
 \operatorname{ord}^{\log}_{S_\alpha}\Omega\geq1,
\end{equation}
where the last inequality uses that all $x_i$ are units on $S_\alpha$ and an ordinary top form has a factor $y_\alpha$ in a logarithmic coframe. Thus $\Omega\in H^0(Y,K_+(a_+)^n)$.
For an original toric divisor $E_u$, the coefficient vector of $w$ in $\ell_{E_u}$ is $u\neq0$; on $S_\alpha$ the residue is $s$; on $C$ a $T$ or $W$ coefficient is nonzero by \eqref{eq:newton-aux}. Consequently
\begin{equation}
 \ell_E\notin\mathbb C,\qquad -\ell_E+j\in\mathbb F^*
 \quad(E\subset D,\ j\in\mathbb Z).
\end{equation}
Put
$a_{0,E}=\min(a_{-,E},\operatorname{ord}^{\log}_E(R\Omega))$. Corollary \ref{cor:lattice-compare} gives
\begin{equation}
 \mathbb H^n(Y,K_-(a_-))\xrightarrow{\sim}
 \mathbb H^n(Y,K_-(a_0))
 \xrightarrow{\sim}\mathbb H^n(Y,\Omega_Y^\bullet(*D),\nabla_-).
\end{equation}
For $a_1\leq a_0,a_0'$,
$\iota_{a_0,a_1}\iota_{a_-,a_0}
=\iota_{a_0',a_1}\iota_{a_-,a_0'}$, proving independence.
At each elementary comparison, \eqref{eq:cochain-replacement} gives
$c'=c-\mathsf D(\sigma\mathsf H\pi c)$, $\pi c'=0$, $[c']=[c]$.
Equivalently, use \eqref{eq:cube-representative} with $\eta=R\Omega$.
Finally $a_++a_-=\boldsymbol1$ gives
$\mathscr B=\operatorname{Tr}_Y(x\cup y)\in\mathbb F$.
\end{proof}

\section{The Newton trace calculation}\label{sec:newton-trace}
\subsection{An ordered operation selecting the local fibre}
For the integer $L$ of Proposition \ref{prop:newton-compact}, define
\begin{equation}\label{eq:newton-projector}
 \mathcal S_iF=F|_{w_i=z_i}-\operatorname{CT}_{V_i=\infty}F|_{w_i=z_i-LV_i},\qquad
 \mathcal P_z=\mathcal S_n\circ\cdots\circ\mathcal S_1\circ
 \operatorname{CT}_{T_n=\infty}\circ\cdots\circ\operatorname{CT}_{T_1=\infty}.
\end{equation}
Thus the $T$ operations precede the $w$ operations. All intermediate functions are rational functions over the field of the variables not yet eliminated.
\begin{lemma}\label{lem:local-projector}
Let $\Lambda\subset\operatorname{Irr}D$ be finite with
$\bigcap_{E\in\Lambda}E\neq\varnothing$ (the empty intersection is $Y$).
For $P\in\mathbb C[s,w,T,W]$, $d_E,e_{Ea}\geq1$,
$j_{Ea}\in\mathbb Z$ and $\varepsilon_{Ea}\in\{1,-1\}$, put
\begin{equation}
 F=P\prod_{E\in\Lambda}\prod_{a=1}^{d_E}
       (\varepsilon_{Ea}\ell_E+j_{Ea})^{-e_{Ea}},
\end{equation}
where $\ell_E$ is \eqref{eq:newton-residue} and every denominator is nonzero.
For $\mathcal P_z$ in \eqref{eq:newton-projector},
\begin{equation}\label{eq:projector-support}
 \mathcal P_zF\neq0\quad\Longrightarrow\quad
 \varnothing\neq\bigcap_{E\in\Lambda}E\subset K.
\end{equation}
The same is true after multiplication by a rational function of $q$. If $\operatorname{relint}\sigma\subset\mathbb R_{>0}^n$, then
\begin{equation}\label{eq:projector-cone}
 \mathcal P_z\left(\prod_{u\in\sigma(1)}\eta_u(s,w)^{-1}\right)
 =\prod_{u\in\sigma(1)}\eta_u(s,z)^{-1}.
\end{equation}
\end{lemma}
\begin{proof}
Write $F=P(w_i)+F_{<0}(w_i)$, with $F_{<0}(\infty)=0$. Then
\begin{equation}
 \operatorname{CT}_{V_i=\infty}P(z_i-LV_i)=P(z_i),\qquad
 \operatorname{CT}_{V_i=\infty}F_{<0}(z_i-LV_i)=0,
 \qquad\mathcal S_iF=F_{<0}(z_i).
\end{equation}
If $\operatorname{ord}_Ex_i=0$ for all $E\in\Lambda$, then
$\partial_{w_i}(\varepsilon_{Ea}\ell_E+j_{Ea})=0$ for every factor.
Lemma \ref{lem:ct} gives
$\operatorname{CT}^{\rm ord}_{T=\infty}F
\in\mathbb C(s,(w_j)_{j\neq i},W)[w_i]$,
so $\mathcal P_zF=0$. If a label has negative $x_i$-order, the nonempty intersection of the labels maps into $x_i=\infty$. In a neighborhood of that intersection, \eqref{eq:infinity-aux} gives, for every label $E'$,
\begin{equation}
 \operatorname{ord}_{E'}h_i=L\operatorname{ord}_{E'}x_i,\qquad
 [T_i](\pm\ell_{E'}+j)=L[w_i](\pm\ell_{E'}+j).
\end{equation}
Consequently
\begin{equation}
 \partial_{w_i}L\neq0\Rightarrow\partial_{T_i}L\neq0,\qquad
 \operatorname{Den}(\operatorname{CT}_{T_i=\infty}F)
 \subset\{[L]\in\operatorname{Den}(F):\partial_{w_i}L=0\}.
\end{equation}
Later extractions retain subsets of these factors by \eqref{eq:ct-denominators}.
Their $w_i$-polynomial part is annihilated by $\mathcal S_i$, so $\mathcal P_zF=0$. Survival requires
\begin{equation}
 (\forall i)(\exists E_i\in\Lambda)\operatorname{ord}_{E_i}x_i>0,\qquad
 \bigcap_{E\in\Lambda}E\subset\bigcap_i\overline\pi^{-1}(x_i=0)=K.
\end{equation}
For $a(q)\in\mathbb C(q)$, $\mathcal P_z(a(q)F)=a(q)\mathcal P_zF$.
For the cone product let $d_i=\#\{u\in\sigma(1):u_i>0\}\geq1$ by \eqref{eq:central-cone}.
After preceding evaluations $w_j=z_j$,
$\prod_u\eta_u(s,w)^{-1}=O(w_i^{-d_i})$.
Thus its polynomial part in $w_i$ is zero and $\mathcal S_i$ acts by $w_i=z_i$.
\end{proof}

\subsection{Tuple representatives with controlled boundary rows}
Fix $I\in\mathcal I(A)$ with $|I|=k+1$. Decompose the toric boundary as $B=B_0+B_1$, where
\begin{equation}\label{eq:B1}
 E_u\subset B_1\quad\Longleftrightarrow\quad
 \langle u,a\rangle=N_f(u)\quad(\forall a\in I).
\end{equation}
For the fixed tuple put
$b_E=\max(0,-\operatorname{ord}^{\log}_E(M_I\Omega))$ for $E\subset C$, and set
\begin{equation}
 D'=B+C,\qquad L_0=\mathcal O_Y(-B_0+\sum_{E\subset C}b_EE),\qquad
 L_*=\mathcal O_Y(-B_0-B_1-C).
\end{equation}
Rows are indexed by $F\subset\operatorname{Irr}(B_1)$ and $J\subset\operatorname{Irr}(C)$, with
\begin{equation}
 I_{Z_{F,J}}=\sum_{E\in F}\mathcal O_Y(-E)+\sum_{E\in J}\mathcal O_Y(-(b_E+1)E).
\end{equation}
Use the boundary and cover signs of \eqref{eq:triple-complex} for
$\Omega_Y^\bullet(\log D')(*S)\otimes L_0$ restricted to these rows. In this subsection $J$ indexes auxiliary divisors.
\begin{proposition}\label{prop:tuple-rows}
Let $I\in\mathcal I(A)$, $|I|=k+1$, and use the explicitly defined
$B_0,B_1,L_0,L_*,Z_{F,J}$ above. Put
$C_{F,J}^\bullet=(\Omega_Y^\bullet(\log D')(*S)\otimes L_0)|_{Z_{F,J}}$.
For $E=V(y_E)\subset B_1$, let $v_E=y_E\partial_{y_E}$ denote the normal logarithmic vector on its reduced row.
There exists
\begin{equation}
 c\in\bigoplus_{|F|+|J|+a+p=n}\check C^a(C_{F,J}^p),\quad
 \mathsf Dc=0,\quad[c]=[M_I\Omega]_- ,
\end{equation}
whose $J=\varnothing$ rows have $a=0$ and coefficients
\begin{equation}\label{eq:tuple-rows}
 c_F=\left.
 \frac{\iota_{v_{E_r}}\cdots\iota_{v_{E_1}}(M_I\Omega)}{\prod_{E\in F}(-\ell_E)}
 \right|_{Z_{F,\varnothing}},\qquad F=(E_1<\cdots<E_r).
\end{equation}
They have ordinary pole order at most $k+1$ along $S$, and
\begin{equation}\label{eq:row-dimension}
 Z_{F,J}\neq\varnothing\quad\Longrightarrow\quad |F|\leq n-k.
\end{equation}
Each row coefficient has a finite expansion
\begin{equation}
 \sum_\lambda p_\lambda
   \prod_{\substack{E\in F\cup J\\h\in H_{\lambda E}}}
       (-\ell_E+h)^{-e_{\lambda Eh}},
\end{equation}
with $H_{\lambda E}\subset\mathbb Z$ finite, $e_{\lambda Eh}\geq1$,
and $p_\lambda$ polynomial in the parameters with geometric section coefficients.
\end{proposition}
\begin{proof}
By \eqref{eq:R-expansion} and integrality of valuations,
\begin{equation}
 E\subset B_0\quad\Longrightarrow\quad \operatorname{ord}^{\log}_E(M_I\Omega)\geq1.
\end{equation}
First apply Proposition \ref{prop:restriction-resolution} to the thick $C$ labels. Next insert each reduced $B_1$ label. If $D$ is the old total differential and $\rho_E$ is restriction, the new differential is
\begin{equation}
 D_{\rm new}(c,d)=(Dc,\rho_Ec-Dd).
\end{equation}
On its reduced row use $h_E=\iota_{v_E}/(-\ell_E)$ and $H_E=(-1)^a h_E$, where $a$ is boundary-plus-cover degree. The global reduced contraction commutes with restrictions, and
\begin{equation}
 DH_E+H_ED=1,\qquad
 Dc=0\Longrightarrow D_{\rm new}(c,H_E\rho_Ec)=(0,H_E\rho_EDc)=0.
\end{equation}
In the fixed increasing order of the boundary labels, the sign in \eqref{eq:tuple-rows} is $+1$. Indeed, on a common reduced row, put $\eta=M_I\Omega$ and $h_a=\iota_{v_{E_a}}/(-\ell_{E_a})$. The contraction identities give
\begin{align}
 \nabla_-h_r\cdots h_1\eta
 &=\sum_{a=1}^r(-1)^{r-a}h_r\cdots\widehat h_a\cdots h_1\eta,\notag\\
 (\delta_Bc_{r-1})_F
 &=\sum_{a=1}^r(-1)^{a-1}h_r\cdots\widehat h_a\cdots h_1\eta,\qquad
 \delta_Bc_{r-1}+(-1)^r\nabla_-c_r=0.
\end{align}
For a permutation $\pi$,
$h_{\pi(r)}\cdots h_{\pi(1)}
=\operatorname{sgn}(\pi)h_r\cdots h_1$.
The global section $c_F$ has
$(\delta_Cc_F)_{\alpha\beta}
=c_F|_{U_{\alpha\beta}}-c_F|_{U_{\alpha\beta}}=0$.

At a generic point of $S_\alpha=V(y)$ write $f=yu$, with $u$ a unit. All $x_i$ are units there, so
\begin{equation}
 M_I=y^{-k-1}u^{-k-1}\prod_{a\in I}c_ax^a.
\end{equation}
Since $v_E(y)\in(y)$ and $\Omega$ is ordinary at $S$,
$\iota_{v_E}(y^{-k-1}\Omega_Y^p)\subset y^{-k-1}\Omega_Y^{p-1}$.
Thus $\operatorname{pole}_S(c_F)\leq k+1$. If a row is nonempty, the rays in $F$ lie in one regular cone and are independent. With $V_I=\operatorname{span}_{\mathbb R}(a-a':a,a'\in I)$,
\begin{equation}
 \dim V_I=k,\qquad \operatorname{span}F\subset V_I^\perp,\qquad |F|\leq n-k.
\end{equation}
\begin{equation}\begin{gathered}
 \operatorname{Den}(H_J)\subset\{[-\ell_E+h]:E\in J,\ h\in\mathbb Z\},\quad
 \operatorname{Den}(h_E)=\{[-\ell_E]\},\\
 (F,J)\to(F',J')\Rightarrow F\cup J\subset F'\cup J'.
\end{gathered}\end{equation}
Induction in the restriction recursion gives the stated denominator expansion.
\end{proof}

\subsection{A symbol complex and its coherent comparison}
Ordinary pole order in this subsection uses $dy$, not $d\log y$, at $S_\alpha=V(y)$. For $m\geq0$ set
\begin{equation}\label{eq:pole-complex}
 C_m^p=\Omega_Y^p(\log D')\otimes L_0((p+1+m)S),\qquad
 (F^1C_0)^p=\begin{cases}0,&p=0,\\\Omega_Y^p(\log D')\otimes L_0(pS),&p\geq1,
 \end{cases}
\end{equation}
and $\mathscr S=C_0/F^1C_0$. These complexes may be restricted to every row $Z_{F,J}$.
\begin{lemma}\label{lem:pole-symbol}
Let $S_\alpha=V(y)$ and
$\zeta\in\Omega_Y^1(\log D')$ on the chart.
Write $\nabla_-=d+(q\,dy/y+\zeta)\wedge$.
For $d\in\mathbb Z$ and $a\in\Omega_Y^p(\log D')\otimes L_0$,
\begin{equation}\label{eq:pole-differential}
 \nabla_-(y^{-d}a)=(q-d)y^{-d-1}dy\wedge a+y^{-d}(da+\zeta\wedge a).
\end{equation}
Under the local coefficient identifications,
\begin{equation}
 d_m^p=(q-p-1-m)dy\wedge\quad(m\geq1),\qquad
 d_{\mathscr S}^p=(q-p-1)dy\wedge,\qquad
 \partial_{w_i}d_{\mathscr S}=\partial_{T_i}d_{\mathscr S}=\partial_Wd_{\mathscr S}=0.
\end{equation}
\end{lemma}
\begin{proof}
The identity
$d(y^{-d}a)=-d y^{-d-1}dy\wedge a+y^{-d}da$
gives \eqref{eq:pole-differential}.
For $d=p+1+m$,
\begin{equation}
 y^{-d}(da+\zeta\wedge a)\in C_{m-1}^{p+1},\qquad
 (q-d)y^{-d-1}dy\wedge a\in C_m^{p+1}.
\end{equation}
For $d=p+1$, the second term lies in $(F^1C_0)^{p+1}$ and the first has pole order $p+2$.
Hence $\nabla_-C_m^p\subset C_m^{p+1}$ and
$\nabla_-(F^1C_0)^p\subset(F^1C_0)^{p+1}$, with the stated quotient maps.
\end{proof}
\begin{proposition}\label{prop:pole-reduction}
For the cocycle $c$ in Proposition \ref{prop:tuple-rows}, there exist
$c^{(0)}\in Z^n(\operatorname{Tot}(C_0|_{Z_{F,J}}))$ and a total degree-$n-1$ cochain $e$ in the meromorphic restriction complex with
\begin{equation}\begin{gathered}
 c^{(0)}=c-\mathsf De,\quad c^{(0)}_{F,\varnothing}=c_{F,\varnothing},\\
 \operatorname{Den}(c^{(0)}_{F,J})
 \subset\{[-\ell_E+h]:E\in F\cup J,\ h\in\mathbb Z\}
       \cup\{[q-a]:a\in\mathbb Z\}.
\end{gathered}\end{equation}
\end{proposition}
\begin{proof}
On $C_m/C_{m-1}$, $m\geq1$, put
\begin{equation}
 d_m^p=(q-p-1-m)dy\wedge,\qquad h_m^p=\frac{\iota_{\partial_y}}{q-p-m}\ (p\geq1),\quad h_m^0=0.
\end{equation}
Then
\begin{equation}
 d_m^{p-1}h_m^p=dy\wedge\iota_{\partial_y},\quad
 h_m^{p+1}d_m^p=\iota_{\partial_y}(dy\wedge-),\quad d_mh_m+h_md_m=1.
\end{equation}
On a row $J=\varnothing$ with $r=|F|$, its internal degree is $p=n-r\geq k$, so its pole order $k+1$ is at most $p+1$. Those rows already lie in $C_0$.

For the finite coefficient list $\{c_\lambda\}$, of internal degrees $p_\lambda$, set
$m=\max(0,\max_\lambda(\operatorname{pole}_S(c_\lambda)-p_\lambda-1))$.
Then $c\in\operatorname{Tot}^nC_m$.
For $m>0$ its quotient $\overline c=\sum_a\overline c_a$ has
$\overline c_{F,\varnothing}=0$, where $a$ is boundary plus cover degree.
Define
\begin{equation}
 \overline e_{-1}=0,\qquad r_a=\overline c_a-\delta\overline e_{a-1},\qquad
 \overline e_a=(-1)^ah_mr_a.
\end{equation}
Its cocycle equation gives
\begin{align*}
 d_mr_a&=(-1)^{a+1}\delta\overline c_{a-1}-\delta d_m\overline e_{a-1}\\
 &=(-1)^{a+1}\delta\overline c_{a-1}-(-1)^{a-1}\delta(\overline c_{a-1}-\delta\overline e_{a-2})=0,\\
 \overline c_a&=\delta\overline e_{a-1}+(-1)^ad_m\overline e_a.
\end{align*}
At internal degree zero,
$r_a=(d_mh_m+h_md_m)r_a=h_md_mr_a=0$.
On each affine intersection choose a coefficientwise $\mathbb C$-linear section
$\sigma:C_m/C_{m-1}\to C_m$.
Set $e_{F,J}=\sigma(\overline e_{F,J})$ for $J\neq\varnothing$ and
$e_{F,\varnothing}=0$. Then
\begin{equation}
 c'=c-\mathsf De,\quad\mathsf Dc'=0,\quad c'\in C_{m-1}.
\end{equation}
Every restriction has $J\subset J'$, so $(\mathsf De)_{F,\varnothing}=0$.
Also
$\operatorname{Den}(c-\mathsf De)\subset
\operatorname{Den}(c)\cup\{[q-p-m]:0\leq p\leq n\}$.
Iterating for $m,m-1,\ldots,1$ and summing the lifted primitives gives $c^{(0)}$.
\end{proof}
\begin{proposition}\label{prop:coherent-symbol}
For every row define
$i_{F,J}:(L_0|_{Z_{F,J}})[0]\to\mathscr S|_{Z_{F,J}}$
by $i_{F,J}^0:L_0|_{Z_{F,J}}\hookrightarrow L_0(S)|_{Z_{F,J}}$ and
$i_{F,J}^{p>0}=0$.
Over $\mathbb C(q)$,
\begin{equation}
 \mathcal H^p(i_{F,J})\text{ is an isomorphism }(\forall p),\qquad
 i_{F',J'}\rho_{FJ}^{F'J'}=\rho_{FJ}^{F'J'}i_{F,J}.
\end{equation}
With
$\mathcal C^r(L_0)=\bigoplus_{|F|+|J|=r}L_0|_{Z_{F,J}}$
and the alternating restriction differential, these maps induce
\begin{equation}\label{eq:symbol-trace}
 \mathbb H^n(\operatorname{Tot}\mathscr S)\xrightarrow{\sim}
 H^n(\mathcal C(L_0))\xrightarrow{\sim}H^n(Y,L_*)
 \xrightarrow{\cdot\Omega}H^n(Y,K_Y)\xrightarrow{\operatorname{Tr}_Y}\mathbb C(q).
\end{equation}
For a transferred tuple symbol, this equals $\langle[\Omega]_+,[M_I\Omega]_-\rangle$.
\end{proposition}
\begin{proof}
Write $\operatorname{Log}^p=\Omega_Y^p(\log(D'+S))\otimes L_0$, and for $\ell=0,1$ define
\begin{equation}
 \mathscr C_\ell^p=\begin{cases}0,&p<\ell,\\\Omega_Y^p(\log D')\otimes L_0((p-\ell+1)S),&p\geq\ell.
 \end{cases}
\end{equation}
Thus $\mathscr C_0=C_0$ and $\mathscr C_1=F^1C_0$. Locally split
$\Omega_Y^1(\log D')=\mathcal O_Ydy\oplus V_{\rm tan}$, $\operatorname{rank}V_{\rm tan}=n-1$. The quotient $\mathscr C_\ell/\operatorname{Log}^{\geq\ell}$ has tangential jets $y^{-j}a$ with $1\leq j\leq p-\ell+1$ and normal jets $y^{-j}dy\wedge b$ with $2\leq j\leq p-\ell+1$. Filter by $j-p$. The graded differential is
\begin{equation}
 (p,j,a)_{\rm tan}\longmapsto(q-j)(p+1,j+1,dy\wedge a)_{\rm nor}.
\end{equation}
The tangential jet $(p,j)$ pairs with the normal jet $(p+1,j+1)$,
with inverse $(q-j)^{-1}\iota_{\partial_y}$.
Since $\bigwedge^nV_{\rm tan}=0$, no unpaired top jet remains. Thus
\begin{equation}
 \operatorname{gr}(\mathscr C_\ell/\operatorname{Log}^{\geq\ell})
 \simeq\bigoplus_{p,j}[A_{pj}\xrightarrow{(q-j)\operatorname{id}}A_{pj}],
 \quad H^\bullet(\operatorname{gr})=0
 \Rightarrow H^\bullet(\mathscr C_\ell/\operatorname{Log}^{\geq\ell})=0.
\end{equation}
On a thick row the local ring is
$R_{\rm loc}/(z_1^{d_1},\ldots,z_a^{d_a})$ with
$(y,z_1,\ldots,z_a)$ part of a regular parameter system.
Multiplication by $y$ is injective; the same jet pairs and inverses are therefore defined.

The exact sequences
\begin{equation}
 0\to\operatorname{Log}^{\geq1}\to\operatorname{Log}\to L_0[0]\to0,\qquad
 0\to F^1C_0\to C_0\to\mathscr S\to0
\end{equation}
give the quasi-isomorphism by their long exact cohomology sequences.
All jet inverses lie in $\mathbb C(q)$.
The restriction resolution has
\begin{equation}
 \mathcal H^0(\mathcal C(L_0))
 =L_0(-B_1-\sum_{E\subset C}(b_E+1)E)=L_*,
 \qquad \mathcal H^{r>0}(\mathcal C(L_0))=0.
\end{equation}
Finally
\begin{equation}
 \Omega L_*\subset K_Y,\qquad \Omega\wedge\operatorname{Log}^p=0\quad(p>0),
\end{equation}
so \eqref{eq:symbol-trace} is exactly the coherent pairing of Proposition \ref{prop:pairing}.
\end{proof}

\subsection{Central rows and adjunction}
Call a nonempty row central when its support is contained in $K$.
\begin{lemma}\label{lem:central-symbol}
Fix $I\in\mathcal I(A)$, $|I|=k+1$, and a nonempty row
$Z_{F,\varnothing}$ with $F\subset\operatorname{Irr}B_1$.
Set $r=|F|$, $\sigma=\sum_{E_u\in F}\mathbb R_{\geq0}u$,
and let $\overline c_F$ be the image of \eqref{eq:tuple-rows} in
$\mathscr S^{n-r}|_{Z_{F,\varnothing}}$. Then
\begin{equation}
 Z_{F,\varnothing}\subset K\ \Longleftrightarrow\ V(\sigma)\subset K
 \ \Longleftrightarrow\ \operatorname{relint}\sigma\subset\mathbb R_{>0}^n.
\end{equation}
One has $\overline c_F=0$ if $|F|\neq n-k$. In that degree, a central row is
\begin{equation}\label{eq:central-face}
 X=V(\sigma)\subset K,\quad\dim X=k,\quad
 G=G(u_*),\ u_*\in\operatorname{relint}\sigma,\quad I\subset G,\quad\dim G=k.
\end{equation}
Moreover
\begin{equation}
 X\cap C=\varnothing,\quad X\cap E=\varnothing\ (E\subset B_1,\ E\notin F),
 \quad d_{\mathscr S}\overline c_F=\delta_B\overline c_F=\delta_C\overline c_F=0.
\end{equation}
\end{lemma}
\begin{proof}
On a neighborhood $V$ of $K$ the modification is the identity. Thus
\begin{equation}
 \mu(Z_{F,\varnothing})\subset V(\sigma),\qquad
 \mu(Z_{F,\varnothing})\cap V=V(\sigma)\cap V.
\end{equation}
If $Z_{F,\varnothing}\subset K$, then $V(\sigma)\cap V$ is nonempty and open in the irreducible $V(\sigma)$, so
\begin{equation}
 V(\sigma)=\overline{V(\sigma)\cap V}\subset\mu(Z_{F,\varnothing})\subset K .
\end{equation}
Conversely, $V(\sigma)\subset K\subset V$ and $\mu^{-1}(V)\simeq V$ give
$Z_{F,\varnothing}=V(\sigma)\subset K$.
The remaining equivalence is \eqref{eq:central-cone}.
If $r=|F|<n-k$, then $p=n-r\geq k+1$ and the pole bound gives $c_F\in(F^1C_0)^p$, so its symbol is zero. Larger $r$ is excluded by \eqref{eq:row-dimension}. For $r=n-k$, choose $a_*\in I$ and write $u_*=\sum t_i u_i$, $t_i>0$. For $a\in G$,
\begin{equation}
 0=\langle u_*,a-a_*\rangle=\sum_it_i\langle u_i,a-a_*\rangle,\quad
 \langle u_i,a-a_*\rangle\geq0.
\end{equation}
Hence each summand is zero and
\begin{equation}
 I\subset G\subset a_*+\sigma^\perp,\qquad k\leq\dim G\leq n-r=k.
\end{equation}
An extra $B_1$ label meeting $X$ would give $r+1\leq n-k$, a contradiction; $C\cap X=\varnothing$ follows from \eqref{eq:newton-aux}. All outgoing row restrictions vanish.
Choose an angular lattice basis $m_1,\ldots,m_k$ of $M\cap\sigma^\perp$ and put $t_j=x^{m_j}$, $\Omega_X=\bigwedge_jd\log t_j$. Up to orientation,
\begin{equation}
 \Omega=d\log y_1\wedge\cdots\wedge d\log y_r\wedge\Omega_X,
 \quad f=x^{a_*}F(y,t),\quad F(0,t)=P(t),\quad y_i\partial_{y_i}F|_X=0.
\end{equation}
Let $\varepsilon_\sigma=\det(u_1,\ldots,u_n)\in\{1,-1\}$ for the ordered lattice basis defining these coordinates, and put
\begin{equation}
 h_F=\frac{\varepsilon_\sigma\prod_{a\in I}c_at^{a-a_*}}
             {\prod_{E\in F}(-\ell_E)},\qquad
 \overline c_F=\left[\frac{h_F\Omega_X}{P^{k+1}}\right].
\end{equation}
On $S\cap X$, $dF|_X=dP$ and
$dP\wedge\Omega_X\in\Omega_X^{k+1}=0$. Therefore
\begin{equation}\begin{gathered}
 d_{\mathscr S}\overline c_F
 =\left[\frac{(q-k-1)h_FdP\wedge\Omega_X}{P^{k+2}}\right]=0,
 \qquad\delta_C\overline c_F=0,\\
 \mathsf D\overline c_F=\delta_B\overline c_F+(-1)^r\delta_C\overline c_F+
 (-1)^rd_{\mathscr S}\overline c_F=0.
\end{gathered}\end{equation}
\end{proof}
\begin{lemma}\label{lem:row-trace}
Let $X=V(\sigma)$ be \eqref{eq:central-face}, $r=n-k$,
$M_X=M\cap\sigma^\perp$, and
$\Omega_X=\bigwedge_{j=1}^kd\log t_j$ for an oriented basis of $M_X$.
Then, for $D_X=B_0|_X$,
\begin{equation}
 L_0|_X=\mathcal O_X(-D_X)\xrightarrow[\sim]{\cdot\Omega_X}K_X .
\end{equation}
For ordered normal equations $(y_1,\ldots,y_r)$ put $X_j=V(y_1,\ldots,y_j)$ and
\begin{equation}
 \partial_\sigma=
 \partial_{X_1/Y}\circ\cdots\circ\partial_{X/X_{r-1}}:
 H^k(X,K_X)\to H^n(Y,K_Y).
\end{equation}
Then $\operatorname{Tr}_Y\partial_\sigma=\operatorname{Tr}_X$.
The restriction-complex map \eqref{eq:symbol-trace} on this row is
$\partial_\sigma$ with the totalization sign of \eqref{eq:triple-complex}.
\end{lemma}
\begin{proof}
All boundary components of $X$ are restrictions of $B_0$, by Lemma \ref{lem:central-symbol}. Thus
\begin{equation}
 D_X=B_0|_X,\quad\operatorname{div}(\Omega_X)=-D_X,\quad L_0|_X=\mathcal O_X(-D_X)\xrightarrow{\cdot\Omega_X}K_X.
\end{equation}
For the regular embedding $i:X\hookrightarrow Y$ with ordered equations $y_1,\ldots,y_r$, the Koszul differential is
\begin{equation}
 \partial(e_{j_1}\wedge\cdots\wedge e_{j_b})
 =\sum_{h=1}^b(-1)^{h-1}y_{j_h}e_{j_1}\wedge\cdots\widehat e_{j_h}\cdots\wedge e_{j_b}.
\end{equation}
Adjunction gives $K_X=i^*K_Y\otimes\det N_{X/Y}$. Both the restriction-cube extension and the adjunction extension represent $1$ in
$\operatorname{Ext}_Y^r(i_*K_X,K_Y)=H^0(X,\mathcal O_X)$: their local coefficient is the ordered fraction $\beta/(y_1\cdots y_r)$, since
\begin{equation}
 \operatorname{Res}_{y_r=0}\cdots\operatorname{Res}_{y_1=0}
 (d\log y_1\wedge\cdots\wedge d\log y_r\wedge\beta)=\beta.
\end{equation}
\begin{equation}
 \operatorname{Tr}_Y\partial_\sigma
 =\operatorname{Tr}_{X_1}\partial_{X_2/X_1}\cdots\partial_{X/X_{r-1}}
 =\cdots=\operatorname{Tr}_X
\end{equation}
by \eqref{eq:adjunction-trace}. The remaining signs are exactly those in
$\delta_B+(-1)^r\delta_C+(-1)^{r+c}\nabla_-$.
\end{proof}

\subsection{The projective Jacobian on a compact face}
Fix the face $G$ of \eqref{eq:central-face}, choose $a_*\in G\cap A$, and put
$\Delta=G-a_*\subset M_X\otimes\mathbb R$. Define
\begin{equation}\begin{gathered}
 N_X=N/(N\cap\operatorname{span}_{\mathbb R}\sigma),\qquad
 \Sigma_X=\{\tau/\operatorname{span}_{\mathbb R}\sigma:\tau\in\Sigma,\ \sigma\preceq\tau\},\\
 h_\Delta(v)=\min_{a\in\Delta}\langle v,a\rangle,\quad
 D_\Delta=-\sum_{\rho\in\Sigma_X(1)}h_\Delta(v_\rho)D_\rho,\quad
 H_G=\mathcal O_X(D_\Delta),
\end{gathered}\end{equation}
where $v_\rho$ is the primitive generator of $\rho$ and $D_\rho$ is its invariant divisor on $X$.
If $b_\tau$ is a minimizing vertex of $\Delta$ on a chart, the frames and local coefficients are
\begin{equation}
 e_\tau=t^{b_\tau-b_{\tau'}}e_{\tau'},\qquad H^{(\tau)}=t^{-b_\tau}H.
\end{equation}
Put $\bar a=a-a_*$ and
\begin{equation}\label{eq:face-PQ}
 P=\sum_{a\in A\cap G}c_at^{\bar a},\quad P_j=t_j\partial_{t_j}P,\quad
 Q=\sum_{\substack{I\subset A\cap G,\ |I|=k+1\\I\text{ independent}}}v_I^2\prod_{a\in I}c_at^{\bar a}.
\end{equation}
\begin{proposition}\label{prop:face-jacobian}
Let $X=V(\sigma)$, $\Delta=G-a_*\subset M_X\otimes\mathbb R$,
$H_G=\mathcal O_X(D_\Delta)$, $D_j^X=t_j\partial_{t_j}$,
and let $P,P_j,Q$ be \eqref{eq:face-PQ}. Put $P_0=P$. Then
\begin{equation}
 P_j\in H^0(X,H_G),\quad \bigcap_{j=0}^kV_X(P_j)=\varnothing,\quad
 U_j=X\setminus V_X(P_j),\quad X=\bigcup_{j=0}^kU_j .
\end{equation}
Moreover
\begin{equation}\label{eq:face-jacobian}
 Q=\det\begin{pmatrix}
 P&P_1&\cdots&P_k\\
 D_1^XP&D_1^XP_1&\cdots&D_1^XP_k\\
 \vdots&\vdots&&\vdots\\
 D_k^XP&D_k^XP_1&\cdots&D_k^XP_k
 \end{pmatrix},\qquad Q\Omega_X\in H^0(X,K_XH_G^{k+1}),
\end{equation}
and on the cover $U_j=\{P_j\neq0\}$, $P_0=P$,
\begin{equation}\label{eq:face-degree}
 \operatorname{Tr}_X\left[\frac{Q\Omega_X}{PP_1\cdots P_k}\right]=\operatorname{Vol}_{\mathbb Z}(G).
\end{equation}
\end{proposition}
\begin{proof}
On a torus orbit only the minimizing subface remains.
For $\sigma\preceq\tau$ choose $a_\tau\in A$ minimizing every vector of $\tau$. Then
\begin{equation}\begin{gathered}
 a_\tau\in G,\quad b_\tau=a_\tau-a_*\in\Delta,\quad
 \langle v,a-b_\tau\rangle\geq0\quad(a\in\Delta,\ v\in\tau/\operatorname{span}\sigma),\\
 h_\Delta|_{\tau/\operatorname{span}\sigma}=\langle\,\cdot\,,b_\tau\rangle .
\end{gathered}\end{equation}
Thus the displayed Cartier divisor and its monomial frames define $H_G$ on $\Sigma_X$. In a toric trivialization its sections are
\begin{equation}
 P^{(\tau)}=\sum_ac_at^{\bar a-b_\tau},\quad
 P_j^{(\tau)}=\sum_ac_a\bar a_jt^{\bar a-b_\tau},\quad
 (P,P_j)|_{O(\tau)}=(P_\tau,D_j^XP_\tau+(b_\tau)_jP_\tau).
\end{equation}
For the corresponding compact subface,
$P^{(\tau)}=P_j^{(\tau)}=0\ (\forall j)$ implies
$P_\tau=D_j^XP_\tau=0\ (\forall j)$, contrary to \eqref{eq:ND}. Thus
$\Phi:X\to\mathbb P^k$, $t\mapsto[P:P_1:\cdots:P_k]$, is a morphism with $\Phi^*\mathcal O(1)=H_G$.
For a primitive boundary ray $v$ and a minimizing vertex $b$, independence of $I$ gives
\begin{equation}
 \sum_{a\in I}\langle v,\bar a-b\rangle\geq1.
\end{equation}
Equality to zero would put $I$ in the proper hyperplane
$\langle v,\bar a-b\rangle=0$, contrary to $\dim\operatorname{aff}I=k$.
Thus
\begin{equation}
 \operatorname{ord}_{E_v}(t^{-(k+1)b}Q\Omega_X)
 \geq\min_I\sum_{a\in I}\langle v,\bar a-b\rangle-1\geq0 .
\end{equation}
This gives the stated global section.
For $z_a=c_at^{\bar a}$ and $v_a=(1,\bar a_1,\ldots,\bar a_k)^{\mathsf T}$, the matrix in \eqref{eq:face-jacobian} is $\sum_a z_av_av_a^{\mathsf T}$. Cauchy--Binet gives
\begin{equation}
 \det\Bigl(\sum_az_av_av_a^{\mathsf T}\Bigr)
 =\sum_{|I|=k+1}\det(V_I)^2\prod_{a\in I}z_a=Q,
 \quad |\det V_I|=v_I.
\end{equation}
For homogeneous coordinates $Z_0,\ldots,Z_k$, put
$\Theta=\sum_i(-1)^iZ_i\,dZ_0\wedge\cdots\widehat{dZ_i}\cdots\wedge dZ_k$. Determinant expansion gives
\begin{equation}
 \Phi^*\Theta=Q\Omega_X,\qquad
 \left[\frac{Q\Omega_X}{PP_1\cdots P_k}\right]
 =\Phi^*\left[\frac{\Theta}{Z_0\cdots Z_k}\right]=c_1(H_G)^k.
\end{equation}
\begin{equation}
 \operatorname{Tr}_{\mathbb P^k}[\Theta/(Z_0\cdots Z_k)]=1,\quad
 \operatorname{Tr}_X[Q\Omega_X/(PP_1\cdots P_k)]
 =\operatorname{Tr}_Xc_1(H_G)^k
 =k!\operatorname{vol}_{M_X}(G)=\operatorname{Vol}_{\mathbb Z}(G).
\end{equation}
For $k=0$, $X=\operatorname{Spec}\mathbb C$, $P=Q=c_{a_*}$ and $Q/P=1$.
\end{proof}

\begin{proposition}\label{prop:angular-transfer}
Let $X,H_G,P_0=P,P_1,\ldots,P_k,Q,\Omega_X$ be as in Proposition \ref{prop:face-jacobian}.
For a basis $e_1,\ldots,e_k$ of $M_{X,\mathbb C}$, define
\begin{equation}\begin{gathered}
 S_X=V_X(P),\quad\theta=\sum_jP_je_j,\quad C_X^0=K_XH_G,\\
 C_X^p=(K_XH_G^{p+1})|_{S_X}\otimes\bigwedge^pM_{X,\mathbb C}\ (p>0),
 \qquad d_X^p=(q-p-1)\theta\wedge .
\end{gathered}\end{equation}
In degree zero restrict to $S_X$ before applying $d_X^0$.
Let $\iota:K_X[0]\to C_X^\bullet$ be multiplication by $P$ in degree zero.
Under $\mathbb H^k(\iota)^{-1}$, the symbol $Q\Omega_X/P^{k+1}$ corresponds to
\begin{equation}\label{eq:angular-transfer}
 \frac{(-1)^k}{\prod_{j=1}^k(q-j)}
 \left[\frac{Q\Omega_X}{PP_1\cdots P_k}\right]
\end{equation}
in the convention $\mathsf D=\delta_C+(-1)^c d$. The normal and adjunction signs are accounted for in Lemma \ref{lem:sign-calibration}.
\end{proposition}
\begin{proof}
On $S_X\cap U_i$, $i>0$, contraction with the dual of $e_i$ satisfies
\begin{equation}
 \theta\wedge\iota_i+\iota_i\theta\wedge=P_i,\qquad
 h_i^p=\frac{\iota_i}{(q-p)P_i},\qquad d_Xh_i+h_id_X=1.
\end{equation}
Thus the restricted complex has zero cohomology. Before restriction,
\begin{equation}
 \ker(K_XH_G\to(K_XH_G)|_{S_X})=PK_X,\qquad
 \mathcal H^0(C_X^\bullet)=PK_X,\quad\mathcal H^{p>0}(C_X^\bullet)=0.
\end{equation}
On $U_0$, $S_X\cap U_0=\varnothing$ and multiplication by $P$ is invertible.
Hence $\iota$ is a quasi-isomorphism on every $U_i$.
To identify this with the ambient symbol map, write $a=a_\tau\Omega_Xe_\tau^{p+1}$ locally. Its image is
\begin{equation}
 j_X^p(a\otimes e_I)=\left[\frac{a_\tau}{(P^{(\tau)})^{p+1}}d\log t_I\right].
\end{equation}
For $p=0$ no quotient brackets are needed. Since
\begin{equation}
 d(t^{-b_\tau}P)\bmod P=t^{-b_\tau}\sum_jP_jd\log t_j,
\end{equation}
formula \eqref{eq:pole-differential} gives $d_{\mathscr S}j_X^p=j_X^{p+1}d_X^p$. At degree zero $j_X^0(P\beta)=\beta/\Omega_X$, proving compatibility with Proposition \ref{prop:coherent-symbol}.

For $\omega=Q\Omega_X\otimes e_1\wedge\cdots\wedge e_k$ and $F=\{i_1<\cdots<i_b\}\subseteq[k]$, define
\begin{equation}
 u_F=\frac{\iota_{i_b}\cdots\iota_{i_1}\omega}
 {P_{i_1}\cdots P_{i_b}\prod_{j=k-b+1}^k(q-j)}.
\end{equation}
For $b<k$ this is on $S_X$; for $b=k$ take the degree-zero lift. Positive internal-degree entries involving label $0$ are zero. The exterior identity
\begin{equation}
 \theta\wedge\iota_{i_b}\cdots\iota_{i_1}\omega
 =\sum_{a=1}^b(-1)^{b-a}P_{i_a}\iota_{i_b}\cdots\widehat\iota_{i_a}\cdots\iota_{i_1}\omega
\end{equation}
gives
\begin{equation}
 d_Xu_{\{i\}}=\omega|_{U_i},\quad
 d_Xu_F=(-1)^{b+1}(\delta u_{b-1})_F,\quad
 \omega-\mathsf D\left(\sum_{b=1}^k(-1)^{b-1}u_b\right)=(-1)^k\delta u_k .
\end{equation}
Its degree-$k$ cover component is
\begin{equation}
 (\delta u_k)_{0,1,\ldots,k}=\frac{Q\Omega_X}{P_1\cdots P_k\prod_{j=1}^k(q-j)}.
\end{equation}
Since $\iota(\beta)=P\beta$,
\begin{equation}
 \iota^{-1}((-1)^k\delta u_k)
 =\frac{(-1)^kQ\Omega_X}{PP_1\cdots P_k\prod_{j=1}^k(q-j)} .
\end{equation}
For $k=0$, the formula is the degree-zero identity $Q/P=1$.
\end{proof}

\begin{lemma}\label{lem:sign-calibration}
Let $G$ be a compact $k$-face,
$\sigma=\sum_{a=1}^{n-k}\mathbb R_{\geq0}u_a\subset\sigma_G$ regular of dimension $n-k$ with positive relative interior,
$X=V(\sigma)$, $q=-s$, and
$\ell_{u_a}=\langle u_a,w\rangle+sN_f(u_a)$.
For $Q$ in \eqref{eq:face-PQ}, the trace of its normal-contracted angular symbol $Q\Omega_X/P^{k+1}$ is
\begin{equation}\label{eq:row-contribution}
 \frac{\operatorname{Vol}_{\mathbb Z}(G)}{\prod_{j=1}^k(q-j)}\prod_{u\in\sigma(1)}\ell_u^{-1}
\end{equation}
before multiplication by $(-1)^{k+1}(q)_{k+1}$.
\end{lemma}
\begin{proof}
Lemmas \ref{lem:row-trace} and Proposition \ref{prop:angular-transfer} give the displayed scalar times $\varepsilon_{n,k}\in\{1,-1\}$.
For a normal-coordinate permutation $\pi$ and
$A\in\operatorname{GL}_k(\mathbb Z)$, the two paired sign changes have products
$\operatorname{sgn}(\pi)^2=1$ and $\det(A)^2=1$.
Thus $\varepsilon_{n,k}$ depends only on the two degrees.
Determine it on $\mathbb P^n$ with $P=1+\sum_i x_i$, $U_0=P^{-1}$, $U_i=x_i/P$, and
\begin{equation}
 \beta_i=w_i\ (i>0),\qquad \beta_0=q-\sum_iw_i.
\end{equation}
The coordinate hyperplane residues of $x^wP^{-q}$ are the $\beta_i$; the residue of $\Omega$ on $P=0$ is zero. Thus \eqref{eq:residue-formula} gives
\begin{equation}
 \langle[\Omega],[\Omega]\rangle=\sum_{j=0}^n\prod_{i\neq j}\beta_i^{-1}
 =\frac{q}{\prod_{i=0}^n\beta_i}.
\end{equation}
For $U_{A'}=\prod_{j\in A'}U_j$,
\begin{equation}
 D_iU_j=(\delta_{ij}-U_i)U_j,\qquad
 (q-|A'|)[U_iU_{A'}\Omega]=(\beta_i-1_{i\in A'})[U_{A'}\Omega].
\end{equation}
For $i=0$,
\begin{equation}
 (q-|A'|)[U_0U_{A'}\Omega]
 =\left(q-|A'|-\sum_{i=1}^n(\beta_i-1_{i\in A'})\right)[U_{A'}\Omega]
 =(\beta_0-1_{0\in A'})[U_{A'}\Omega].
\end{equation}
For $I_a=\{i_1,\ldots,i_a\}$,
$[U_{I_{a+1}}\Omega]=\beta_{i_{a+1}}[U_{I_a}\Omega]/(q-a)$.
Iteration gives
\begin{equation}
 [U_I\Omega]=\frac{\prod_{i\in I}\beta_i}{(q)_{k+1}}[\Omega],\qquad
 \langle[\Omega],[U_I\Omega]\rangle
 =\frac{1}{\prod_{i\notin I}\beta_i\prod_{j=1}^k(q-j)}.
\end{equation}
The only surviving row is
$X_I=\bigcap_{i\notin I}\{U_i=0\}\simeq\mathbb P^k$.
Since $\operatorname{Vol}_{\mathbb Z}(\Delta_k)=1$,
\begin{equation}
 \frac{\varepsilon_{n,k}}{\prod_{i\notin I}\beta_i\prod_{j=1}^k(q-j)}
 =\frac1{\prod_{i\notin I}\beta_i\prod_{j=1}^k(q-j)}
 \Longrightarrow\varepsilon_{n,k}=1 .
\end{equation}
\end{proof}

\begin{theorem}[Projected Newton identity]\label{thm:newton-identity}
Let $f$ satisfy \eqref{eq:ND}, and put
$R=f^{-q}\mathcal A(f^q)$, $q=-s$,
$\Omega=\bigwedge_i d\log x_i$,
$\mathscr B=\langle[\Omega]_+,[R\Omega]_-\rangle$,
$\mathcal P_z=\mathcal S_n\cdots\mathcal S_1
\operatorname{CT}_{T_n=\infty}\cdots\operatorname{CT}_{T_1=\infty}$,
with $\mathcal S_i$ given in \eqref{eq:newton-projector}. Then
\begin{equation}\label{eq:newton-identity}
 \mathcal P_z\mathscr B=\sum_{v\text{ compact vertex}}J_v(s,z)
 +s\sum_{G\text{ compact}}(-1)^{\dim G}\operatorname{Vol}_{\mathbb Z}(G)J_G(s,z).
\end{equation}
In particular the result is independent of the auxiliary parameters $T,W$.
\end{theorem}
\begin{proof}
For $I=\varnothing$ and a regular toric corner,
\begin{equation}
 M_I=1,\qquad\operatorname{Res}_{S_\alpha}\Omega=0,\qquad
 (\operatorname{Res}\Omega)^2=\det(u_1,\ldots,u_n)^2=1.
\end{equation}
Therefore
\begin{equation}
 \mathcal P_z\langle[\Omega]_+,[\Omega]_-\rangle
 =\sum_{\substack{\sigma\in\Sigma(n)\\
          \operatorname{relint}\sigma\subset\mathbb R_{>0}^n}}
       \prod_{u\in\sigma(1)}\eta_u(s,z)^{-1}
 =\sum_{v\text{ compact vertex}}J_v(s,z).
\end{equation}

For $|I|=k+1$, take the reduced symbol $c$ and set
\begin{equation}
 c_{\rm cent}=\sum_{\substack{|F|=n-k,\ J=\varnothing\\Z_{F,\varnothing}\subset K}}c_F,\quad
 c_{\rm rem}=c-c_{\rm cent},\quad
 \mathsf Dc_{\rm cent}=\mathsf Dc_{\rm rem}=0 .
\end{equation}
For the symbol complex $\mathscr V^\bullet$ over $\mathbb C(q)$ put
$Z^n=\ker(\mathsf D:\mathscr V^n\to\mathscr V^{n+1})$,
$B^n=\operatorname{im}(\mathsf D:\mathscr V^{n-1}\to\mathscr V^n)$,
and choose $\mathscr V^n=Z^n\oplus W^n$.
Extend the trace $\mathcal T:Z^n/B^n\to\mathbb C(q)$ by
$\widetilde{\mathcal T}(z+w)=\mathcal T([z])$.
For a finite rowwise expansion $c_{\rm rem}=\sum_\lambda r_\lambda e_\lambda$, one obtains
\begin{equation}
 \mathcal T([c_{\rm rem}])=\sum_\lambda r_\lambda\widetilde{\mathcal T}(e_\lambda),\qquad
 \mathcal P_z\mathcal T([c_{\rm rem}])=0.
\end{equation}
Writing $\Lambda_\lambda$ for the denominator labels of $r_\lambda$ and
$(F_\lambda,J_\lambda)$ for its row, one has
\begin{equation}
 \Lambda_\lambda\subset F_\lambda\cup J_\lambda,\quad
 Z_{F_\lambda,J_\lambda}\subset\bigcap_{E\in\Lambda_\lambda}E,\quad
 \bigcap_{E\in\Lambda_\lambda}E\subset K
 \Rightarrow Z_{F_\lambda,J_\lambda}\subset K .
\end{equation}
This contradicts either $J_\lambda\neq\varnothing$ and $C\cap K=\varnothing$,
or noncentrality of the row.
Lemma \ref{lem:local-projector} gives
$\mathcal P_z(r_\lambda\widetilde{\mathcal T}(e_\lambda))=0$.

For a central row the contributing independent tuples are precisely the $(k+1)$-subsets of $A\cap G$. Their $v_I^2$-weighted numerators sum to $Q$. Lemma \ref{lem:sign-calibration} and \eqref{eq:R-expansion} give
\begin{equation}
 (-1)^{k+1}(q)_{k+1}\frac{\operatorname{Vol}_{\mathbb Z}(G)}{\prod_{j=1}^k(q-j)}
 \prod_{u\in\sigma(1)}\ell_u^{-1}
 =(-1)^ks\operatorname{Vol}_{\mathbb Z}(G)\prod_{u\in\sigma(1)}\ell_u^{-1}.
\end{equation}
On $K$,
$\operatorname{ord}_{E_u}g=\operatorname{ord}_{E_u}h_i=0$,
so $\ell_u=\eta_u(s,w)$.
For a full-dimensional subdivision cone $\sigma\subset\sigma_G$,
$\operatorname{span}\sigma=\operatorname{span}\sigma_G$.
A coordinate vanishing on $\sigma$ would vanish on $\sigma_G$, contrary to
$\operatorname{relint}\sigma_G\subset\mathbb R_{>0}^n$.
Thus \eqref{eq:projector-cone} and \eqref{eq:JG} give
\begin{equation}
 \sum_{\substack{\sigma\subset\sigma_G\\\dim\sigma=n-k}}
 (-1)^ks\operatorname{Vol}_{\mathbb Z}(G)
       \mathcal P_z\prod_{u\in\sigma(1)}\ell_u^{-1}
 =(-1)^ks\operatorname{Vol}_{\mathbb Z}(G)J_G(s,z).
\end{equation}
Sum over compact faces.
The cancellation
$(q)_{k+1}/\prod_{j=1}^k(q-j)=q$
is made in the rational function field before any integral specialization.
\end{proof}

\section{Physical specialization and Bernstein regularity}\label{sec:newton-integrality}
\subsection{Representatives with vanishing coordinate jets}
In this section $J\subseteq[n]$ indexes coordinates. Introduce independent $V_i$ and put
\begin{equation}\label{eq:physical-substitution}
 \phi_J(w_i)=1-L1_{i\in J}V_i,\quad
 H_J=g^W\prod_i h_i^{T_i}\prod_{i\in J}x_i^{-LV_i},\quad
 \mathcal F_J=x^wf^sH_J,
\end{equation}
where formal logarithmic derivatives define $H_J$. Use the connection $\alpha_J=d\log\mathcal F_J$ and write
\begin{equation}
 \mathscr B_J(s,w)=\mathscr B(s,(w_i-L1_{i\in J}V_i)_i,T,W).
\end{equation}
Define $\psi_J$ by
\begin{equation}\label{eq:physical-psi}
 \mathcal F_J^{-1}\psi_J\Omega
 =x^{-w}\left(\prod_{j\notin J}\frac{D_j}{w_j}\right)
       \bigl(H_J^{-1}\mathcal A(f^q)\bigr)\Omega.
\end{equation}
Every derivative acts on the whole coefficient following it. Equivalently,
\begin{equation}\label{eq:psi-explicit}
 \psi_J=\left(\prod_{j\notin J}w_j^{-1}(D_j+\lambda_j)\right)R,\qquad
 \lambda_j=q\frac{D_jf}{f}-W\frac{D_jg}{g}-\sum_iT_i\frac{D_jh_i}{h_i}+L1_{j\in J}V_j.
\end{equation}
\begin{proposition}\label{prop:physical-jets}
Fix $J\subset[n]$, and define
$\mathbb F_J=\mathbb C(s,w,T,W,(V_i)_{i\in J})$,
$\nabla_{-,J}=d-\alpha_J\wedge$,
$R=f^{-q}\mathcal A(f^q)$, and
$\psi_J=\prod_{j\notin J}w_j^{-1}(D_j+\lambda_j)R$,
with $\lambda_j$ in \eqref{eq:psi-explicit}. Then
\begin{equation}
 [\psi_J\Omega]=[R\Omega]\quad\text{in }
 \mathbb H^n(Y,\Omega_Y^\bullet(*D),\nabla_{-,J})_{\mathbb F_J}.
\end{equation}
Every denominator involving $w$ is a product of powers of the $w_j$,
so evaluation at $w=\boldsymbol1$ is defined. Put
\begin{equation}
 A_J^x=\mathbb C[x,f^{-1},g^{-1},h_1^{-1},\ldots,h_n^{-1},(x_i^{-1})_{i\in J}],\quad
 J_0=\{j\notin J:f|_{x_j=0}\neq0\}.
\end{equation}
Coefficientwise in all parameters,
\begin{equation}\label{eq:psi-ideal}
 \psi_J\in\left(\prod_{j\in J_0}x_j^2\right)
 A_J^x[s,w,T,W,(V_i)_{i\in J},(w_j^{-1})_{j\notin J}].
\end{equation}
\end{proposition}
\begin{proof}
For a formal coefficient $A$,
\begin{equation}
 d(x^{-w}A\,\iota_{D_j}\Omega)=x^{-w}(D_jA-w_jA)\Omega.
\end{equation}
For an ordering $[n]\setminus J=\{j_1,\ldots,j_t\}$, set
$A^{(0)}=H_J^{-1}\mathcal A(f^q)$ and
$A^{(a)}=(D_{j_a}/w_{j_a})A^{(a-1)}$.
Then
\begin{equation}
 x^{-w}(A^{(a)}-A^{(a-1)})\Omega
 =d\left(w_{j_a}^{-1}x^{-w}A^{(a-1)}
                    \iota_{D_{j_a}}\Omega\right).
\end{equation}
Summation gives the cohomology identity after removal of the formal negative frame.
The operators commute because
\begin{equation}
 D_j+\lambda_j=(H_J^{-1}f^q)^{-1}D_j(H_J^{-1}f^q\,\cdot),\qquad
 [D_i+\lambda_i,D_j+\lambda_j]=0.
\end{equation}
For the finite primitive list $\{\xi_\lambda\}$ choose
$a_E\leq\min_\lambda\operatorname{ord}^{\log}_E\xi_\lambda$.
Every primitive lies in $K_-(a)$; all generic effective residues are nonzero affine functions, hence units of $\mathbb F_J$.
Corollary \ref{cor:lattice-compare} identifies the corresponding classes.
The formula also gives
$(D_j+\lambda_j)A_J^x[s,T,W,V_J]\subset A_J^x[s,T,W,V_J]$,
so no denominator in $w$ other than a power of $w_j$ occurs.

Fix $j\in J_0$. At the generic point of $x_j=0$, $f,g,h_i$ and $x_i$, $i\in J$, are units. Proposition \ref{prop:coefficient-jets}, parity of $g$, and $L\geq2$ imply
\begin{equation}
 [x_j]\mathcal A(f^q)=0,\quad[x_j]H_J^{-1}=0,\quad
 [x_j](H_J^{-1}\mathcal A(f^q))=0.
\end{equation}
For $A=\sum_{r\geq0}a_rx_j^r$ with $a_1=0$,
$D_jA=\sum_{r\geq2}ra_rx_j^r\in(x_j^2)$. For $i\neq j$,
$D_i(x_j^2A)=x_j^2D_iA$; also
$\operatorname{ord}_{x_j}(H_J^{-1}f^q)=0$.
Thus $\operatorname{ord}_{x_j=0}\psi_J\geq2$. The ring $A_J^x$ is a localization of a unique factorization domain and the relevant $x_j$ remain distinct primes. Therefore
\begin{equation}
 \bigcap_{j\in J_0}(x_j^2)=\left(\prod_{j\in J_0}x_j^2\right),
\end{equation}
which proves \eqref{eq:psi-ideal} coefficientwise.
\end{proof}

\subsection{Simultaneous evaluation of the weights}
\begin{proposition}\label{prop:joint-weights}
Let $k_J=\mathbb C(T,W,(V_i)_{i\in J})$ and
$\mathcal O_{J,1}=k_J(s)[w_1,\ldots,w_n]_{(w_1-1,\ldots,w_n-1)}$. Then
\begin{equation}
 \mathscr B_J\in\mathcal O_{J,1}.
\end{equation}
There exist orders $a_\pm$ with $a_{+,E}+a_{-,E}\geq1$ and classes
\begin{equation}\begin{gathered}
 x_J\in\mathbb H^n(K_{+,J}(a_+))_{\mathcal O_{J,1}},\quad
 y_J\in\mathbb H^n(K_{-,J}(a_-))_{\mathcal O_{J,1}},\\
 (x_J)_{\mathbb F_J}=[\Omega],\quad
 (y_J)_{\mathbb F_J}=[\psi_J\Omega],\quad
 \mathscr B_J=\langle x_J,y_J\rangle .
\end{gathered}\end{equation}
For $\operatorname{ev}_1:\mathcal O_{J,1}\to k_J(s)$, $w_i\mapsto1$,
one has
$\operatorname{ev}_1\mathscr B_J
=\langle\operatorname{ev}_1x_J,\operatorname{ev}_1y_J\rangle$.
In formal frames the specialized positive form is
\begin{equation}\label{eq:physical-volume}
 \mathcal F_J\Omega|_{w=\boldsymbol1}=f^sH_J\,dx_1\wedge\cdots\wedge dx_n.
\end{equation}
\end{proposition}
\begin{proof}
The residue after translation is
\begin{equation}
 \ell_{E,J}=\sum_i(w_i-L1_{i\in J}V_i)\operatorname{ord}_Ex_i+s\operatorname{ord}_Ef
 +W\operatorname{ord}_Eg+\sum_iT_i\operatorname{ord}_Eh_i.
\end{equation}
Its value at $w=\boldsymbol1$ is an integer independent of $s,T,W,V$ precisely on the original toric rays satisfying
\begin{equation}\label{eq:permanent-rays}
 u\in\mathbb R_{\geq0}^n,\quad N_f(u)=0,\quad
 \operatorname{ord}_{E_u}g=\operatorname{ord}_{E_u}h_i=0\ (\forall i),\quad u_j=0\ (j\in J).
\end{equation}
The coefficient tests are
\begin{equation}\begin{gathered}
 E\subset C\Rightarrow([W]\ell_{E,J},([T_i]\ell_{E,J})_i)\neq0,\quad
 E\subset S\Rightarrow\ell_{E,J}=s,\\
 u_i<0\Rightarrow[T_i]\ell_{E_u,J}=Lu_i\neq0,\quad
 [s]\ell_{E_u,J}=N_f(u),\quad[V_j]\ell_{E_u,J}=-Lu_j\ (j\in J).
\end{gathered}\end{equation}
Algebraic independence gives exactly \eqref{eq:permanent-rays}.
For a ray in \eqref{eq:permanent-rays}, put $\nu(u)=\sum_i u_i\geq1$. If $u_i>0$, then $i\notin J$ and $f|_{x_i=0}\neq0$, because divisibility by $x_i$ would imply $N_f(u)\geq u_i>0$. All denominators in $A_J^x$ have $u$-valuation zero. Therefore
\begin{equation}
 \operatorname{ord}_{E_u}\psi_J\geq2\sum_{i\in J_0}u_i=2\nu(u).
\end{equation}
Fix the complementary orders
\begin{equation}\label{eq:permanent-orders}
 a_{+,u}=-\nu(u),\qquad a_{-,u}=1+\nu(u).
\end{equation}
The actual primal and dual orders are at least $0$ and $2\nu(u)$, respectively. No comparison is needed at these components. At every other component,
\begin{equation}
 (\pm\ell_{E,J}+a)|_{w=\boldsymbol1}\neq0\text{ in }k_J(s),\qquad
 \pm\ell_{E,J}+a\in\mathcal O_{J,1}^*\quad(a\in\mathbb Z).
\end{equation}
At every other $E$, put
$a_{+,E}=\operatorname{ord}^{\log}_E\Omega$,
$a_{-,E}=1-a_{+,E}$, and
$a_{0,-,E}=\min(a_{-,E},\operatorname{ord}^{\log}_E(\psi_J\Omega))$.
All steps from $a_{0,-}$ to $a_-$ invert only units $-\ell_{E,J}+j$.
Hence
\begin{equation}
 x_J=[\Omega],\quad y_J=\iota_{a_-,a_{0,-}}^{-1}[\psi_J\Omega],\quad
 \langle x_J,y_J\rangle\in\mathcal O_{J,1},\quad
 \langle x_J,y_J\rangle_{\mathbb F_J}=\mathscr B_J.
\end{equation}
All denominators remain invertible under $\operatorname{ev}_1$, which therefore commutes with the cochain pairing.
Finally $x^{\boldsymbol1}\Omega=dx_1\wedge\cdots\wedge dx_n$.
\end{proof}

\subsection{Integral realization after transposition}
Fix $m\in\mathbb Q_{>0}$ and put
\begin{equation}\label{eq:newton-DVR}
 k=\mathbb C(T_1,\ldots,T_n,W,V_1,\ldots,V_n),\quad
 \tau=s+m,\quad R_m=k[s]_{(s+m)}.
\end{equation}
Choose the Bernstein equation with coefficients in $\mathbb C[x,g^{-1},s]$ and define
\begin{equation}
 M_J=H_J^{-1}P^t(s)(H_J),\qquad
 P^t(s)(A)=\sum_\beta(-\partial_x)^\beta(p_\beta A),\qquad
 A_J^+=fM_J\Omega,\quad A_J^-=\psi_J(s,\boldsymbol1)\Omega.
\end{equation}
\begin{lemma}\label{lem:physical-transpose}
Let $P=\sum_\beta p_\beta\partial^\beta$ with
$p_\beta\in\mathbb C[x,g^{-1},s]$ satisfy
$Pf^{s+1}=b_{f,0}f^s$. Put
\begin{equation}
 \alpha_{J,1}=d\log(x^{\boldsymbol1}f^sH_J),\quad
 \nabla_{+,J,1}=d+\alpha_{J,1}\wedge,\quad
 M_J=\sum_\beta(-1)^{|\beta|}H_J^{-1}\partial^\beta(H_Jp_\beta).
\end{equation}
Over $k_J(s)$,
\begin{equation}\label{eq:physical-transpose}
 b_{f,0}[\Omega]_{+,J}=[fM_J\Omega]_{+,J},\qquad
 M_J\in\mathbb C[s,T,W,V][x,g^{-1},h_1^{-1},\ldots,h_n^{-1},(x_i^{-1})_{i\in J}].
\end{equation}
The equality holds in the physical lattices of Proposition \ref{prop:joint-weights}.
\end{lemma}
\begin{proof}
Apply Proposition \ref{prop:transpose} with $\kappa=x^{\boldsymbol1}$ and $\psi=d\log H_J$. Its coefficient localization is preserved because
\begin{equation}
 H_J^{-1}\partial_iH_J=W\frac{\partial_i g}{g}+\sum_aT_a\frac{\partial_i h_a}{h_a}-L1_{i\in J}\frac{V_i}{x_i}.
\end{equation}
Equivalently define $R_0(p)=p$ and
$R_{\beta+e_i}(p)=\partial_iR_\beta(p)+(H_J^{-1}\partial_iH_J)R_\beta(p)$; then $R_\beta(p)=H_J^{-1}\partial^\beta(H_Jp)$. This proves the denominator assertion.
On a permanently integral ray all these denominators have valuation zero, so $\operatorname{ord}_{E_u}(fM_J)\geq0\geq-\nu(u)$. Relaxing its primal order from $-\nu(u)$ to $-\nu(u)-d$ crosses only the nonzero residues
\begin{equation}
 \nu(u)-\nu(u)-j=-j\qquad(1\leq j\leq d).
\end{equation}
For the primitive list $\{\xi_\lambda\}$ in Proposition \ref{prop:transpose}, set
$d_E=\max(0,a_{+,E}-\min_\lambda\operatorname{ord}^{\log}_E\xi_\lambda)$.
At permanent rays the crossed residues are $-1,\ldots,-d_E$; elsewhere they are nonzero elements of $k_J(s)$.
Thus
\begin{equation}
 \mathbb H^n(K_{+,J,1}(a_+))\xrightarrow{\sim}
 \mathbb H^n(K_{+,J,1}(a_+-d)),\quad
 b_{f,0}\Omega-fM_J\Omega=\nabla_{+,J,1}\sum_\lambda\xi_\lambda
\end{equation}
in the relaxed complex. Its inverse comparison transfers the class equality to the physical lattice.
\end{proof}
\begin{proposition}\label{prop:newton-integrality}
Fix $J\subset[n]$, $m\in\mathbb Q_{>0}$ and
$R_m=\mathbb C(T,W,V)[s]_{(s+m)}$. Put
$A_J^+=fM_J\Omega$, $A_J^-=\psi_J(s,\boldsymbol1)\Omega$, and
$\phi_J(w_i)=1-L1_{i\in J}V_i$.
There exist complementary lattices and classes
\begin{equation}
 x_J\in\mathbb H^n(K_{+,J,1}(a_+))_{R_m},\quad
 y_J\in\mathbb H^n(K_{-,J,1}(a_-))_{R_m},\quad
 (x_J)_{k(s)}=[A_J^+],\quad (y_J)_{k(s)}=[A_J^-],
\end{equation}
for which
\begin{equation}\label{eq:newton-integrality}
 b_{f,0}(s)\phi_J(\mathscr B)=\langle[A_J^+]_{+,J},[A_J^-]_{-,J}\rangle\in R_m.
\end{equation}
\end{proposition}
\begin{proof}
Components with a nonzero $T,W,V$ coefficient admit all integer comparisons over $R_m$, since
\begin{equation}
 \pm\ell_{E,J}(-m,\boldsymbol1)+a\neq0\qquad(a\in\mathbb Z).
\end{equation}
The remaining toric components fall into two cases. For \eqref{eq:permanent-rays}, keep \eqref{eq:permanent-orders}; coefficientwise the actual orders satisfy
\begin{equation}
 \operatorname{ord}^{\log}_{E_u}A_J^+\geq0,\qquad
 \operatorname{ord}^{\log}_{E_u}A_J^-\geq2\nu(u).
\end{equation}
For a nonnegative ray with $N_f(u)>0$ and all auxiliary coefficients zero, keep orders $(1,0)$. The denominator set of $M_J$ has valuation zero, and Euler derivatives preserve toric valuation. Using \eqref{eq:R-expansion} and \eqref{eq:psi-explicit} gives
\begin{equation}
 \operatorname{ord}_{E_u}(D_i a)\geq\operatorname{ord}_{E_u}a,\quad
 \operatorname{ord}_{E_u}(D_if/f),\operatorname{ord}_{E_u}(D_ig/g),\operatorname{ord}_{E_u}(D_ih_a/h_a)\geq0,
\end{equation}
so
\begin{equation}
 \operatorname{ord}^{\log}_{E_u}A_J^+\geq N_f(u)\geq1,\qquad
 \operatorname{ord}^{\log}_{E_u}A_J^-\geq0.
\end{equation}
All these bounds hold coefficientwise in $s$.

On $S_\alpha$, $\ell_{S_\alpha,J}=s$.
If $m\notin\mathbb Z$, then $(\pm s+a)|_{s=-m}=a\mp m\neq0$ for all integers $a$.
Choose
$a_{+,S_\alpha}\leq\operatorname{ord}^{\log}_{S_\alpha}A_J^+$ and
$a_{-,S_\alpha}=1-a_{+,S_\alpha}$.
All negative comparison factors are units.
The analogous auxiliary comparisons, with the toric orders fixed, give
$\langle x_J,y_J\rangle\in R_m$.

Suppose $m\in\mathbb Z_{>0}$. At $q=m$,
\begin{equation}
 \mathcal A(f^q)|_{q=m}=\mathcal A(f^m)\in\mathbb C[x],\qquad(m)_d=0\quad(d>m).
\end{equation}
All coordinate and auxiliary factors are formal units at a strict component. The formal negative form
\begin{equation}
 x^{-\boldsymbol1}\left(\prod_{j\notin J}D_j\right)
       (H_J^{-1}\mathcal A(f^m))\Omega
\end{equation}
is ordinary there. Its logarithmic order is at least one, while the negative frame has $f^m$ of order $m$. Thus
\begin{equation}\label{eq:strict-special-bound}
 \operatorname{ord}^{\log}_{S_\alpha}(\psi_J(-m,\boldsymbol1)\Omega)\geq1-m.
\end{equation}
Tighten the positive class to strict order $m$; all crossed residues are
$s+j=\tau+j-m\in R_m^*$ for $j<m$. For the negative form write the exact divided-difference decomposition
\begin{equation}\label{eq:divided-difference}
 A_J^-=A_0+\tau A_1,\quad
 A_0=\psi_J(-m,\boldsymbol1)\Omega,\quad
 A_1=\frac{\psi_J(s,\boldsymbol1)-\psi_J(-m,\boldsymbol1)}{s+m}\Omega.
\end{equation}
For a coefficient polynomial $a(s)=\sum_{\ell=0}^Na_\ell s^\ell$,
\begin{equation}
 \frac{a(s)-a(-m)}{s+m}
 =\sum_{\ell=1}^Na_\ell\sum_{h=0}^{\ell-1}s^{\ell-1-h}(-m)^h .
\end{equation}
Thus $A_0,A_1$ retain every coefficientwise toric bound.
The first has strict order $1-m$ by \eqref{eq:strict-special-bound}.
Transfer $A_1$ to strict order $-m$ using only
$-s+j=-\tau+m+j\in R_m^\times$ for $j<-m$.
Let the resulting cocycles be $a_0,a_1$ and choose $a_{S_\alpha}=-m$.
Define
\begin{equation}\begin{gathered}
 Q=K_-(a)/K_-(a+\boldsymbol1_S),\quad\pi:K_-(a)\to Q,\quad
 H|_{\check C^c(Q_{S_\alpha})}=(-1)^c\iota_{y_\alpha\partial_{y_\alpha}},\\
 \eta=\sigma H\pi(a_1),\qquad
 \widetilde a^-=a_0+\tau a_1+\mathsf D\eta .
\end{gathered}\end{equation}
Here $\sigma$ is an $R_m$-linear section on affine cochains.
Lemma \ref{lem:resonant-lift} gives
$\pi\widetilde a^-=0$, $\mathsf D\widetilde a^-=0$ and
$[\widetilde a^-]=[A_J^-]$, with every coefficient in $R_m$.
The strict orders are $(m,1-m)$; toric orders remain fixed; auxiliary orders become complementary through unit comparisons.
Therefore
\begin{equation}
 \langle x_J,y_J\rangle=
 \langle[fM_J\Omega],[\psi_J\Omega]\rangle
 =b_{f,0}\langle[\Omega],[R\Omega]\rangle|_{\phi_J}
 =b_{f,0}\phi_J(\mathscr B)\in R_m .
\end{equation}
\end{proof}

\subsection{Specialization of the complete scalar}
\begin{lemma}\label{lem:no-zero-factor}
Write the complete scalar in reduced form
\begin{equation}
 \mathscr B=P_0/Q_0,\quad (P_0,Q_0)=1,\quad Q_0=c\prod_\lambda L_\lambda^{e_\lambda},
\end{equation}
Here $c\neq0$, $e_\lambda\geq1$ and the pairwise nonassociate factors are
\begin{equation}
 L_\lambda=c_{\lambda0}+c_{\lambda s}s+
 \sum_ic_{\lambda i}w_i+\sum_id_{\lambda i}T_i+e'_\lambda W .
\end{equation}
For $\phi_J(w_i)=1-L1_{i\in J}V_i$, one has
$\phi_J(L_\lambda)\neq0$ for every $J,\lambda$.
\end{lemma}
\begin{proof}
Corollary \ref{cor:labelled-scalar} supplies the factorization. A factor without a $w$ coefficient is unchanged by the substitution. If $c_{\lambda i}\neq0$, division gives
$P_0=L_\lambda A+R$, $\deg_{w_i}R=0$, $R\neq0$.
Since $c_{\lambda i}\in\mathbb C^\times$, this division is defined over
$\mathbb C[s,w_{\neq i},T,W]$.
Its injection into $k_J(s)[w_{\neq i}]$ preserves $R\neq0$; hence
$L_\lambda\nmid P_0$ in $k_J(s)[w]$.
Let $\theta_J(w_i)=w_i-L1_{i\in J}V_i$ and $\mathfrak m=(w_i-1)_i$. If $\phi_J(L_\lambda)=0$, then $\theta_J(L_\lambda)\in\mathfrak m$. Proposition \ref{prop:joint-weights} would give
\begin{equation}
 \frac{\theta_J(P_0)}{\theta_J(Q_0)}=A/H,\qquad H\notin\mathfrak m,\qquad
 H\theta_J(P_0)=A\theta_J(Q_0).
\end{equation}
Primality forces $\theta_J(L_\lambda)\mid H$, hence $H\in\mathfrak m$, a contradiction.
\end{proof}
\begin{proposition}\label{prop:ordered-specialization}
For $J=\{j_1<\cdots<j_t\}$ define the ordered operator
\begin{equation}
 \mathcal C_J=\operatorname{CT}_{V_{j_t}=\infty}\cdots
 \operatorname{CT}_{V_{j_1}=\infty}
 \operatorname{CT}_{T_n=\infty}\cdots\operatorname{CT}_{T_1=\infty}.
\end{equation}
The projected scalar is defined at $z=\boldsymbol1$, and
\begin{equation}\label{eq:ordered-specialization}
 (\mathcal P_z\mathscr B)|_{z=\boldsymbol1}
 =\sum_{J\subseteq[n]}(-1)^{|J|}
 \operatorname{CT}^{\mathrm{ord}}_{V_J=\infty}\operatorname{CT}^{\mathrm{ord}}_{T=\infty}\phi_J(\mathscr B).
\end{equation}
Here $T_1,\ldots,T_n$ are eliminated first and $V_i$, $i\in J$, are eliminated in increasing index order. If $b\phi_J(\mathscr B)\in k[s]_{(s-s_0)}$ for all $J$, then
\begin{equation}
 b(s)(\mathcal P_z\mathscr B)|_{z=\boldsymbol1}\in\mathbb C[s]_{(s-s_0)}.
\end{equation}
\end{proposition}
\begin{proof}
Distributivity, preserving the operation order, gives
\begin{equation}
 \mathcal P_z\mathscr B=\sum_{J\subset[n]}(-1)^{|J|}
 \mathcal C_J\bigl(\mathscr B(s,(z_i-L1_{i\in J}V_i)_i,T,W)\bigr).
\end{equation}
For each starting factor $\widetilde L_\lambda$,
$\widetilde L_\lambda|_{z=\boldsymbol1}=\phi_J(L_\lambda)\neq0$.
At an extraction in $X$, write $L_\lambda=a_\lambda X+b_\lambda$,
$a_\lambda\in\mathbb C$.
The finite formula \eqref{eq:ct-finite} uses only
$a_\lambda^{-1}$ when $a_\lambda\neq0$ and $b_\lambda^{-1}$ when $a_\lambda=0$.
All survive evaluation, so
\begin{equation}
 \operatorname{ev}_1\operatorname{CT}_{X=\infty}F
 =\operatorname{CT}_{X=\infty}\operatorname{ev}_1F,\quad
 \operatorname{Den}(\operatorname{CT}_{X=\infty}F)
 \subset\{[L]\in\operatorname{Den}(F):\partial_XL=0\}.
\end{equation}
Induction proves \eqref{eq:ordered-specialization}.
Lemma \ref{lem:ct} gives
$b\mathcal C_J\phi_J(\mathscr B)\in\mathbb C(W)[s]_{(s-s_0)}$.
Theorem \ref{thm:newton-identity} puts the signed sum in $\mathbb C(s)$, and
\begin{equation}
 \mathbb C(s)\cap\mathbb C(W)[s]_{(s-s_0)}=\mathbb C[s]_{(s-s_0)}
\end{equation}
proves the last assertion.
\end{proof}
\begin{proof}[Proof of Theorem \ref{thm:newton-main}]
For every $m\in\mathbb Q_{>0}$, Propositions \ref{prop:newton-integrality} and \ref{prop:ordered-specialization} give
\begin{equation}
 b_{f,0}(s)(\mathcal P_z\mathscr B)|_{z=\boldsymbol1}\in\mathbb C[s]_{(s+m)}.
\end{equation}
Put $H=b_{f,0}(1+s)Z^{\mathrm{top}}_{f,0}$.
Theorems \ref{thm:newton-identity} and \ref{thm:DL-newton} identify it with
$b_{f,0}(\mathcal P_z\mathscr B)|_{z=\boldsymbol1}$.
Thus
\begin{equation}
 \operatorname{Poles}H\subset\mathbb Q_{<0},\quad
 H\in\bigcap_{m\in\mathbb Q_{>0}}\mathbb C[s]_{(s+m)}
 \Rightarrow\operatorname{Poles}H=\varnothing
 \Rightarrow H\in\mathbb C[s].
\end{equation}
For a pole $s_0\neq-1$, \eqref{eq:newton-extra} implies
\begin{equation}
 \operatorname{pord}_{s_0}Z^{\mathrm{top}}_{f,0}\leq\operatorname{ord}_{s_0}b_{f,0},
 \qquad b_{f,0}(s_0)=0.
\end{equation}
For $s_0=-1$, Lemma \ref{lem:algebraic} gives $b_{f,0}(-1)=0$. This proves \eqref{eq:newton-main}. The two applications are thus instances of Theorem \ref{thm:criterion}, with factors $a(s)=1$ and $a(s)=1+s$, respectively.
\end{proof}
\begin{corollary}
For $f,p$ satisfying Theorem \ref{thm:arr-main} or \ref{thm:newton-main} and
$s_0\in\operatorname{Poles}Z^{\mathrm{top}}_{f,p}$, one has
\begin{equation}\begin{gathered}
 \forall V\text{ sufficiently small open neighborhood of }p,\
 \exists q\in V\cap V(f),\ \exists j\geq0,\\
 \ker(T_{f,q}^j-e^{2\pi\sqrt{-1}s_0}\operatorname{id})\neq0 ,
\end{gathered}\end{equation}
with $F_{f,q}$ and $T_{f,q}^j$ defined in Theorem \ref{thm:monodromy}.
\end{corollary}
\begin{proof}
The implications are
$s_0\in\operatorname{Poles}Z^{\rm top}_{f,p}
\Rightarrow b_{f,p}(s_0)=0
\Rightarrow\ker(T_{f,q}^j-e^{2\pi\sqrt{-1}s_0}\operatorname{id})\neq0$,
where the last step is Theorem \ref{thm:monodromy}.
\end{proof}

\section{Further applications for arrangements}\label{sec:extensions}
\subsection{Several parameters and partial shifts}
\begin{definition}
For a tuple $F=(f_1,\ldots,f_k)$ of products of affine linear forms, write $F^{\boldsymbol s}=\prod_jf_j^{s_j}$ and $h=\prod_jf_j$. Its simultaneous-shift Bernstein ideal is
\begin{equation}
 B_{F,p}=\{b\in\mathbb C[\boldsymbol s]:bF^{\boldsymbol s}=P(\boldsymbol s)hF^{\boldsymbol s},\ P\in\mathcal D_{X,p}[\boldsymbol s]\}.
\end{equation}
Define $B_F$ by the same equation with
$P\in\mathbb C[x]\langle\partial_x\rangle[\boldsymbol s]$.
On a common resolution of $h$, put $N_{Ej}=\operatorname{ord}_Ef_j$ and
\begin{align}
 Z^{\rm top}_{F,p}(\boldsymbol s)&=
 \sum_I\chi_c(E_I^\circ\cap\pi^{-1}(p))
       \prod_{E\in I}\left(\nu_E+\sum_js_jN_{Ej}\right)^{-1},\\
 Z^{\rm top}_F(\boldsymbol s)&=
 \sum_I\chi_c(E_I^\circ)
       \prod_{E\in I}\left(\nu_E+\sum_js_jN_{Ej}\right)^{-1}.
\end{align}
\end{definition}
\begin{theorem}\label{thm:multi}
Let $F=(f_1,\ldots,f_k)$ consist of nonzero products of affine linear forms,
$p\in V(\prod_jf_j)$, and use the ideals and rational functions just defined.
For all $b\in B_{F,p}$ and $\widetilde b\in B_F$,
\begin{equation}
 bZ^{\mathrm{top}}_{F,p}\in\mathbb C[\boldsymbol s],\qquad
 \widetilde bZ^{\mathrm{top}}_F\in\mathbb C[\boldsymbol s].
\end{equation}
\end{theorem}
\begin{proof}
For the central transverse tuple write $f_j=\prod_i\ell_i^{m_{ij}}$ and put
\begin{equation}
 w_i=\sum_jm_{ij}s_j,\quad\kappa_i=\sum_jm_{ij}>0,\quad
 S_B=\sum_{i\leq B}w_i,\quad A_B=r_B+S_B.
\end{equation}
The calculation \eqref{eq:arr-U} is polynomial in the weights and gives
\begin{equation}
 U_{AB}=1_{A\lessdot B}(S_B-S_A),\qquad
 Z^{\mathrm{top}}_{F,0}=\sum_B(-1)^{r_B}K_B,
\end{equation}
where
$K_B=\sum_{0=B_0\lessdot\cdots\lessdot B_{r_B}=B}
\prod_a(S_{B_a}-S_{B_{a-1}})/A_{B_a}$.
For irreducible $\pi\in\mathbb C[\boldsymbol s]$, put
$R=\mathbb C(t)[\boldsymbol s]_{(\pi)}$.
If $\gamma_E\neq0$, then
$j\pm(\sum_jN_{Ej}s_j+t\gamma_E)\notin(\pi)$ and is a unit of $R$.
Transposition gives
$b[\omega_0]=[hM\omega_0]$, $M=H^{-1}P^t(H)$, $d\log H=t\psi$.
At an arrangement divisor,
\begin{equation}
 \operatorname{ord}^{\log}_E(hM\omega_0)+\operatorname{ord}^{\log}_E(u_Lu_M\omega_0)
 \geq\sum_{i\leq E}\kappa_i+(r_E-k_{L,E})+(r_E-k_{M,E})\geq1.
\end{equation}
Put
$a_{+,E}=\sum_{i\leq E}\kappa_i+r_E$ and $a_{-,E}=1-a_{+,E}$.
The preceding inequality puts the actual forms in these orders.
Auxiliary unit comparisons and Lemma \ref{lem:ct} give
\begin{equation}
 bQ_{LM}\in R,\qquad
 bK_{\widehat1}=\sum_{L\text{ basis}}\left(\prod_{i\in L}w_i\right)bQ_{LL}\in R.
\end{equation} Normal restriction preserves the same Bernstein scalar: the unit operation is now
\begin{equation}
 \partial_i\longmapsto\partial_i-\sum_js_j\partial_i\log v_j,\qquad
 \text{shift-unit factor }\prod_jv_j^{-1}.
\end{equation}
Hence $bK_B\in R$ for every flat. Intersect over the height-one primes:
\begin{equation}
 \bigcap_{\operatorname{ht}\mathfrak p=1}\mathbb C[\boldsymbol s]_{\mathfrak p}=\mathbb C[\boldsymbol s].
\end{equation}
For the open affine strata $S_I$ and $p_I\in S_I$,
\begin{equation}
 Z^{\rm top}_{F,p}=Z^{\rm top}_{F_{I(p)},0},\quad
 b\in B_{F,p}\Rightarrow b\in B_{F_{I(p)},0},\quad
 \widetilde bZ_F^{\rm top}=\sum_I\chi_c(S_I)\widetilde bZ^{\rm top}_{F,p_I}
 \in\mathbb C[\boldsymbol s].
\end{equation}
\end{proof}
\begin{proposition}\label{prop:partial-shift}
Let $G=(\ell_1^{m_1},\ldots,\ell_d^{m_d})$ be central and essential, with independent parameters. For $a\in\mathbb Z_{\geq0}^d$ define
\begin{equation}
 B_{G,0}^{a}=\{b:bG^{\boldsymbol s}=P\prod_i\ell_i^{m_ia_i}G^{\boldsymbol s},\ P\in\mathcal D_{V,0}[\boldsymbol s]\}.
\end{equation}
If $F\neq0$ is a flat with $\sum_{i\leq F}m_ia_i>0$, then for every $b\in B_{G,0}^a$,
\begin{equation}
 bZ^{\mathrm{top}}_{G,0}\in\mathbb C[\boldsymbol s]_{(A_F)},\qquad A_F=r_F+\sum_{i\leq F}m_is_i.
\end{equation}
\end{proposition}
\begin{proof}
Put $h_a=\prod_i\ell_i^{m_ia_i}$.
For $B\geq F$,
\begin{equation}
 j\pm\sum_{i\leq H}m_is_i=cA_F,\ c\neq0
 \Rightarrow\{i:i\leq H\}=\{i:i\leq F\}\Rightarrow H=F .
\end{equation}
Thus comparisons at $H\neq F$ are units in
$\mathbb C(t)[\boldsymbol s]_{(A_F)}$.
At $F$ the transposed first form satisfies
\begin{equation}
 \operatorname{ord}^{\log}_{E_F}(h_aM\omega_0)+\operatorname{ord}^{\log}_{E_F}(u_Lu_M\omega_0)
 \geq\sum_{i\leq F}m_ia_i+(r_F-k_{L,F})+(r_F-k_{M,F})\geq1.
\end{equation}
Set
$a_{+,F}=\sum_{i\leq F}m_ia_i+r_F$ and $a_{-,F}=1-a_{+,F}$.
The actual order bounds and height-one extraction give
$bK_B\in\mathbb C[\boldsymbol s]_{(A_F)}$ for $B\geq F$.
For $B\not\geq F$, each denominator is $A_H$ with $H\leq B$, hence
$H\neq F$ and $A_H\notin(A_F)$.
Therefore
$bZ^{\rm top}_{G,0}=\sum_B(-1)^{r_B}bK_B\in\mathbb C[\boldsymbol s]_{(A_F)}$.
\end{proof}

\subsection{Rational motivic realizations in rank at most three}
We include a refinement that uses the off-diagonal pairings already constructed. It is separate from the Newton topological assertion. In this subsection $q$ denotes the image of $\mathbb L$ under a realization and is independent of $s$.
\begin{definition}
Let $\mathcal M_{\mathbb C}=K_0(\operatorname{Var}_{\mathbb C})[\mathbb L^{-1}]$, and let $\mathcal M_{\mathbb C}^{\widehat\mu}$ be its equivariant version with good finite root-of-unity actions and the affine-bundle relation. For resolution labels put
\begin{equation}
 X_E=\mathbb L^{-\nu_E}T^{N_E},\qquad Y_E=\frac{X_E}{1-X_E}.
\end{equation}
The ordinary and monodromic local motivic zeta functions, with jet normalization $\mathbb L^{-nm}$, have the formulas \cite{DL98,DL01}
\begin{align}
 Z^{\mathrm{ord}}_{f,p}&=\sum_{I\neq\varnothing}[E_I^\circ\cap\pi^{-1}(p)](\mathbb L-1)^{|I|}\prod_{E\in I}Y_E,\label{eq:mot-ordinary}\\
 Z^{\widehat\mu}_{f,p}&=\sum_{I\neq\varnothing}[\widetilde E_I^\circ|_{\pi^{-1}(p)}](\mathbb L-1)^{|I|-1}\prod_{E\in I}Y_E.\label{eq:mot-mono}
\end{align}
The cover is locally $z^{d_I}=u^{-1}$, $d_I=\gcd(N_E:E\in I)$, when $f\circ\pi=u\prod_{E\in I}y_E^{N_E}$, with $\mu_{d_I}$ acting on $z$. A rational realization is a ring map to a characteristic-zero field sending $\mathbb L$ to $q$ transcendental over $\mathbb Q$. Poles are computed over an algebraic closure of that field, with compatible rational powers of $q$ fixed.
\end{definition}
\begin{lemma}\label{lem:resonance}
Let $\rho$ be a rational realization into a characteristic-zero field $K$,
$q=\rho(\mathbb L)$ transcendental over $\mathbb Q$, and work in $\overline K$ with compatible rational powers of $q$.
For $N_E,\nu_E\geq1$, $\alpha\in\mathbb Q_{>0}$, and a root of unity $\xi$, set
$T_0=\xi q^\alpha$. Then
\begin{equation}\label{eq:resonance}
 q^{-\nu_E}T_0^{N_E}=1
 \quad\Longleftrightarrow\quad \nu_E=\alpha N_E\text{ and }\xi^{N_E}=1.
\end{equation}
For
$Z_I^\rho=c_I\prod_{E\in I}q^{-\nu_E}T^{N_E}/(1-q^{-\nu_E}T^{N_E})$,
$c_I\in K$,
\begin{equation}
 \operatorname{pord}_{T_0}Z_I^\rho
 \leq\#\{E\in I:\nu_E=\alpha N_E,\ \xi^{N_E}=1\}
 \leq\#\{E\in I:\nu_E/N_E=\alpha\}.
\end{equation}
\end{lemma}
\begin{proof}
Write $\alpha=a/b$ and $\xi^h=1$. Then
\begin{equation}
 q^{\alpha N_E-\nu_E}=\xi^{-N_E}
 \Rightarrow q^{h(aN_E-b\nu_E)}=1
 \Rightarrow aN_E-b\nu_E=0
 \Rightarrow\xi^{N_E}=1.
\end{equation}
The converse follows by substitution.
At a zero,
$(1-q^{-\nu_E}T^{N_E})'|_{T_0}=-N_E/T_0\neq0$.
Additivity of $\operatorname{ord}_{T_0}$ under products gives the bounds.
\end{proof}
An essential central arrangement is indecomposable if there are no
$V^*=V_1\oplus V_2$, $\dim V_i>0$, with $\{\ell_i\}\subset V_1\cup V_2$. For rank three put $D=\sum_i m_i$, $A_*=3+Ds$, $A_a=1+m_as$. A rank-two flat with at least three atoms is called a pencil; a flat with exactly two atoms is an ordinary double flat. The bundles through $a$ are the sets $\{i\neq a:i\leq P\}$, for rank-two flats $P\ni a$.
For explicit indexing, put
\begin{equation}\begin{gathered}
 \operatorname{At}(P)=\{i:\ell_i\in P\},\quad
 \mathscr P=\{P\in\mathcal L:r_P=2,\ \#\operatorname{At}(P)\geq3\},\\
 \mathscr D=\{P\in\mathcal L:r_P=2,\ \#\operatorname{At}(P)=2\},\quad
 \mathscr B(a)=\{\operatorname{At}(P)\setminus\{a\}:r_P=2,\ a\leq P\}.
\end{gathered}\end{equation}
\begin{lemma}\label{lem:cross-bases}
For an indecomposable essential central rank-three arrangement, let
$Q_{LM}=\sum_{\mathcal F}\epsilon_{L,\mathcal F}\epsilon_{M,\mathcal F}/
(A_{B_1}A_{B_2}A_*)$.
There exist ordered bases $L,M$ giving each of the following identities under its stated hypothesis:
\begin{align}
 Q_{LM}&=\frac1{A_aA_PA_*}&&\text{if $P\in\mathscr P$, $a\leq P$, $\#\mathscr B(a)\geq3$},\label{eq:cross-one}\\
 Q_{LM}&=\frac{A_P+A_Q}{A_aA_PA_QA_*}
 =\frac{A_*+A_a}{A_aA_PA_QA_*}&&\text{if $a$ has exactly two bundles $P,Q$},\label{eq:cross-two}\\
 Q_{LM}&=\frac1{A_aA_bA_*}&&\text{if $\operatorname{span}(a,b)$ is ordinary double}.\label{eq:cross-double}
\end{align}
In the second case both $P,Q$ are pencils and $N_P+N_Q=D+m_a$.
\end{lemma}
\begin{proof}
In the first case take distinct $p_1,p_2$ in the $P$-bundle and $b,c$ in two other bundles. For $L=(a,p_1,b)$, $M=(a,p_2,c)$ one has
\begin{equation}\begin{gathered}
 L\cap M=\{a\},\quad
 \{H:a<H,\epsilon_{L,(a,H,*)}\neq0\}
 \cap\{H:a<H,\epsilon_{M,(a,H,*)}\neq0\}=\{P\},\\
 \epsilon_{L,(a,P,*)}\epsilon_{M,(a,P,*)}=1,\qquad Q_{LM}=1/(A_aA_PA_*).
\end{gathered}\end{equation}
In the second case,
\begin{equation}
 \operatorname{At}(P)\setminus\{a\}=\{p\}
 \Rightarrow\{\ell_i\}\subset\mathbb C\ell_p\cup Q,
 \quad\mathbb C\ell_p\cap Q=0,\quad V^*=\mathbb C\ell_p\oplus Q,
\end{equation}
contrary to indecomposability. The analogous implication applies to $Q$.
Choose $p_1\neq p_2\in\operatorname{At}(P)\setminus\{a\}$ and
$q_1\neq q_2\in\operatorname{At}(Q)\setminus\{a\}$, and put
$L=(a,p_1,q_1)$, $M=(a,p_2,q_2)$. Then
\begin{equation}\begin{gathered}
 \{\mathcal F:\epsilon_{L,\mathcal F}\epsilon_{M,\mathcal F}\neq0\}
 =\{(a,P,*),(a,Q,*)\},\\
 \epsilon_{L,(a,P,*)}\epsilon_{M,(a,P,*)}
 =\epsilon_{L,(a,Q,*)}\epsilon_{M,(a,Q,*)}=1.
\end{gathered}\end{equation}
Hence
\begin{equation}
 Q_{LM}=\frac1{A_aA_PA_*}+\frac1{A_aA_QA_*},\quad
 N_P+N_Q=D+m_a,\quad A_P+A_Q=A_*+A_a.
\end{equation}
For the last case put $\Omega_0=[d]\setminus\{a,b\}$ and define, for $c,d\in\Omega_0$,
\begin{equation}
 c\sim_a d\Longleftrightarrow\operatorname{span}(\ell_a,\ell_c)=\operatorname{span}(\ell_a,\ell_d),\qquad
 c\sim_b d\Longleftrightarrow\operatorname{span}(\ell_b,\ell_c)=\operatorname{span}(\ell_b,\ell_d).
\end{equation} For $c\neq d$ the two relations cannot both hold, because
\begin{equation}
 \operatorname{span}(a,c)\cap\operatorname{span}(b,c)=\mathbb C\ell_c.
\end{equation}
Suppose no pair is unrelated for both equivalence relations. Then
\begin{equation}\begin{gathered}
 (\forall c\neq d)(c\sim_a d\ \lor\ c\sim_b d),\\
 c\neq d,\ c\sim_a d,\ e\not\sim_a c
 \Rightarrow e\not\sim_a d
 \Rightarrow(e\sim_b c\ \land\ e\sim_b d)
 \Rightarrow c\sim_b d,
\end{gathered}\end{equation}
contradicting the displayed intersection equality. Consequently
\begin{equation}
 (\exists c\neq d:c\sim_a d)\Rightarrow\Omega_0=[c]_a,\qquad
 (\nexists c\neq d:c\sim_a d)\Rightarrow\Omega_0=[c]_b.
\end{equation}
In either case
\begin{equation}
 V^*=\operatorname{span}(a,c)\oplus\mathbb C\ell_b
 \quad\text{or}\quad V^*=\operatorname{span}(b,c)\oplus\mathbb C\ell_a,
\end{equation}
with all other atoms in the first factor, again a contradiction. This also excludes $|\Omega_0|=1$. Hence choose $c,d\in\Omega_0$ with $c\not\sim_a d$ and $c\not\sim_b d$.
For $L=(a,b,c)$, $M=(a,b,d)$ and $P=\operatorname{span}(\ell_a,\ell_b)$,
\begin{equation}\begin{gathered}
 \{\mathcal F:\epsilon_{L,\mathcal F}\epsilon_{M,\mathcal F}\neq0\}
 =\{(a,P,*),(b,P,*)\},\qquad
 \epsilon_{L,\mathcal F}\epsilon_{M,\mathcal F}=1\quad\text{for both flags},\\
 A_P=2+(m_a+m_b)s=A_a+A_b.
\end{gathered}\end{equation}
Therefore
\begin{equation}
 Q_{LM}=\frac{A_a^{-1}+A_b^{-1}}{A_PA_*}=\frac1{A_aA_bA_*}.
\end{equation}
\end{proof}
\begin{proposition}\label{prop:rank3-certificates}
Let $g$ be central essential indecomposable of rank $1\leq r\leq3$ and
$D=\sum_i m_i$. Then $b_{g,0}(-r/D)=0$.
For $r=3$, blow up $0$ and then the strict transforms of $P^\perp$ for $P\in\mathscr P$.
The labels have data
\begin{equation}
 (N_*,\nu_*)=(D,3),\quad(N_a,\nu_a)=(m_a,1),\quad
 (N_P,\nu_P)=(N_P,2),\quad\alpha_E=\nu_E/N_E .
\end{equation}
If $H$ is a set of two or three labels in one nonempty stratum over $0$ and
$\alpha_E=\alpha$ for every $E\in H$, then
$\operatorname{ord}_{s=-\alpha}b_{g,0}\geq|H|$,
except possibly for
\begin{equation}
 H=\{*,a\},\quad\#\mathscr B(a)=2,\quad
 \alpha_*=\alpha_a=\alpha,\quad\alpha_P\neq\alpha,\quad\alpha_Q\neq\alpha,
\end{equation}
where $P,Q$ are the two pencils through $a$.
\end{proposition}
\begin{proof}
Put $s_*=-r/D$. For rank one and rank two, respectively, use
\begin{equation}
 Q=\frac1{1+Ds},\quad\operatorname{pord}_{s_*}Q=1;
 \qquad Q=\frac1{A_a(2+Ds)},\quad
 \operatorname{pord}_{s_*}Q=1+\mathbf1_{A_a(s_*)=0}.
\end{equation}
In rank two indecomposability implies at least three atoms, so the second pairing is realized by $L=(a,b)$, $M=(a,c)$ with $a,b,c$ distinct.
For rank three let $s_*=-3/D$ and write
$o_E=\mathbf1_{A_E(s_*)=0}$. Since $A_E'=N_E>0$, every zero is simple.
The first and third cases of Lemma \ref{lem:cross-bases} give
\begin{equation}
 \operatorname{pord}_{s_*}Q_{\rm one}=1+o_a+o_P\geq1,\qquad
 \operatorname{pord}_{s_*}Q_{\rm double}=1+o_a+o_b\geq1.
\end{equation}
For its second case,
\begin{equation}\begin{gathered}
 (A_*+A_a)(s_*)=A_a(s_*),\quad(A_*+A_a)'=D+m_a>0,\\
 \operatorname{ord}_{s_*}(A_*+A_a)=o_a,\quad
 \operatorname{pord}_{s_*}Q_{\rm two}=1+o_a+o_P+o_Q-o_a
 =1+o_P+o_Q\geq1.
\end{gathered}\end{equation}
If $\mathscr P\neq\varnothing$, take $a\leq P\in\mathscr P$; essentiality gives
$\#\mathscr B(a)\geq2$, so the first or second case applies.
If $\mathscr P=\varnothing$, every rank-two flat is ordinary double, so the third case applies.
By Proposition \ref{prop:arr-regularity},
\begin{equation}
 b_{g,0}Q\in\mathbb C[s]\Rightarrow
 \operatorname{ord}_{s_*}b_{g,0}\geq\operatorname{pord}_{s_*}Q\geq1.
\end{equation}

The origin blowup has exceptional divisor $\mathbb P^2$ and data $(D,3)$.
At a projective pencil point, take transverse coordinates $z_1,z_2$ and radial coordinate $r$ with
\begin{equation}
 g=r^Du\prod_{i\leq P}(\alpha_i z_1+\beta_i z_2)^{m_i},\qquad u\in\mathcal O^\times,
 \quad [\alpha_i:\beta_i]\neq[\alpha_j:\beta_j]\ (i\neq j).
\end{equation}
In the chart $z_1=tz_2$,
\begin{equation}\begin{gathered}
 g=r^Dz_2^{N_P}u\prod_{i\leq P}(\alpha_it+\beta_i)^{m_i},\quad
 dz_1\wedge dz_2=z_2\,dt\wedge dz_2,\\
 (N_*,\nu_*)=(D,3),\quad(N_P,\nu_P)=(N_P,2),\quad
 (N_a,\nu_a)=(m_a,1).
\end{gathered}\end{equation}
The distinct roots of $\alpha_it+\beta_i$ separate the strict transforms; the chart $z_2=t'z_1$ covers the missing direction. At an ordinary double point the reduced boundary has equation $rz_1z_2=0$. Thus the stratum label sets are exactly
\begin{equation}\label{eq:rank3-strata}
 \{*\},\ \{*,a\},\ \{*,P\},\ \{*,a,P\}\ (a\leq P),\quad
 \{*,a,b\}\ (a,b\text{ ordinary double}).
\end{equation}

Fix $s_0=-\alpha$ and put $o_E=\mathbf1_{A_E(s_0)=0}$.
The normal arrangement at a pencil has the pairing $(A_aA_P)^{-1}$; hence
\begin{equation}
 o_a=o_P=1\Rightarrow
 \operatorname{ord}_{s_0}b_{g,0}\geq\operatorname{ord}_{s_0}b_{g_P,0}
 \geq\operatorname{pord}_{s_0}(A_aA_P)^{-1}=2.
\end{equation}
The first and third cases of Lemma \ref{lem:cross-bases} give
\begin{equation}
 \operatorname{pord}_{s_0}Q_{\rm one}=o_a+o_P+o_* ,\qquad
 \operatorname{pord}_{s_0}Q_{\rm double}=o_a+o_b+o_* .
\end{equation}
For $o_P=o_*=1$ in the two-bundle case,
\begin{equation}\begin{gathered}
 A_Q(s_0)=A_a(s_0),\qquad
 o_Q=o_a,\qquad \operatorname{ord}_{s_0}(A_*+A_a)=o_a,\\
 \operatorname{pord}_{s_0}Q_{\rm two}
 =2+o_a+o_Q-o_a=2+o_a.
\end{gathered}\end{equation}
These formulas imply the required bounds for
$H=\{a,P\},\{*,P\},\{*,a,P\},\{a,b\},\{*,a,b\}$.
For the remaining pair $H=\{*,a\}$, $o_a=o_*=1$ and
\begin{equation}\begin{gathered}
 \#\mathscr B(a)\geq3,\ (\exists P\in\mathscr P:a\leq P)
 \Rightarrow\operatorname{pord}_{s_0}Q_{\rm one}=2+o_P\geq2,\\
 (\forall P\ni a:\#\operatorname{At}(P)=2)
 \Rightarrow\operatorname{pord}_{s_0}Q_{\rm double}=2+o_b\geq2,\\
 \#\mathscr B(a)=2,\ o_P+o_Q>0
 \Rightarrow o_P=o_Q=1
 \Rightarrow\operatorname{pord}_{s_0}Q_{\rm two}=3.
\end{gathered}\end{equation}
The remaining possibility is exactly
$\#\mathscr B(a)=2$, $o_P=o_Q=0$, the stated exception.
Every displayed pairing gives the corresponding Bernstein bound by
$b_{g,0}Q\in\mathbb C[s]$.
\end{proof}

\begin{lemma}\label{lem:torus-cover}
For $d\geq1$, $k\in\mathbb Z$, $c\in\mathbb C^\times$, put
$e=\gcd(d,k)>0$ and
\begin{equation}
 X_{d,k,c}=\operatorname{Spec}\mathbb C[t^{\pm1},z^{\pm1}]/(z^d-ct^{-k}).
\end{equation}
Give it the action $\zeta(t,z)=(t,\zeta z)$ for $\zeta\in\mu_d$;
on $\mu_e$ use the quotient action $\zeta w=\zeta^{d/e}w$. Then
\begin{equation}
 [\{(t,z)\in(\mathbb C^*)^2:z^d=ct^{-k}\}]=(\mathbb L-1)[\mu_{\gcd(d,k)}]
 \quad\text{in }\mathcal M_{\mathbb C}^{\widehat\mu}.
\end{equation}
\end{lemma}
\begin{proof}
Put $e=\gcd(d,k)$, $d=ed'$, $k=ek'$ and choose $a,b$ with $ad'-bk'=1$. The monomial coordinate change
\begin{equation}
 w=z^{d'}t^{k'},\qquad v=z^bt^a
\end{equation}
has determinant $ad'-bk'=1$ and inverse
$z=w^av^{-k'}$, $t=w^{-b}v^{d'}$.
Thus
\begin{equation}
 X_{d,k,c}\simeq\{w^e=c\}\times\mathbb G_m,\quad
 \zeta(w,v)=(\zeta^{d'}w,\zeta^bv).
\end{equation}
For $c_0^e=c$, $w\mapsto w/c_0$ identifies the first factor equivariantly with $\mu_e$.
The second action extends linearly to $\mathbb A^1$, so
\begin{equation}
 [X_{d,k,c}]=[\mu_e\times\mathbb A^1]-[\mu_e\times\{0\}]
 =(\mathbb L-1)[\mu_e].
\end{equation}
\end{proof}
\begin{proposition}\label{prop:two-pencil}
Let $a,P,Q$ be the exceptional two-bundle configuration of Proposition \ref{prop:rank3-certificates}.
Put $e_0=\gcd(D,m_a,N_P)$, $X_E=\mathbb L^{-\nu_E}T^{N_E}$ and $Y_E=X_E/(1-X_E)$.
The sums indexed by $\{*,a\}$, $\{*,a,P\}$, $\{*,a,Q\}$ are
\begin{align}
 G^{\rm ord}&=(\mathbb L-1)^3Y_aY_*(1+Y_P+Y_Q),\\
 G^{\widehat\mu}&=(\mathbb L-1)^2[\mu_{e_0}]Y_aY_*(1+Y_P+Y_Q).
\end{align}
For either realization $\rho$ and $T_0$ with
$\rho(X_a)(T_0)=\rho(X_*)(T_0)=1$ and
$\rho(X_P)(T_0),\rho(X_Q)(T_0)\neq1$, one has
$\operatorname{pord}_{T_0}\rho(G)\leq1$.
\end{proposition}
\begin{proof}
Choose coordinates $\ell_a=x$, $P=\operatorname{span}(x,y)$, $Q=\operatorname{span}(x,z)$. After absorbing constants,
\begin{equation}
 g=x^{m_a}\prod_{i\in P\setminus a}(a_ix+b_iy)^{m_i}
             \prod_{j\in Q\setminus a}(c_jx+d_jz)^{m_j},\qquad b_i d_j\neq0.
\end{equation}
Use $x=ru$, $y=rt$, $z=r$. Then $g=r^DF(u,t)$ and
\begin{equation}
 (u^{-m_a}F)(0,t)=c\,t^{N_P-m_a}.
\end{equation}
The open stratum $*,a$ is $t\in\mathbb C^*$; its two missing points give the strata $*,a,P$ and $*,a,Q$. Set $e=\gcd(D,m_a)$ and $e_0=\gcd(D,m_a,N_P)$. Lemma \ref{lem:torus-cover} gives open cover class $(\mathbb L-1)[\mu_{e_0}]$. Both corner covers have class $[\mu_{e_0}]$, because $N_P+N_Q=D+m_a$. The grouped expressions are therefore
\begin{align}
 G^{\mathrm{ord}}&=(\mathbb L-1)^3Y_aY_*(1+Y_P+Y_Q),\notag\\
 G^{\widehat\mu}&=(\mathbb L-1)^2[\mu_{e_0}]Y_aY_*(1+Y_P+Y_Q).\label{eq:grouped-motivic}
\end{align}
The exact cancellation is
\begin{equation}\label{eq:two-pencil-cancel}
 1+Y_P+Y_Q=\frac{1-X_PX_Q}{(1-X_P)(1-X_Q)},\qquad X_PX_Q=X_aX_*.
\end{equation}
\begin{equation}\begin{gathered}
 \operatorname{ord}_{T_0}(1-\rho(X_P))=
 \operatorname{ord}_{T_0}(1-\rho(X_Q))=0,\\
 (1-\rho(X_aX_*))'(T_0)=-(m_a+D)/T_0\neq0,\quad
 \operatorname{ord}_{T_0}\rho(1+Y_P+Y_Q)=1 .
\end{gathered}\end{equation}
Hence $\operatorname{pord}_{T_0}\rho(G)\leq2-1=1$.
\end{proof}

\begin{lemma}\label{lem:rank2-depth}
Let $g$ be central essential of rank $r\leq2$.
Use the identity resolution for one or two independent atoms and the blowup of $0$ for $k\geq3$ rank-two atoms.
For its labels define
\begin{equation}
 \mathscr A_g=\{\nu_E/N_E:E\},\qquad
 d_g(\alpha)=\max_{\substack{I\\E_I^\circ\cap\pi^{-1}(0)\neq\varnothing}}
                  \#\{E\in I:\nu_E/N_E=\alpha\}.
\end{equation}
Then
$\operatorname{pord}_{s=-\alpha}Z^{\rm top}_{g,0}=d_g(\alpha)$
for every $\alpha\in\mathscr A_g$.
\end{lemma}
\begin{proof}
Rank one and two independent atoms give respectively $1/A_1$ and $1/(A_1A_2)$. With $k\geq3$ lines and $D=\sum_i m_i$, the blowup of the origin gives
\begin{equation}\label{eq:rank2-zeta}
 Z^{\mathrm{top}}_{g,0}=\frac{2-k+\sum_i(1+m_is)^{-1}}{2+Ds}.
\end{equation}
For $s_0=-1/m\neq-2/D$ with $\{i:m_i=m\}\neq\varnothing$,
\begin{equation}
 \operatorname{Res}_{s=s_0}Z^{\rm top}_{g,0}
 =\frac{\#\{i:m_i=m\}}{m(2-D/m)}\neq0.
\end{equation}
If $m_i=D/2$, then
$m_i+m_j=D$ for another such $j$ would contradict $\sum_{h\neq i,j}m_h>0$.
Thus this $i$ is unique and
\begin{equation}
 \lim_{s\to-2/D}(s+2/D)^2Z^{\rm top}_{g,0}=\frac1{Dm_i}\neq0.
\end{equation}
Otherwise put $x_i=2m_i/D$, so $x_i>0$, $\sum_i x_i=2$, $x_i\neq1$. The radial numerator is $R=2+\sum_i x_i/(1-x_i)$. If all $x_i<1$, it is positive. Otherwise exactly one, $x_a$, exceeds one. Set $h=2-x_a=\sum_{i\neq a}x_i\in(0,1)$. Since there are at least two other terms,
\begin{equation}
 \sum_{i\neq a}\frac{x_i}{1-x_i}<\frac{h}{1-h},\qquad
 2+\frac{x_a}{1-x_a}=-\frac{h}{1-h},\qquad R<0.
\end{equation}
The strict inequality uses $x_i<h$, hence
$x_i/(1-x_i)<x_i/(1-h)$ for each $i\neq a$.
Thus the radial numerator is nonzero unless it has the already computed simple numerator pole.
The strata have labels $\{*\}$ and $\{*,i\}$, and
\begin{equation}
 d_g(\alpha)=\max_i(1_{\alpha=2/D}+1_{\alpha=1/m_i}),
\end{equation}
equal to the computed pole orders.
\end{proof}
\begin{lemma}\label{lem:product-b}
Let $t\geq1$ and
$g_i\in\mathbb C[x_1^{(i)},\ldots,x_{n_i}^{(i)}]$ be nonconstant homogeneous polynomials in pairwise disjoint variable sets.
For $g(x^{(1)},\ldots,x^{(t)})=\prod_{i=1}^tg_i(x^{(i)})$,
\begin{equation}
 b_{g_i,0}=b_{g_i},\qquad b_{\prod_i g_i,0}=\prod_i b_{g_i,0}.
\end{equation}
\end{lemma}
\begin{proof}
Clear local coefficient denominators to get $d(x)b_{g,0}g^s=\sum_\beta a_\beta(x,s)\partial^\beta g^{s+1}$, $d(0)\neq0$. If $D=\deg g$, taking degree zero relative to $g^s$ gives
\begin{equation}
 d(0)b_{g,0}g^s=\sum_\beta(a_\beta)_{|\beta|-D}\partial^\beta g^{s+1}.
\end{equation}
This is a global equation, proving equality with the local polynomial.
Set $S=\mathbb C[s]$, $M_i=\mathcal D_i[s]g_i^s$, $M_i^+=\mathcal D_i[s]g_i^{s+1}$. They are submodules of the free $S$-module $A_i=\mathbb C[x^{(i)},g_i^{-1}][s]g_i^s$, hence are free over the principal ideal domain $S$. Normal ordering and flatness give
\begin{equation}
 M_{\prod g_i}=\bigotimes_SM_i,\qquad M_{\prod g_i}^+=\bigotimes_SM_i^+.
\end{equation}
At $\tau=s-s_0$ let $R=S_{(\tau)}$, $k_i=\operatorname{ord}_{s_0}b_{g_i}$. The vector $v_i=\tau^{k_i}g_i^s$ is primitive in $(M_i^+)_R$: divisibility by $\tau$ would lower $k_i$, or, when $k_i=0$, contradict coefficient $1$ in $(A_i)_R$. In a free basis write $v_i=\sum_\lambda a_{i\lambda}e_{i\lambda}$.
Primitivity gives some $a_{i\lambda_i}\in R^\times$.
Define
$\lambda_i(e_{i\lambda_i})=a_{i\lambda_i}^{-1}$ and
$\lambda_i(e_{i\lambda})=0$ for $\lambda\neq\lambda_i$.
Then $\lambda_i(v_i)=1$. For a product Bernstein scalar $b$, applying $\bigotimes_i\lambda_i$ over the fraction field gives
\begin{equation}
 b\tau^{-\sum_i k_i}\in R,\qquad \operatorname{ord}_{s_0}b\geq\sum_i k_i.
\end{equation}
\begin{equation}
 P_ig_i^{s+1}=b_{g_i}g_i^s\ (\forall i)
 \Rightarrow\left(\prod_iP_i\right)g^{s+1}
       =\left(\prod_ib_{g_i}\right)g^s
 \Rightarrow b_g\mid\prod_ib_{g_i}.
\end{equation}
The valuation inequality for all $s_0$ gives the reverse divisibility.
\end{proof}
\begin{theorem}\label{thm:rank3-motivic}
Let $f=\prod_iL_i^{m_i}$ be affine and
$p\in V(f)$ with
$r_p=\dim\operatorname{span}\{dL_i:L_i(p)=0\}\leq3$.
Let $\rho$ be a rational realization of the ordinary or equivariant motivic coefficient ring into $K$, let $q=\rho(\mathbb L)$ be transcendental over $\mathbb Q$, and let
$Z^\rho_{f,p}$ be the image of \eqref{eq:mot-ordinary} or \eqref{eq:mot-mono}.
Then
\begin{equation}
 \operatorname{pord}_{T=\xi q^\alpha}Z^\rho_{f,p}(T)\leq\operatorname{ord}_{s=-\alpha}b_{f,p}(s)
 \qquad(\alpha\in\mathbb Q_{>0},\ \xi\text{ a root of unity}).
\end{equation}
\end{theorem}
\begin{proof}
Local reduction to a central transverse $g$ preserves both motivic formulas. Indeed the unit in $f=vg$ is constant $v(p)$ on the resolution fibre; multiplication of the cover coordinate by a $d_I$-th root of $v(p)^{-1}$ identifies its covers equivariantly.
For rank at most two, Lemmas \ref{lem:resonance} and \ref{lem:rank2-depth} and Theorem \ref{thm:arr-main} prove the bound.
\begin{equation}
 \operatorname{pord}_{T_0}Z^\rho_{g,0}\leq d_g(\alpha)
 =\operatorname{pord}_{-\alpha}Z^{\rm top}_{g,0}
 \leq\operatorname{ord}_{-\alpha}b_{g,0}.
\end{equation} Assume $g$ is indecomposable of rank three. Define
\begin{equation}
 \mathscr R=\{E:q^{-\nu_E}T_0^{N_E}=1\},\quad
 r_I=\#(I\cap\mathscr R),\quad m=\operatorname{ord}_{s=-\alpha}b_{g,0}.
\end{equation}
By Lemma \ref{lem:resonance}, $\mathscr R=\varnothing$ implies
$\operatorname{pord}_{T_0}Z^\rho_{g,0}=0$.
For $E\in\mathscr R$, Proposition \ref{prop:rank3-certificates} and normal divisibility give
\begin{equation}
 E=*\Rightarrow b_{g,0}(-\alpha)=0,\qquad
 E\neq*\Rightarrow b_{g_E,0}(-\alpha)=0,
 \quad b_{g_E,0}\mid b_{g,0}\Rightarrow m\geq1 .
\end{equation}
Every stratum in \eqref{eq:rank3-strata} satisfies $|I|\leq3$. The same proposition yields
\begin{equation}
 r_I=3\Rightarrow m\geq3,\qquad
 m=2\Rightarrow r_I\leq2\quad(\forall I).
\end{equation}
Thus $m\geq2$ gives
$\operatorname{pord}_{T_0}Z^\rho_{g,0}\leq\max_Ir_I\leq m$.
If $m=1$ and $r_I\geq2$, the exception in that proposition forces
\begin{equation}\begin{gathered}
 I\cap\mathscr R=\{*,a\},\quad\#\mathscr B(a)=2,\quad P,Q\notin\mathscr R,\\
 \mathcal G_a=\{\{*,a\},\{*,a,P\},\{*,a,Q\}\},\quad
 G_a=\sum_{I\in\mathcal G_a}Z_I^\rho,\quad
 \operatorname{pord}_{T_0}G_a\leq1
\end{gathered}\end{equation}
by Proposition \ref{prop:two-pencil}.
If two groups shared a stratum, its labels would include $*,a,b$ with
$a,b\in\mathscr R$. Such a stratum is an ordinary double in \eqref{eq:rank3-strata}, and
Proposition \ref{prop:rank3-certificates} would give $m\geq2$.
Hence $\mathcal G_a\cap\mathcal G_b=\varnothing$ for $a\neq b$.
All ungrouped terms have $r_I\leq1$.
For the resulting partition into terms and groups,
\begin{equation}
 \operatorname{pord}_{T_0}\sum_\lambda G_\lambda
 \leq\max_\lambda\operatorname{pord}_{T_0}G_\lambda\leq m.
\end{equation}

If $g$ is decomposable, its indecomposable factors have rank at most two and disjoint variables. Use the product of their minimal resolutions. Let $d_i(\alpha)$ be the largest number of incident labels of slope $\alpha$ in factor $i$. A product stratum has label set $I=\coprod_iI_i$, so
\begin{equation}
 \#\{E\in I:\nu_E/N_E=\alpha\}
 =\sum_i\#\{E\in I_i:\nu_E/N_E=\alpha\}\leq\sum_i d_i(\alpha).
\end{equation}
Every product-resolution term, including its $T$-independent cover coefficient, has order at most $\sum_i d_i(\alpha)$. Lemmas \ref{lem:rank2-depth}, \ref{lem:product-b} and Theorem \ref{thm:arr-main} give
\begin{equation}
 \sum_i d_i(\alpha)\leq\sum_i\operatorname{ord}_{s=-\alpha}b_{g_i,0}
 =\operatorname{ord}_{s=-\alpha}b_{g,0}.
\end{equation}
\end{proof}

\section{Explicit computations and comparison of the two applications}\label{sec:examples}
\subsection{Monomials and a Newton edge}
\begin{proposition}\label{prop:example-monomial}
Let $f=\prod_{i=1}^r x_i^{a_i}$, $a_i\geq1$, in $n\geq r$ variables, and set $a_i=0$ for $i>r$. Then
\begin{equation}\label{eq:monomial-example}
 Z^{\mathrm{top}}_{f,0}=\prod_{i=1}^r(1+a_is)^{-1},\qquad
 \mathcal P_z\mathscr B=(1+s)\prod_{i=1}^n(z_i+a_is)^{-1},\qquad
 b_{f,0}=\prod_{i=1}^r\prod_{j=1}^{a_i}(s+j/a_i).
\end{equation}
For $f=x^a+y^b$, $a,b\geq1$, and $d=\gcd(a,b)$, put
$D=bz_1+az_2+abs$. Then
\begin{align}
 \mathcal P_z\mathscr B&=\frac{(1+s)(a/z_1+b/z_2)-sd^2}{D},\label{eq:binomial-pairing}\\
 Z^{\mathrm{top}}_{f,0}
 &=\frac{(1+s)(a+b)-sd^2}{(1+s)(a+b+abs)}.\label{eq:binomial-zeta}
\end{align}
\end{proposition}
\begin{proof}
For the identity resolution $\pi=1_{\mathbb A^n}$ put $E_i=V(x_i)$, $1\leq i\leq r$. Then
\begin{equation}
 N_i=a_i,\quad\nu_i=1,\qquad
 E_I^\circ\cap\pi^{-1}(0)=
 \begin{cases}\{0\},&I=\{1,\ldots,r\},\\\varnothing,&I\neq\{1,\ldots,r\}.
 \end{cases}
\end{equation}
Formula \eqref{eq:ztop-local} gives $Z^{\mathrm{top}}_{f,0}=\prod_{i=1}^r(1+a_is)^{-1}$. The Newton polyhedron has one compact vertex $a=(a_1,\ldots,a_n)$ and
\begin{equation}
 \sigma_{\{a\}}=\mathbb R_{\geq0}^n,\qquad
 J_{\{a\}}=\prod_i(z_i+a_is)^{-1},\qquad \mathcal A=1-c_a\partial_{c_a},\qquad R=1-q=1+s.
\end{equation}
These prove the first two formulas. In one variable,
\begin{equation}
 \partial_x^a x^{a(s+1)}
 =a^a\prod_{j=1}^a(s+j/a)x^{as}.
\end{equation}
Conversely, write a local equation as $\sum_kp_k(x,s)\partial_x^kx^{a(s+1)}=b(s)x^{as}$ and expand the regular coefficients in $x$. The coefficient of $x^{as}$ is
\begin{equation}
 b(s)=\sum_{k\geq a}[x^{k-a}]p_k(x,s)
       \prod_{h=0}^{k-1}(a(s+1)-h).
\end{equation}
For $k\geq a$,
\begin{equation}
 \prod_{h=0}^{k-1}(a(s+1)-h)
 =\left(\prod_{j=1}^a(as+j)\right)
  \left(\prod_{h=a}^{k-1}(a(s+1)-h)\right).
\end{equation}
Thus $\prod_{j=1}^a(s+j/a)\mid b_{x^a,0}$, whereas the displayed differential equation gives the reverse divisibility. Monicity and Lemma \ref{lem:product-b} yield
\begin{equation}
 b_{x^a,0}=\prod_{j=1}^a(s+j/a),\qquad
 b_{f,0}=\prod_{i=1}^r b_{x_i^{a_i},0}.
\end{equation}

For the binomial, the two compact vertices are $(a,0),(0,b)$ and the compact edge $G$ has normalized length $d$. Its primitive inward normal is $u=(b/d,a/d)$; hence
\begin{equation}
 \eta_u=D/d,\qquad J_G=d/D,\qquad
 J_{(a,0)}=\frac{b/d}{z_2(D/d)}=\frac b{z_2D},\qquad
 J_{(0,b)}=\frac{a/d}{z_1(D/d)}=\frac a{z_1D}.
\end{equation}
For $G=[(a,0),(0,b)]$, the two logarithmic derivatives satisfy
\begin{equation}
 D_xf_G=ax^a\neq0,\qquad D_yf_G=by^b\neq0
 \quad((x,y)\in(\mathbb C^*)^2).
\end{equation}
At either vertex $v$, $f_{\{v\}}|_{(\mathbb C^*)^2}\neq0$. Hence \eqref{eq:ND} holds. Theorem \ref{thm:newton-identity} now gives
\begin{equation}
 \mathcal P_z\mathscr B=(1+s)(J_{(a,0)}+J_{(0,b)})-sdJ_G,
\end{equation}
which proves \eqref{eq:binomial-pairing}. Evaluate at $z=(1,1)$ and divide by $1+s$. In particular, if $b=1$, then $d=1$ and
\begin{equation}
 (1+s)(a+1)-s=a+1+as,\qquad Z^{\mathrm{top}}_{x^a+y,0}=(1+s)^{-1}.
\end{equation}
Thus the extra Newton candidate is canceled exactly in the smooth case.
\end{proof}

\subsection{A Newton example with a double pole}
\begin{proposition}\label{prop:example-newton}
For $f=x^5+x^2y^2+y^5$,
\begin{equation}\label{eq:example-newton-zeta}
 Z^{\mathrm{top}}_{f,0}(s)=\frac{4s^2+11s+5}{5(s+1)(2s+1)^2}.
\end{equation}
In particular, $-1/2$ is a root of $b_{f,0}$ of multiplicity at least two, and $-1$ is a root.
\end{proposition}
\begin{proof}
Label the support $a_0=(5,0)$, $a_1=(2,2)$, $a_2=(0,5)$. The compact edges $G_{01},G_{12}$ have length one, primitive normals $(2,3),(3,2)$, and Newton order $10$. Their polynomials are
\begin{equation}
 f_{G_{01}}=x^2(x^3+y^2),\qquad
 f_{G_{12}}=y^2(x^2+y^3).
\end{equation}
On the respective zero sets in $(\mathbb C^*)^2$, one has
$D_yf_{G_{01}}=2x^2y^2\neq0$ and $D_xf_{G_{12}}=2x^2y^2\neq0$. Vertices are monomials, so \eqref{eq:ND} holds.
Put
\begin{equation}
 \eta_1=2z_1+3z_2+10s,\qquad\eta_2=3z_1+2z_2+10s.
\end{equation}
The normal cones and their lattice determinants are
\begin{equation}\begin{gathered}
 \sigma_{a_0}=\operatorname{cone}((0,1),(2,3)),\quad
 \sigma_{a_1}=\operatorname{cone}((2,3),(3,2)),\quad
 \sigma_{a_2}=\operatorname{cone}((3,2),(1,0)),\\
 \left|\det\begin{pmatrix}0&2\\1&3\end{pmatrix}\right|=2,\quad
 \left|\det\begin{pmatrix}2&3\\3&2\end{pmatrix}\right|=5,\quad
 \left|\det\begin{pmatrix}3&1\\2&0\end{pmatrix}\right|=2.
\end{gathered}\end{equation}
Therefore
\begin{equation}
 J_{a_0}=\frac2{z_2\eta_1},\qquad
 J_{a_1}=\frac5{\eta_1\eta_2},\qquad
 J_{a_2}=\frac2{z_1\eta_2},\qquad
 J_{G_{01}}=\eta_1^{-1},\qquad J_{G_{12}}=\eta_2^{-1}.
\end{equation}
The projected identity becomes
\begin{equation}\label{eq:example-newton-pairing}
 \mathcal P_z\mathscr B=(1+s)
 \left(\frac2{z_2\eta_1}+\frac5{\eta_1\eta_2}+\frac2{z_1\eta_2}\right)
 -s\left(\frac1{\eta_1}+\frac1{\eta_2}\right).
\end{equation}
Since $\eta_1(s,\boldsymbol1)=\eta_2(s,\boldsymbol1)=5(1+2s)$, this gives
\begin{equation}
 Z^{\mathrm{top}}_{f,0}
 =\frac4{5(1+2s)}+\frac1{5(1+2s)^2}
   -\frac{2s}{5(1+s)(1+2s)}
 =\frac{4s^2+11s+5}{5(s+1)(2s+1)^2}.
\end{equation}
Write $\theta_i=c_i\partial_{c_i}$. The normalized lengths and area are
\begin{equation}\begin{gathered}
 \operatorname{Vol}_{\mathbb Z}[a_0,a_1]=\gcd(3,2)=1,\quad
 \operatorname{Vol}_{\mathbb Z}[a_1,a_2]=\gcd(2,3)=1,\quad
 \operatorname{Vol}_{\mathbb Z}[a_0,a_2]=\gcd(5,5)=5,\\
 \operatorname{Vol}_{\mathbb Z}[a_0,a_1,a_2]
 =\left|\det\begin{pmatrix}-3&-5\\2&5\end{pmatrix}\right|=5.
\end{gathered}\end{equation}
Substitution in \eqref{eq:coefficient-operator} gives
\begin{align}
 \mathcal A&=1-\theta_0-\theta_1-\theta_2
        +\theta_0\theta_1+\theta_1\theta_2+25\theta_0\theta_2
        -25\theta_0\theta_1\theta_2,\notag\\
 R&=1-q+\frac{q(q-1)(x^7y^2+x^2y^7+25x^5y^5)}{f^2}
       -\frac{25q(q-1)(q-2)x^7y^7}{f^3}.\label{eq:example-R}
\end{align}
Finally,
\begin{equation}
 \lim_{s\to-1/2}(s+\tfrac12)^2Z^{\mathrm{top}}_{f,0}=\frac1{20},\qquad
 \operatorname{Res}_{s=-1}Z^{\mathrm{top}}_{f,0}=-\frac25.
\end{equation}
Consequently Theorem \ref{thm:newton-main} and \eqref{eq:newton-extra} imply
\begin{equation}
 \operatorname{ord}_{-1/2}b_{f,0}\geq
 \operatorname{pord}_{-1/2}((1+s)Z^{\mathrm{top}}_{f,0})=2,
 \qquad b_{f,0}(-1)=0.
\end{equation}
\end{proof}

\subsection{Arrangement pole orders and cancellation}
\begin{proposition}\label{prop:example-arrangement}
For
$g=xy^2z(x+y)(x+z)^2(y+z)^3$,
\begin{equation}\label{eq:arr-large-example}
 Z^{\mathrm{top}}_{g,0}=
 \frac{108s^6+150s^5+16s^4-29s^3+14s^2+16s+3}
 {(s+1)^2(2s+1)^2(3s+1)^2(10s+3)}.
\end{equation}
The poles $-1,-1/2,-1/3$ have order two and $-3/10$ has order one.
\end{proposition}
\begin{proof}
Order the forms as $(x,y,z,x+y,x+z,y+z)$, with multiplicities
$(1,2,1,1,2,3)$. All rank-two flats are listed below; their last column is the multiplicity sum.
\begin{center}
\begin{tabular}{c|c|c}
atoms $i\leq B$&a generator of $B^\perp$&$N_B$\\ \hline
$124$&$(0,0,1)$&$4$\\
$135$&$(0,1,0)$&$4$\\
$16$&$(0,1,-1)$&$4$\\
$236$&$(1,0,0)$&$6$\\
$25$&$(1,0,-1)$&$4$\\
$34$&$(1,-1,0)$&$2$\\
$45$&$(1,-1,-1)$&$3$\\
$46$&$(1,-1,1)$&$4$\\
$56$&$(1,1,-1)$&$5$
\end{tabular}
\end{center}
Let $h_i$ be the number of these flats containing $i$. The table gives
\begin{equation}
 (h_1,\ldots,h_6)=(3,3,3,4,4,4),\qquad
 \chi_c(X_{0B})=2-|B|,\qquad \chi_c(X_{i*})=2-h_i.
\end{equation}
In $\mathbb P^2$, inclusion-exclusion gives the complement characteristic
\begin{equation}
 \chi_c(X_{0*})=3-2\cdot6+\sum_{\operatorname{rk}B=2}(|B|-1)=3.
\end{equation}
The chain formula from Lemma \ref{lem:arr-strata} is therefore
\begin{equation}\label{eq:arr-large-chain}
 (3+10s)Z^{\mathrm{top}}_{g,0}
 =3+\sum_i\frac{2-h_i}{1+m_is}
 +\sum_{\operatorname{rk}B=2}
 \frac{2-|B|+\sum_{i\leq B}(1+m_is)^{-1}}{2+N_Bs}.
\end{equation}
There is also an independent incidence expression. Put
\begin{equation}
 k_i=\frac{sm_i}{1+sm_i},\qquad
 k_B=\sum_{i\leq B}\frac{k_i\,s(N_B-m_i)}{2+sN_B}.
\end{equation}
The recursion for $K_*$ and Proposition \ref{prop:arr-incidence} give
\begin{equation}
 Z^{\mathrm{top}}_{g,0}
 =1-\sum_i k_i+\sum_B k_B\left(1-\frac{s(10-N_B)}{3+10s}\right).
\end{equation}
Put $a=1+s$, $b=1+2s$, $c=1+3s$. Substituting the table in \eqref{eq:arr-large-chain} gives
\begin{align}
 (3+10s)Z^{\mathrm{top}}_{g,0}
 &=3-\frac4a-\frac3b-\frac2c
   +\frac{-1+2/a+1/b}{b}
   +\frac{-1+1/a+1/b+1/c}{2c}\notag\\
 &\quad+\frac1{b^2}+\frac1{a^2}+\frac1{ab}
                 +\frac2{ac}+\frac1{bc}\notag\\
 &=3-\frac4a-\frac4b-\frac5{2c}
   +\frac1{a^2}+\frac2{b^2}+\frac1{2c^2}
   +\frac3{ab}+\frac5{2ac}+\frac3{2bc}.
\end{align}
Its numerator after multiplication by $a^2b^2c^2$ is
\begin{align}
 P(s)&=3a^2b^2c^2-4ab^2c^2-4a^2bc^2-\tfrac52a^2b^2c
       +b^2c^2+2a^2c^2\notag\\
 &\quad+\tfrac12a^2b^2+3abc^2+\tfrac52ab^2c+\tfrac32a^2bc\notag\\
 &=108s^6+150s^5+16s^4-29s^3+14s^2+16s+3.
\end{align}
In particular,
\begin{equation}
 P(-1)=4,\qquad P(-\tfrac12)=\tfrac18,\qquad
 P(-\tfrac13)=\tfrac2{81},\qquad P(-\tfrac3{10})=\tfrac{5427}{62500}.
\end{equation}
Thus
\begin{equation}
 (\operatorname{pord}_{-1},\operatorname{pord}_{-1/2},
   \operatorname{pord}_{-1/3},\operatorname{pord}_{-3/10})Z^{\mathrm{top}}_{g,0}
 =(2,2,2,1),\qquad
 \operatorname{ord}_{s_0}b_{g,0}\geq\operatorname{pord}_{s_0}Z^{\mathrm{top}}_{g,0}.
\end{equation}
\end{proof}

\begin{proposition}\label{prop:example-triple}
For $g=x^2y^2z(x+y+z)$,
\begin{equation}
 Z^{\mathrm{top}}_{g,0}
 =\frac{4s^4+6s+3}{3(s+1)^2(2s+1)^3},\qquad
 Q_{(x,y,z),(x,y,x+y+z)}=\frac1{3(2s+1)^3}.
\end{equation}
Consequently $\operatorname{ord}_{s=-1/2}b_{g,0}\geq3$.
\end{proposition}
\begin{proof}
The four projective lines have six ordinary double points and no triple point. Blow up the origin. With $a=1+2s$, $b=1+s$, its fibre complement has characteristic
$3-2\cdot4+6=1$, each open strict line has characteristic $2-3=-1$, and each double point has characteristic $1$. Thus
\begin{equation}
 Z^{\mathrm{top}}_{g,0}
 =\frac{1-2/a-2/b+1/a^2+4/(ab)+1/b^2}{3+6s}
 =\frac{4s^4+6s+3}{3(s+1)^2(2s+1)^3}.
\end{equation}
The numerator identity used here is
\begin{equation}
 a^2b^2-2ab^2-2a^2b+b^2+4ab+a^2=4s^4+6s+3,
 \qquad 3+6s=3a.
\end{equation}
Lemma \ref{lem:cross-bases}, applied to the ordinary double flat $\operatorname{span}(x,y)$, gives $Q=1/(a^2(3+6s))$. Also
\begin{equation}
 \lim_{s\to-1/2}(2s+1)^3Z^{\mathrm{top}}_{g,0}=\frac13.
\end{equation}
Either Theorem \ref{thm:arr-main} or Proposition \ref{prop:arr-regularity} gives the multiplicity statement.
\end{proof}

\begin{proposition}\label{prop:example-cancellation}
Consider the weighted arrangement
$g=xy(x-y)z^2(x-z)^4$ from the cancellation phenomenon in \cite[Appendix]{BSY11}. Then
\begin{equation}\label{eq:Veys-zeta}
 Z^{\mathrm{top}}_{g,0}
 =\frac{56s^4-48s^3-21s^2+36s+12}
 {3(s+1)(2s+1)(3s+2)(4s+1)(7s+2)}.
\end{equation}
The radial candidate $-1/3$ is not a pole, but an off-diagonal pairing proves $b_{g,0}(-1/3)=0$.
\end{proposition}
\begin{proof}
Let $a$ denote the atom $x$, and let $P,Q$ be the pencils in $(x,y)$ and $(x,z)$. Their multiplicities are $3,7$, while $D=9$ and $m_a=1$. Set
\begin{align}
 A_*&=3+9s,\quad A_a=1+s,\quad A_P=2+3s,\quad A_Q=2+7s,\notag\\
 u&=(1+s)^{-1},\qquad v=(1+2s)^{-1},\qquad w=(1+4s)^{-1}.
\end{align}
The two pencils each have three atoms. The remaining four rank-two flats are ordinary doubles joining one of $y,x-y$ to one of $z,x-z$. For such a double flat with multiplicities $m_i,m_j$,
\begin{equation}
 \frac{(1+m_is)^{-1}+(1+m_js)^{-1}}{2+(m_i+m_j)s}
 =\frac1{(1+m_is)(1+m_js)}.
\end{equation}
Summation over $(i,j)\in\{y,x-y\}\times\{z,x-z\}$ gives $2u(v+w)$. The open projective complement has characteristic
$3-2\cdot5+2\cdot2+4=1$. The chain formula gives
\begin{equation}
 A_*Z^{\mathrm{top}}_{g,0}
 =1-2u-v-w+\frac{-1+3u}{A_P}
             +\frac{-1+u+v+w}{A_Q}+2u(v+w).
\end{equation}
Set $a=1+s$, $b=1+2s$, $c=1+4s$ and $H=3abcA_PA_Q$. Direct multiplication gives the polynomial identity
\begin{align}
&H\left(1-\frac2a-\frac1b-\frac1c
 +\frac{-1+3/a}{A_P}+\frac{-1+1/a+1/b+1/c}{A_Q}
 +\frac2a\left(\frac1b+\frac1c\right)\right)\notag\\
&\hspace{20mm}=A_*(56s^4-48s^3-21s^2+36s+12).
\end{align}
Canceling $A_*$ in $\mathbb C(s)$ gives \eqref{eq:Veys-zeta}; also
\begin{equation}
 H(-1/3)=2/27\neq0,\qquad
 \operatorname{pord}_{-1/3}Z^{\mathrm{top}}_{g,0}=0.
\end{equation}
For $L=(x,y,z)$ and $M=(x,x-y,x-z)$, Lemma \ref{lem:cross-bases} gives
\begin{equation}
 Q_{LM}=\frac1{A_aA_*}\left(\frac1{A_P}+\frac1{A_Q}\right),\qquad
 (A_a,A_P,A_Q)|_{s=-1/3}=(\tfrac23,1,-\tfrac13),
\end{equation}
and therefore
\begin{equation}
 \left.A_*Q_{LM}\right|_{s=-1/3}=-3\neq0.
\end{equation}
Proposition \ref{prop:arr-regularity} now implies $b_{g,0}(-1/3)=0$.
\end{proof}

\subsection{The common mechanism}
\begin{proposition}\label{prop:comparison}
The two applications of Theorem \ref{thm:criterion} are specified by the following data:
\begin{equation}
\begin{array}{c|c|c}
 &\text{arrangements}&\text{Newton nondegenerate polynomials}\\ \hline
\omega&dx_1\wedge\cdots\wedge dx_r&\Omega=\bigwedge_i d\log x_i\\
\eta&u_Lu_M\,dx_1\wedge\cdots\wedge dx_r&R\Omega\\
\text{boundary data}&\text{saturated flat flags}&\text{compact faces and normal cones}\\
\text{operation}&\operatorname{CT}_{t=\infty}\text{ and incidence sum}&\mathcal P_z,\ z=\boldsymbol1\\
a(s)&1&1+s
\end{array}
\end{equation}
The orders used to choose complementary lattices are
\begin{equation}
\begin{array}{c|c|c}
 E&a_E^+&a_E^-\\\hline
 E_B\text{ (arrangement)}&N_B+\nu_B&1-N_B-\nu_B\\
 E\text{ (Newton), }\phi_J(\alpha_E)=0&-\nu_E&1+\nu_E\\
 E\text{ (Newton toric), }N_E>0&1&0\\
 \widetilde{V(f)}\text{ at }s=-m,\ m\in\mathbb Z_{>0}&m&1-m
\end{array}
\end{equation}
In every row $a_E^++a_E^-=1$. At the strict transform the representatives are those of \eqref{eq:resonant-replacement}.
\end{proposition}
\begin{proof}
For arrangements, Propositions \ref{prop:arr-projection}, \ref{prop:arr-regularity} and \ref{prop:arr-incidence} give, respectively,
\begin{equation}
 \operatorname{CT}_{t=\infty}\mathscr B_{LM}=Q_{LM},\qquad
 b_gQ_{LM}\in\mathbb C[s],\qquad
 Z^{\mathrm{top}}_{g,0}=\sum_B(-1)^{r_B}\sum_{L\text{ basis of }B}
          \left(\prod_{i\in L}sm_i\right)Q^B_{LL}.
\end{equation}
The $B=0$ term is $1$. For Newton data, Theorem \ref{thm:newton-identity} and Propositions \ref{prop:newton-integrality}, \ref{prop:ordered-specialization} give
\begin{equation}
 \left.\mathcal P_z\mathscr B\right|_{z=\boldsymbol1}=(1+s)Z^{\mathrm{top}}_{f,0},\qquad
 b_{f,0}\phi_J(\mathscr B)\in R_m
 \quad(J\subseteq[n],\ m\in\mathbb Q_{>0}).
\end{equation}
The complementary order inequalities are \eqref{eq:arr-order-bounds} in the first case and \eqref{eq:psi-ideal}, \eqref{eq:permanent-orders}, \eqref{eq:strict-special-bound} in the second. Both conclusions therefore follow from the same proper trace and regularity argument, with the displayed extraction factors.
\end{proof}


\begin{thebibliography}{LCMM$^+$20}

\bibitem[Ber72]{Ber72}
I. N. Bernstein.
\newblock{Analytic continuation of generalized functions with respect to a parameter}.
\newblock{\em Functional Anal. Appl.}, 6: 273--285, 1972.

\bibitem[BDMV14]{BDMV14}
E. Bierstone, S. Da Silva, P. D. Milman, and F. Vera Pacheco.
\newblock{Desingularization by blowings-up avoiding simple normal crossings}.
\newblock{\em Proc. Amer. Math. Soc.}, 142(12): 4099--4111, 2014.
\newblock{\em \url{https://arxiv.org/abs/1206.5316}}.

\bibitem[BV16]{BV16}
B. Bories and W. Veys.
\newblock{Igusa's $p$-adic local zeta function and the monodromy conjecture for non-degenerate surface singularities}.
\newblock{\em Mem. Amer. Math. Soc.}, 242(1145), 2016.

\bibitem[Bud15]{Bud15}
N. Budur.
\newblock{Bernstein--Sato ideals and local systems}.
\newblock{\em Ann. Inst. Fourier}, 65(2): 549--603, 2015.
\newblock{\em \url{https://doi.org/10.5802/aif.2939}}.

\bibitem[BMT11]{BMT11}
N. Budur, M. Musta\c{t}\u{a}, and Z. Teitler.
\newblock{The monodromy conjecture for hyperplane arrangements}.
\newblock{\em Geom. Dedicata}, 153: 131--137, 2011.
\newblock{\em \url{https://arxiv.org/abs/0906.1991}}.

\bibitem[BSY11]{BSY11}
N. Budur, M. Saito, and S. Yuzvinsky.
\newblock{On the local zeta functions and the $b$-functions of certain hyperplane arrangements}.
\newblock{\em J. Lond. Math. Soc.}, 84(3): 631--648, 2011.
\newblock{With an appendix by W. Veys}.
\newblock{\em \url{https://arxiv.org/abs/1002.0629}}.

\bibitem[CLS11]{CLS11}
D. A. Cox, J. B. Little, and H. K. Schenck.
\newblock{\em Toric Varieties}, volume 124 of {\em Graduate Studies in Mathematics}.
\newblock American Mathematical Society, Providence, RI, 2011.

\bibitem[DY26]{DY26}
D. Davis and R. Yang.
\newblock{Multivariate $V$-filtrations and the Strong Monodromy Conjecture for hyperplane arrangements}.
\newblock Preprint, 2026, version 4.
\newblock{\em \url{https://arxiv.org/abs/2605.25314v4}}.

\bibitem[DCP95]{DCP95}
C. De Concini and C. Procesi.
\newblock{Wonderful models of subspace arrangements}.
\newblock{\em Selecta Math. (N.S.)}, 1: 459--494, 1995.
\newblock{\em \url{https://doi.org/10.1007/BF01589496}}.

\bibitem[DL92]{DL92}
J. Denef and F. Loeser.
\newblock{Caract\'eristiques d'Euler--Poincar\'e, fonctions z\^eta locales et modifications analytiques}.
\newblock{\em J. Amer. Math. Soc.}, 5(4): 705--720, 1992.

\bibitem[DL98]{DL98}
J. Denef and F. Loeser.
\newblock{Motivic Igusa zeta functions}.
\newblock{\em J. Algebraic Geom.}, 7(3): 505--537, 1998.

\bibitem[DL01]{DL01}
J. Denef and F. Loeser.
\newblock{Geometry on arc spaces of algebraic varieties}.
\newblock In {\em European Congress of Mathematics, Vol. I (Barcelona, 2000)}, volume 201 of {\em Progress in Mathematics}, pages 327--348.
\newblock Birkh\"auser, Basel, 2001.
\newblock{\em \url{https://arxiv.org/abs/math/0006050}}.

\bibitem[ELT22]{ELT22}
A. Esterov, A. Lemahieu, and K. Takeuchi.
\newblock{On the monodromy conjecture for non-degenerate hypersurfaces}.
\newblock{\em J. Eur. Math. Soc.}, 24(11): 3873--3949, 2022.

\bibitem[ELT26]{ELT26}
A. Esterov, A. Lemahieu, and K. Takeuchi.
\newblock{Corrigendum to \lq\lq On the monodromy conjecture for non-degenerate hypersurfaces''}.
\newblock{\em J. Eur. Math. Soc.}, 28(3): 1387--1390, 2026.
\newblock{\em \url{https://doi.org/10.4171/JEMS/1765}}.

\bibitem[Hir64]{Hir64}
H. Hironaka.
\newblock{Resolution of singularities of an algebraic variety over a field of characteristic zero. I, II}.
\newblock{\em Ann. of Math.}, 79: 109--203, 205--326, 1964.

\bibitem[Kas76]{Kas76}
M. Kashiwara.
\newblock{$B$-functions and holonomic systems. Rationality of roots of $b$-functions}.
\newblock{\em Invent. Math.}, 38: 33--53, 1976.

\bibitem[Kas83]{Kas83}
M. Kashiwara.
\newblock{Vanishing cycle sheaves and holonomic systems of differential equations}.
\newblock In {\em Algebraic geometry (Tokyo/Kyoto, 1982)}, volume 1016 of {\em Lecture Notes in Mathematics}, pages 134--142.
\newblock Springer-Verlag, Berlin, 1983.

\bibitem[Kou76]{Kou76}
A. G. Kouchnirenko.
\newblock{Poly\`edres de Newton et nombres de Milnor}.
\newblock{\em Invent. Math.}, 32: 1--31, 1976.

\bibitem[LPS26]{LPS26}
M. Larson, S. Payne, and A. Stapledon.
\newblock{The local motivic monodromy conjecture for simplicial nondegenerate singularities}.
\newblock Preprint, 2022, version 3, 2026.
\newblock{\em \url{https://arxiv.org/abs/2209.03553v3}}.

\bibitem[LVP11]{LVP11}
A. Lemahieu and L. Van Proeyen.
\newblock{Monodromy conjecture for nondegenerate surface singularities}.
\newblock{\em Trans. Amer. Math. Soc.}, 363(9): 4801--4829, 2011.

\bibitem[Loe90]{Loe90}
F. Loeser.
\newblock{Fonctions d'Igusa $p$-adiques, polyn\^omes de Bernstein, et poly\`edres de Newton}.
\newblock{\em J. Reine Angew. Math.}, 412: 75--96, 1990.

\bibitem[Mal83]{Mal83}
B. Malgrange.
\newblock{Polyn\^omes de Bernstein--Sato et cohomologie \'evanescente}.
\newblock{\em Ast\'erisque}, 101--102: 243--267, 1983.

\bibitem[MH23]{MH23}
S.-J. Matsubara-Heo.
\newblock{Localization formulas of cohomology intersection numbers}.
\newblock{\em J. Math. Soc. Japan}, 75(3): 909--940, 2023.
\newblock{\em \url{https://arxiv.org/abs/2104.12584}}.

\bibitem[MNH26]{MNH26}
\href{https://drive.google.com/file/d/1PmO0Sgz5cpPimGDjiQoToa-fMUbtkM4o/view?usp=sharing}{Monodromy conjecture for Newton-nondegenerate hypersurfaces}.
\newblock Unsigned AI-generated manuscript, December 12, 2026, 47~pp.
\newblock Posted on N.~Budur's {\em AI math} page under {\em Singularity invariants} and marked as unverified.
\newblock{\em \url{https://sites.google.com/view/nero-budur/ai/}}.

\bibitem[SZ24]{SZ24}
Q. Shi and H. Zuo.
\newblock{Variation of archimedean zeta function and $n/d$-conjecture for generic multiplicities}.
\newblock Preprint, 2024, version 2, 2025.
\newblock{\em \url{https://arxiv.org/abs/2411.00757v2}}.

\bibitem[Stacks]{Stacks}
The Stacks Project Authors.
\newblock{\em The Stacks Project}.
\newblock{\em \url{https://stacks.math.columbia.edu}}.

\bibitem[Var76]{Var76}
A. N. Varchenko.
\newblock{Zeta-function of monodromy and Newton's diagram}.
\newblock{\em Invent. Math.}, 37: 253--262, 1976.

\bibitem[Wal17]{Wal17}
U. Walther.
\newblock{The Jacobian module, the Milnor fiber, and the $D$-module generated by $f^s$}.
\newblock{\em Invent. Math.}, 207(3): 1239--1287, 2017.
\newblock{\em \url{https://arxiv.org/abs/1504.07164}}.

\bibitem[Wu22]{Wu22}
L. Wu.
\newblock{Bernstein--Sato ideals and hyperplane arrangements}.
\newblock{\em J. Pure Appl. Algebra}, 226(7): Paper No. 106987, 2022.
\newblock{\em \url{https://arxiv.org/abs/2005.13502}}.

\bibitem[Wu26]{Wu26}
L. Wu.
\newblock{The strong monodromy conjecture for hyperplane arrangements}.
\newblock Preprint, 2026, version 4.
\newblock{\em \url{https://arxiv.org/abs/2605.25335v4}}.

\end{thebibliography}
\end{document}